\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\providecommand{\paragraph}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\allowdisplaybreaks[1]
\tikzset{base/.style={rectangle,rounded corners=2pt,draw=black!70,align=center,minimum height=12mm,text width=40mm,inner sep=2pt,font=\footnotesize},
ext/.style={base,dashed,draw=citeblue,fill=citeblue!3},
main/.style={base,fill=black!7,line width=0.9pt},
arr/.style={-{Stealth[length=1.6mm]},semithick,draw=black!75}}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\zz}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\CC}{\mathbb C}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\End}{\operatorname{End}}

\newcommand{\Lef}{\mathbb L}
\title[Elliptic projectors on reciprocal threefolds]{Elliptic Chow projectors on reciprocal threefolds and cycles on their powers}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\date{28 December 2026. Research manuscript (R10)}
\begin{document}
\begin{abstract}
An elliptic correspondence into primitive odd cohomology gives a
Chow summand after inversion of an explicit intersection number.
For a middle-degree image we separate that integer from the exact
denominator of the orthogonal cohomological projection. We apply
the construction to the rank-two character of a reciprocal double
octic. Pairwise cycles generate Hodge and potential Tate classes
on the corresponding tensor powers. We give integral versions
away from specified primes and a rational support statement in
every degree of the projected tensor algebra. For the associated
five-row K3 surface we compute the rational quadratic space and
the arithmetic determinant character, including the case of
unordered branch pairs. We construct a volume at every good
odd-characteristic fibre. In characteristic zero we prove
algebraicity at analytically dense Picard jumps and give a
three-square test for a published embedding criterion. We bound
the degrees needed by integral products at rank-one jumps. We give two arguments for the characteristic-zero
volume sharing one construction of a correspondence with two
curves, following the geometric strategy of OpenAI on the
rank-eight quadratic locus. The first contracts an eightfold
determinant. The second specializes weight-one factors and
recovers exterior tensors by a trace pairing. We deduce a uniform
existence theorem for degrees. We give a finite decision for
each degree cutoff and necessary conditions on every projection
of a successful subvariety, without evaluating the minimum.
A calculation on an unordered generic square converts one
nonzero curve correspondence into a Chow retraction. We deduce
finite-dimensionality and abelian type on the indicated
rational quadratic locus. A separate specialization argument
allows simultaneous bad reduction of the auxiliary curves.
We extend it to arbitrary correspondences through products
of any number of curves, preserving lengths, codimensions
and individual genus bounds. Over a trait, including mixed characteristic, a subdivision
adapted to the supports and a lifted diagonal give the
integral specialization formula on the original strictly
semistable model. In fact specialization is multiplicative
with values in the prelog Chow ring in this setting.
A rational retraction requires
at most as many products as the total cohomological rank of
its projector.
\end{abstract}
\maketitle
\tableofcontents

\section{The threefold and the result}
Let $k\subset\CC$ be a field of characteristic zero. For nonzero
ordered parameters $h_i$ write $\tau z=z+z^{-1}$ and $A_i=\tau h_i$.
For $d=4$ and $\prod z_i=1$ let $X$ be the smooth projective model of
\[
 w^2=\prod_{i=1}^{4}(\tau z_i-A_i)
\]
given by the staircase compactification and separation of the branch
divisors in \cite{Cyc}. Work on the good open of \cite{Ruled}.
The anti-deck part of $H^3$ is the whole of $H^3$. On it the
reciprocity map $z_i\mapsto1/z_i$, $w\mapsto w$ acts via
the singular quotient. Its positive part $V$ has dimension two
and Hodge types $(2,1),(1,2)$. Its negative part has rank ten.
Here and below Betti cohomology is rational unless another ring is
indicated. The elliptic curve is the smooth projective model
\[
 E:\quad y^2=\prod_{ij=12,34}
 (x-\tau(h_i h_j))(x-\tau(h_i/h_j))
\]
with one of its two points at infinity as origin. We use the
following geometric input from \cite{Ruled}. The normal derivative
on the reciprocal character maps nontrivially under a codimension-two
algebraic correspondence from $X$ to $E$. In that construction one
specializes a graph before restricting to a family of projective
lines. The trace over the lines gives a sum of two residues.

\begin{introtheorem}\label{principal}
There is an integral cycle $g\in\CH^2(E\times X)$ with
$g_*H^1(E)=V$ and an integer
\[
         N=\tfrac12\deg(g\cdot g)>0
\]
such that $p=-g\circ{}^tg/N$ is an idempotent in
$\CH^3(X\times X;\zz[1/N])$. Its image is isomorphic to
$h^1(E)\otimes\Lef$ with the same coefficients, where $\Lef$
has realization $\Q(-1)$. The orthogonal projection onto $V$
on integral cohomology modulo torsion has exact denominator
$N/[V_{\zz}:g_*H^1(E,\zz)]$, with $V_{\zz}$ the saturated lattice.
\end{introtheorem}
\begin{introtheorem}\label{power}
In the K\"unneth block $V^{\otimes b}\subset H^{3b}(X^b)$ the
Hodge classes and, over number fields, the potential Tate classes
are algebraic. For odd $b$ there are no middle classes of these types.
For $b=2a$ and $E$ without complex multiplication, the noncrossing
pairings of the $2a$ places give an integral basis of Hodge tensors
over $\zz[1/N]$ and of potential Tate tensors at every $\ell\nmid N$.
For complex multiplication one can use decorated pairings, with the
additional primes dividing the discriminant of the endomorphism
order excluded in the integral assertion. Rational Hodge coniveau
on $V^{\otimes b}$ is realized by algebraic supports.
\end{introtheorem}

The formula for $N$ is effective given the intersection of a chosen
cycle. We have not evaluated it for a particular reciprocal fibre.
The assertion about Hodge and Tate classes concerns the indicated
projector. It makes no assertion about all powers of the rank-ten
part or about its mixed tensors with $V$.

\begin{introtheorem}\label{startorientation}
For the five-row double cover \eqref{grid} the anti-invariant
second cohomology has rational quadratic space
$U^2\perp\langle-2\rangle^3$, where $U$ is a hyperbolic plane.
With the row parameters $A_i$ and the untwisted model, the
determinant after Tate twist by one is the character of
\[
       \prod_{P(b)=0,\ R_0(c)=0} Q(b,A_3,c),\qquad
       P=Q(A_1,A_2,x),\quad R_0=Q(A_4,A_5,y).
\]
This is an identity of arithmetic characters on the good locus,
including Picard jumps.
\end{introtheorem}
This next step in the reciprocal construction changes the problem.
Pairings account for all even orthogonal invariants, whereas
one odd tensor first appears on the seventh power. Its field of
definition is accessible through the branch data. Theorem~\ref{orientation}
and Corollary~\ref{unordered} prove Theorem~\ref{startorientation}
independently of any algebraicity conjecture. For the characteristic-zero
cycle see Theorem~\ref{Cproof} for the common source and
Theorems~\ref{weakinput} and~\ref{directseven} for the
two applications. The original external implication and
the calculation in finite characteristic are treated in Theorem~\ref{conditional} and
Proposition~\ref{finitevolume}. Sections~\ref{jumps}--\ref{secondroute}
separate the published Picard-jump cases, the geometric input
for the generic volume and the extra hypothesis needed in our
argument for a relative Chow isomorphism.

\begin{introtheorem}[The rank-seven class]\label{mainvol}
For every smooth complex fibre of \eqref{grid} the anti-invariant
determinant is generated by a rational algebraic class on the
seventh power. Over a number field its Tate twist is represented
over the field of its orientation character. The rational Hodge
assertion holds in all degrees of every self-power of a projective
complex K3 surface with an isometric rational embedding
$T\hookrightarrow U^2\perp\langle-1\rangle^4$.
\end{introtheorem}
\begin{proof}
Theorem~\ref{Cproof} establishes the geometric input (C).
For the determinant use Theorem~\ref{weakinput}, or use
Theorem~\ref{directseven} on the same source. The trace and
specialization argument in Theorem~\ref{conditional} only
needs the projected class for the field assertion.
Theorem~\ref{directseven} and Corollary~\ref{innerQH} give
the last statement. Thus the implications in Section~9 can
also be read after discharging (QH) inside the paper.
\end{proof}

\begin{center}
\begin{tikzpicture}[every node/.style={font=\footnotesize}]
\node[ext] (o) at (0,0) {Abelian double cover\\and pencil of \cite{OAI}};
\node[base] (s) at (-4.7,-1.9) {Six period directions\\and two curves};
\node[base] (t) at (4.7,-1.9) {K3 pencil and\\two square changes};
\node[main] (u) at (0,-3.7) {Common source (C)\\Theorem~\ref{Cproof}};
\node[base] (v) at (-4.7,-5.6) {Half-spin trace\\in eight positions};
\node[base] (w) at (4.7,-5.6) {Good reduction of\\weight-one factors};
\node[base] (x) at (-4.7,-7.4) {Contract a divisor\\after specialization};
\node[base] (y) at (4.7,-7.4) {Pair two words\\on the given fibre};
\node[main] (z) at (0,-9.2) {Algebraic determinant\\in seven positions};
\node[base] (m) at (-4.7,-11) {Uniform degree\\and integral obstruction};
\node[base] (n) at (4.7,-11) {Signed summand\\in relative Chow};
\node[base] (p) at (0,-12.8) {Projected square\\and Chow retraction};
\draw[arr] (p)--(n);
\foreach \u/\v in {o/s,o/t,s/u,t/u,u/v,u/w,v/x,w/y,x/z,y/z,z/m,z/n}
\draw[arr](\u)--(\v);
\draw[arr,dashed,preaction={draw=white,line width=2.2pt}]
(u.south) -- (0,-4.6) -- (-2.31,-4.6) |- (p.west);
\end{tikzpicture}
\end{center}
The first step uses the geometric ideas of \cite{OAI}, whose
ordinary self-power theorem already has the indicated scope.
In our presentation the comparison uses one cohomological
kernel and a fixed boundary source. Neither use of (C)
independently checks its construction. The uniform degree
test gives a logically separate criterion. Here its existence
hypothesis is met through the same source. The bottom box uses (C) directly by
Lemma~\ref{trace9}, without either spin calculation. Its
arrow upgrades the signed summand to the entire projected
motive via Corollary~\ref{iffKim8}. Section~\ref{semistable9}
also specializes the retraction through degenerate curve
products. Section~\ref{prod10} generalizes that step to
arbitrary products. Theorem~\ref{fixedthm10} computes the
specialization of a composite integrally on a prescribed
strictly semistable middle model. Proposition~\ref{lengthbound10}
bounds the number of summands for rational projectors.
The integral obstruction is developed in
\cite{Seventeen}. No generalized Hodge assertion is inferred
from these arrows.

\section{Proof structure and earlier methods}
\begin{center}
\begin{tikzpicture}
\node[ext] (a) at (0,0) {Ruled correspondence\\\cite{Ruled}};
\node[ext] (b) at (5,0) {Divisors on pairs\\of curves};
\node[ext] (c) at (10,0) {Hodge and Galois\\groups of $E$};
\node[base] (d) at (0,-2) {Primitive pairing\\and degree};
\node[main] (e) at (5,-2) {Chow splitting\\and lattice index};
\node[base] (f) at (10,-2) {Integral matching\\tensors};
\node[main] (g) at (5,-4) {Projected cycles\\on powers};
\node[main] (h) at (10,-4) {Support and\\Hodge coniveau};
\foreach \u/\v in {a/d,d/e,b/e,c/f,f/g,e/g,g/h}\draw[arr](\u)--(\v);
\end{tikzpicture}
\end{center}
The dashed boxes give the inputs. Splitting off a curve motive
through divisor correspondences is classical \cite{Scholl}.
The method of separating tensor construction from group recognition
appears in \cite{Lists}. The distinction between saturation of the
cycle span and nonsingularity of its pairing is developed in
\cite{Mirror}. Support via moving curves occurs in \cite{Coniveau}.
We give the rank-two argument directly. No monodromy assumption
on quintics enters the application.

\section{A curve correspondence in primitive odd degree}
We use cohomological correspondences, composed by pullback, intersection
and pushforward. For a smooth projective connected curve $C$ with
$k$-point $o$ put
\[
 e_C=\Delta_C-[o]\times C-C\times[o].
\]
It is a self-transpose integral idempotent.
The corner $e_C\CH^1(C\times C)e_C$ acts faithfully on $H^1(C)$,
integrally. Indeed a line bundle can be normalized along the two
axes through $o$ by subtracting pullbacks. The normalized bundle
gives a pointed map $C\to\operatorname{Pic}^0(C)$ and hence an
endomorphism of its Jacobian. Its action on first homology, up to
dualization, determines it by complex uniformization. If this map
is zero the normalized bundle is trivial by the see-saw principle.
The same statement holds over $k$ by rigidity of the normalized
bundle, or by descent of a trivialization fixed at $(o,o)$.
Composing on both sides by $e_C$ kills the two types of pullback
divisors. This proves the required faithfulness including the
absence of hidden torsion in this corner.

Let $Y$ be smooth projective of dimension $D$, $M=2r+1\le D$,
and $L$ cup product with an ample divisor over $k$, also regarded
as its diagonal correspondence. Let
$g=g\circ e_C\in\CH^{r+1}(C\times Y)$ be integral.
Suppose the image of $g_*$ belongs to the primitive kernel
of $L^{D-M+1}$ in $H^M(Y)$. Set
\[
 g^\dagger=(-1)^r\,{}^tg\circ L^{D-M},\qquad A=g^\dagger\circ g .
\]
On $H^1(C)$ this is the Gram operator for the map with respect to
the two polarizations. Indeed
\[
 \int_C u\smile A v=(-1)^r
        \int_Y g_*u\smile g_*v\smile L^{D-M}.
\]
The sign is the ratio of the Hodge--Riemann signs in degrees
$M$ and one. After twisting by $r$ the map is a morphism of
weight-one Hodge structures. Thus $A$ is self-adjoint,
positive semidefinite for the polarized Hermitian metric, and
$\ker A=\ker g_*$ on cohomology.

\begin{proposition}\label{curve}
Suppose $g_*$ is nonzero. Write
$\det(t-A)=t^aF(t)$ on $H^1(C)$ with $F(0)\ne0$.
Over $R=\zz[1/F(0)]$ the nonzero part of $A$ gives a direct
summand of $h^1(C)$ whose $r$-fold Lefschetz twist is a Chow
summand of $Y$ realizing $\operatorname{im}g_*$.
\end{proposition}
\begin{proof}
By the Chinese remainder theorem take a polynomial $B$ over $R$
congruent to $t^{-1}$ modulo $F$ and to zero modulo $t$.
Semisimplicity gives $B(A)AB(A)=B(A)$ and $AB(A)$ is an
idempotent. Both identities hold in Chow by faithfulness of the
corner, using $e_C$ as its unit. Put $q=AB(A)$ and
$p=gB(A)g^\dagger$. Then $p^2=p$. The arrows $gq$ and
$B(A)g^\dagger$ compose to $p$ and $q$ in the two orders.
Here $B(A)$ agrees with the inverse on the nonzero eigenspaces.
Thus the realization of $p$ is exactly the indicated image.
\end{proof}

\paragraph{Elliptic refinement.}
For $C=E$ a self-adjoint operator on a two-dimensional alternating
space is scalar, by writing the equation in a symplectic basis.
Thus $A=N e_E$ already integrally in Chow, with $N$ a positive
integer if $g_*\ne0$. In particular
\begin{equation}\label{square}
 p=g g^\dagger/N,\qquad
 N=\frac{(-1)^{r+1}}2\deg\big(g\cdot g\cdot\operatorname{pr}_Y^*L^{D-M}\big).
\end{equation}
Here $\operatorname{pr}_Y$ denotes the projection from $E\times Y$.
For the second formula intersect $A$ with the diagonal of $E$
and use the projection formula. The resulting degree is
$(-1)^r$ times the displayed intersection degree before the factor
$(-1)^{r+1}/2$. On the curve $\deg(\Delta_E\cdot e_E)=-2$,
since the self-intersection of the elliptic diagonal is zero.
The maps $g$ and $g^\dagger/N$ exhibit the isomorphism of Chow
summands. Nothing here requires injectivity on Chow groups
of a realization functor for $Y$.

\section{Application and the exact lattice denominator}
For $X$ from Section~1 we have $H^1(X)=0$ by the smooth model
construction in \cite{Cyc}, so $H^3(X)$ is primitive by duality.
The positive and negative eigenspaces are orthogonal and
nondegenerate for the intersection pairing. To see algebraicity
and adjointness of the eigenspace operation, let $f:X\to X_0$
be the resolution of the singular double cover. Pullback
identifies the negative deck parts, since the exceptional fibres at
each double-cover step have trivial action on their cohomology.
On the singular quotient use the regular inversion $\iota$ of
\cite{Rec}. The rational self-map $f^{-1}\iota f$ has graph acting
on pulled back classes by $f^*\iota^*$. Indeed resolve the graph
with two projections $a,b$ to $X$. Then $fb=\iota fa$ and
$a_*a^*=1$. Integration of a product of two pulled back classes
is integration on the fundamental class of $X_0$, since $f$ has
degree one. Inversion preserves this fundamental class. This gives
the asserted isometry, so half the sum with the identity acts as
the orthogonal projector onto $V$ on $H^3$.

Take the transpose of the ruled correspondence of \cite{Ruled},
compose on the source with $e_E$ and on the target with this
half-sum. Clear denominators and explicitly recompose with $e_E$
if necessary, choosing an integral representative in this corner.
More explicitly, if $u$ denotes an integral multiple of the
transposed correspondence and $R$ the graph acting by reciprocal
pullback, then one can take
\[
          g=(\Delta_X+R)\circ u\circ e_E .
\]
This choice uses the sum even at the prime two.
Its image in $V$ is nonzero by duality and the nonzero restriction
of the original map to $V$. It exhausts $V$ since $H^1(E)$
has no rational Hodge substructure of dimension one.
Formula~\eqref{square} applies with $r=1$, $D=M=3$. The resulting
idempotent acts only on degree three, where it is the orthogonal
projector. We do not equate it in Chow with a projector constructed
from the graph of inversion alone.

\begin{lemma}\label{denom}
Let $H$ be a unimodular alternating integral lattice and $S$ a
saturated rank-two sublattice with nondegenerate restriction. If
$U\subset S$ has index $b$ and its alternating matrix has elementary
scale $N>0$, then orthogonal projection from $H$ to $S_{\Q}$ has
least positive denominator $N/b$.
\end{lemma}
\begin{proof}
The alternating matrix of $S$ has scale $s=N/b$ by the determinant
of a two-dimensional basis change. The pairing map $H\to S^\vee$
is onto because $S$ is primitive and $H$ unimodular. Its composite
with the inverse rational form of $S$ gives the orthogonal
projection. Its image is exactly $s^{-1}S$. The intersection of
$H$ with $S_\Q$ equals $S$, proving minimality.
\end{proof}
Take $H=H^3(X,\zz)/{\rm torsion}$, $S=V_\zz$, and
$U=g_*H^1(E,\zz)$. Poincar\'e duality gives unimodularity and
\eqref{square} gives the scale, proving Theorem~\ref{principal}.
The smaller denominator is a cohomological statement. At primes
dividing $N/b$ no integral cycle gives this orthogonal projector
on the free lattice. At primes dividing $b$ but not $N/b$,
the constructed Chow formula alone need not be optimal.
For example, replacing $g$ by $mg$ multiplies both $N$ and $b$
by $m^2$. Thus the cohomological lower bound is invariant under
this change while the sufficient localization of the cycle formula
may become larger. In a symplectic basis $u,v$ of $H^1(E,\zz)$
the integer $N$ also equals $|\int_X g_*u\smile g_*v|$.
The index $b$ is the greatest common divisor of the two-row
minors of the matrix with columns $g_*u,g_*v$ in any integral
basis of $H$, by Smith normal form.

\section{Cycles on the projected powers}
Write $U=H^1(E)$. A potential Tate class over a number
field is an $\ell$-adic class fixed after a finite extension with
the indicated degree twist. We work in the image of the external product projector $p^{\boxtimes b}$.
Its cohomology is $U^{\otimes b}(-b)$, also over $\zz_\ell$
for $\ell\nmid N$, since the two splitting correspondences are
defined there and the cohomology of powers of $E$ is torsion free.
This avoids any assumption that the rest of the cohomology of
$X^b$ is torsion free. For $b=2a$ twist by $3a$ on $X^b$, leaving
$U^{\otimes 2a}(a)$ on $E^{2a}$. A projected diagonal is the cycle
$e_E$ viewed in $E^2$. Its K\"unneth tensor is the alternating
pair, up to an overall sign. Apply $g$ in both coordinates to
obtain a cycle in $\CH^3(X^2)$. External products and permutations
of these cycles give the pairing cycles for $X^{2a}$.
Permutation of odd classes gives only a sign.

\subsection{The invariant spaces}
For a non-CM elliptic curve the Hodge group is $\mathrm{SL}(U)$.
Indeed the connected group generated over $\Q$ by the Hodge circle
is reductive by polarizability and is contained in the symplectic
group of the plane. A proper connected reductive subgroup containing
this circle would be a torus, with extra rational endomorphisms.
The identification of rational endomorphisms of $H^1$ with elliptic
endomorphisms up to isogeny follows from complex uniformization.
In the CM case the group is the norm-one torus of the imaginary
quadratic endomorphism field, since it centralizes that field and
contains a nontrivial circle.

For the arithmetic analogue take a number field and pass to a
finite extension where all endomorphisms are defined. The following
argument uses the semisimplicity and endomorphism theorems of
Faltings \cite{Fal}. Pass further to the connected algebraic
monodromy group. In the non-CM case its commutant is scalar, so
its representation is absolutely irreducible by semisimplicity
and extension of the commutant equations. Its derived group is
$\mathrm{SL}_2$ since a proper Lie subalgebra of
$\mathfrak{sl}_2$ is solvable and a torus cannot act absolutely
irreducibly on a plane. In the CM case the two characters over a
splitting field have ratio of infinite order. Otherwise a further
finite extension gives all endomorphisms of the plane, contradicting
the endomorphism theorem. The determinant on $H^1$ is $\Q_\ell(-1)$,
so after the degree twist exactly the equal-multiplicity words in
these two characters survive. A connected Zariski closure does
not shrink on passage to a subgroup of finite index. This computes
all potential Tate tensors. The argument requires neither a
genericity assumption on the reciprocal parameters nor any
monodromy statement on the complementary rank-ten piece.

\subsection{An integral basis in the non-CM case}
For a basis $x,y$ on a free plane let
$\epsilon=x\otimes y-y\otimes x$. Index positions by $1,\ldots,2a$.
A matching is noncrossing if it has no two edges $i<j<k<l$
joining $i$ to $k$ and $j$ to $l$. Place an $\epsilon$ on each
matched pair, in increasing order. We claim these tensors generate
the intersection of the characteristic-zero invariant space with
the full tensor lattice integrally. The assertion includes the
prime two.

First, the trivial multiplicity for $\mathrm{SL}_2$ equals weight
zero multiplicity minus weight two multiplicity, by the weights of
each irreducible symmetric power. Thus it is
\[
          \binom{2a}a-\binom{2a}{a-1}
             =\frac{1}{a+1}\binom{2a}{a}.
\]
This counts the balanced words in $x,y$ with no prefix having
more $y$ than $x$, by reflection at the first violation. Such
words are in bijection with noncrossing matchings, by joining each
$y$ to the latest unmatched $x$. Order words lexicographically,
$x<y$. The least word in each tensor has $x$ at the left ends of
pairs and $y$ at right ends, with coefficient one. The square
minor at these words is triangular with diagonal one.
This proves saturation and the asserted basis. Every such tensor
has the required determinant character for the full linear group
in the arithmetic setting, so the argument works before passing
to an extension. The prime two here concerns saturated lifts of
characteristic-zero tensors. We do not identify the invariants
of an arbitrary residual Galois image.

\subsection{Endomorphism decorations for CM}
Let $\mathcal O=\End_{\bar k}(E)$ with discriminant $\Delta$.
In addition to $\epsilon$ allow one endpoint to carry the action
of an element of an integral basis of $\mathcal O$, using its
graph or transpose as dictated by the action on $H^1$. Over
a splitting field $\epsilon$ is the sum, with opposite signs, of
two elementary tensors in the opposite eigenlines. Endomorphisms
separate the two lines, so every balanced word occurs individually
in the span, by pairing opposite characters. There are
$\binom{2a}a$ such words.

For $\ell\nmid\Delta$ the algebra
$\mathcal O\otimes\zz_\ell$ splits over a finite unramified
extension of $\zz_\ell$ as the product of two copies of the new
coefficient ring. The idempotents are integral there. Each eigenline
is free of rank one and the alternating form pairs them perfectly
since the total form is unimodular. Both elementary tensors are
therefore obtained with unit coefficients. Faithfully flat descent
proves generation of the saturated lattice by the decorated pairings.
The same argument on Betti lattices localized at each good prime
gives the integral Hodge assertion away from $N\Delta$.
No division by the number of permutations or by $a!$ occurs.

For classes fixed over the original field rather than potentially,
rational descent follows by normalized trace. If all endomorphisms
are defined there, the integral cycle generators above are already
defined there. Otherwise the trace argument for integral classes
requires inverting the degree of the chosen field of definition.
For an elliptic curve the action on the CM order has image of order
at most two. Thus for base-field descent one may safely exclude
two as well when necessary.

\section{Supports, coniveau and an auxiliary variety}
For a smooth projective complex variety, a class has geometric
coniveau at least $c$ if it is supported on a closed subset of
codimension at least $c$. Hodge coniveau at least $c$ refers
to the largest rational sub-Hodge structure with both indices
at least $c$. The geometric filtration is contained in the Hodge
filtration in this sense, by resolution of supports and the
Gysin description \cite{Voi}.

For a curve correspondence as above, the projection of the
support of $g$ to $Y$ has codimension at least $r$, since
$\dim g=D-r$ for a component of a codimension $r+1$ cycle
on $E\times Y$. Thus every image of a single elliptic letter
is supported in codimension $r$. A determinant pair produced
from $e_E$ is a cycle of codimension $2r+1$ in $Y^2$.
The same is true for its endomorphism decorations.

\begin{proposition}\label{support}
For the elliptic summand in primitive degree $2r+1$ and its
$b$-fold tensor block, geometric and Hodge coniveau agree, with
rational coefficients. In particular the assertion holds for
the projected powers of $X$.
\end{proposition}
\begin{proof}
In the non-CM case the irreducible Hodge types in $U^{\otimes b}$
are the symmetric powers of degrees $b-2j$ with $j$ determinant
pairs. Their minimal Hodge index after the $b$ twists by $-r$
is $rb+j$. The sum of the copies with at least $j$ pairs is
spanned by tensors obtained by inserting $j$ alternating pairs
in every possible pattern. For a direct verification use
\[
 U\otimes\mathrm{Sym}^a U
  \simeq\mathrm{Sym}^{a+1}U\oplus
       (\textstyle\bigwedge^2 U)\otimes\mathrm{Sym}^{a-1}U
       \qquad(a\ge1).
\]
Multiplication projects to the first summand, split by
symmetrization. The second maps into the kernel by alternating
the new letter with one old letter and symmetrizing over the old
positions. The map is nonzero on a highest vector and dimensions
give equality. Induction supplies the asserted spanning by
permutations and insertions. Since the Hodge group is the full
special linear group, a nonzero subobject in an isotypic part
cannot have a higher minimal index.

In the CM case the two character lines over $\CC$ have opposite
Hodge types. In a word with multiplicities $a_1,a_2$ the minimal
index is $rb+\min(a_1,a_2)$. Every word with at least $j$
of each kind is spanned over $\CC$ by inserting $j$ decorated
pairs. These insertions are defined rationally using the
endomorphism basis, so spanning descends to $\Q$.

Applying the correspondences to these descriptions produces
supports of codimension at least
\[
            j(2r+1)+(b-2j)r=rb+j .
\]
Take a finite union for a spanning family. This proves the
required opposite containment, including the cases of trivial
or zero filtration. Together with the previous section this
proves Theorem~\ref{power}.
\end{proof}

For an arbitrary smooth projective auxiliary variety $B$, exterior
product of the splitting arrows with $\Delta_B$ gives a useful
exact reduction. Within the K\"unneth block
$\operatorname{im}(p)^{\otimes b}\otimes H^j(B)$ a specified
rational Hodge or Tate class is algebraic if and only if its
inverse image in $H^1(E)^{\otimes b}\otimes H^j(B)$ with the
corresponding twist is algebraic. Both directions follow by
acting with cycles. This reduction alone does not resolve mixed
Hodge or Tate questions involving arbitrary $B$.

\section{A rank-seven K3 factor and a single remaining class}
The five-row construction of \cite{Ruled} gives another use of the
elliptic projector. Let $S$ be any complex projective K3 surface
of Picard number fifteen. This includes the very general smooth
five-row model of that construction. Write $T=\operatorname{NS}(S)_{\Q}^\perp$.
We use $V$ as above or any elliptic summand with the two algebraic
arrows of Theorem~\ref{principal}.

\begin{proposition}\label{mixed}
In the rational blocks $V^{\otimes b}\otimes H^*(S)^{\otimes c}$,
all Hodge classes are algebraic for $c\le6$ and arbitrary $b$.
For arbitrary $c$ the same holds on each component with an even
number of $T$ factors. Algebraicity for all these blocks is
equivalent to algebraicity of the one line
\[
 \bigwedge\nolimits^7 T\ \subset\ H^{14}(S^7,\Q),
 \qquad \text{of type }(7,7).
\]
Over a number field with the indicated geometric Picard number
the same reduction works for rational potential Tate classes at
each coefficient prime, with the appropriate Tate twists.
\end{proposition}

\begin{proof}
The transcendental space has dimension seven. By Zarhin's theorem
\cite{Zar} its endomorphism field is totally real or CM and has
degree dividing seven. The CM case has even degree. In degree seven
the real embedding supporting the holomorphic form would have a
one-dimensional real space, whereas its real and imaginary parts
are independent in that space. Thus the field is $\Q$ and the
Hodge group on $T$ is $\mathrm{SO}(T)$.

On $T\oplus H^1(E)$ the Hodge group projects onto each factor.
The Lie algebra of the first factor is absolutely simple of
dimension 21. The second has dimension at most three. The kernel
of projection to the second, viewed in the first Lie algebra,
is an ideal. If zero, the dimension of the combined Lie algebra
would be at most three, contradicting surjectivity. Thus this
kernel is the whole first algebra. Connectedness gives the product.
Over number fields twist $T$ by one and retain the determinant
character of $H^1(E)$ for weight twists. The connected arithmetic
group of $T(1)$ is $\mathrm{SO}(T)$ by the K3 Mumford--Tate
theorem \cite{Tan}. The second projection has dimension at most
four. The same argument splits off the first factor. Taking
connected invariants computes potential classes, since the
component group is finite and passage to a finite extension
preserves the identity component.

The K3 projectors onto the point, the fundamental class and the
divisor part are algebraic. For the last take the inverse of the
intersection matrix of a divisor basis and its associated sum of
external products. Subtracting these three projectors from the
diagonal realizes the pairing tensor on $T$. The orthogonal
invariant theorem in the form of \cite[Theorem 2.16]{Var} leaves
only pairings and the volume in seven slots. The tensor statement
holds over each characteristic-zero coefficient field by scalar
extension and descent of linear spans. Two volume tensors are a
rational multiple of the determinant of pairings, by expansion in
an orthogonal basis. Hence in an even number of slots only pairings
are needed, and in fewer than seven slots no volume can occur.
The elliptic factor is handled by Theorem~\ref{power}. Their
external products prove sufficiency. Necessity follows by taking
$b=0,c=7$ and projecting onto the alternating tensor.
\end{proof}

This is an application of the determinant description of Varesco.
The independence argument is related to the separation of simple
factors in \cite{Real}. That work also permits adjoining the
specified real-multiplication abelian factors to the product of
the K3 surface and the elliptic curve under its own hypotheses.
The remaining question is whether this geometric family has more
structure than an arbitrary Picard-fifteen surface. Its double
cover supplies a rational quadratic constraint that is invisible
in the dimension count.

\section{The five-row quadratic space and its orientation}\label{orient}
There are three questions about the last line of Proposition~\ref{mixed}.
What quadratic space carries it? Over which field can a cycle span
it? Is there such a cycle? We can answer the first two directly.
For the third we give separate arguments in finite characteristic
and over $\CC$, specifying the preprint input in characteristic zero.

\subsection{A model over the ordered base}
Put $Q(x,t,y)=x^2+t^2+y^2-xty-4$. Use five independent parameters
$b_1,b_2,c_1,c_2,t$. Consider the minimal resolution $S$ of the
double cover of $\PP^1\times\PP^1$ given on the affine chart by
\begin{equation}\label{grid}
 w^2=f(x,y)=(x-b_1)(x-b_2)(y-c_1)(y-c_2)Q(x,t,y).
\end{equation}
Define
\[
 B=\prod_{a\in(b_1,b_2,c_1,c_2)}(a^2-4),\qquad
 L=t^2-4,\qquad D=\prod_{i,j=1}^{2} Q(b_i,t,c_j),
\]
with all four entries counted in $B$. Our base $\mathcal U$ is
affine five-space over $\zz[1/2]$ with $(b_1-b_2)(c_1-c_2)BLD$
inverted. In the five-row case of \cite{Ruled} the parameters are
\begin{equation}\label{rowfive}
 (b_1,b_2,t,c_1,c_2)=
 \big(\tau(h_1h_2),\tau(h_1/h_2),\tau h_3,
       \tau(h_4h_5),\tau(h_4/h_5)\big).
\end{equation}
The distinction between the ordered base and this cover matters
for the field of definition of the determinant.

For clarity, the discriminant of $Q$ in $y$ is $L(x^2-4)$.
This gives an irreducible curve, smooth in the affine chart,
whose projection ramifies at $x=\pm2$. At infinity the only point
is $(\infty,\infty)$, with tangent cone $u^2-tuv+v^2$ in reciprocal
coordinates. It is an ordinary double point. The other twelve
intersections are the four grid points and the eight intersections
with the curve. They are distinct and transverse by the units
specified above. The thirteen nodes form a finite \'etale scheme.
Blow up that scheme on the base surface and take the double cover
of the resulting surface $R$ along the disjoint strict transforms.
Locally the exceptional equation divides the old square root once.
Thus this produces a smooth proper family over $\mathcal U$,
of K3 surfaces by the double-cover canonical formula and
$\pi_*\mathcal O_S=\mathcal O_R\oplus K_R$.
For the deck involution $\iota$ put $W=H^2(S)^-$.
The pullback of $H^2(R)$ equals the invariant part by averaging
for a finite quotient. It is algebraic of rank $15$. Hence $W$
has rank seven, also on Picard jump loci where $T$ may be smaller.

\begin{proposition}\label{quadratic}
Over $\CC$, writing $U$ for the rational hyperbolic plane,
\[
 T\ \subseteq\ W\simeq U^2\perp\langle-2\rangle^3
       \ \hookrightarrow\ U^2\perp\langle-1\rangle^4 .
\]
The arrows are rational isometries onto subspaces for the actual
cup products. The first is onto if and only if $\rho(S)=15$.
\end{proposition}
\begin{proof}
Two rulings and thirteen exceptional curves give $H^2(R)$ form
$U\perp\langle-1\rangle^{13}$. Pullback multiplies all pairings
by two. Rescaling just one isotropic generator by $1/2$ identifies
$U(2)$ with $U$. The rational K3 lattice
$U^3\perp E_8(-1)^2$ is $U^3\perp\langle-1\rangle^{16}$, since
$E_8$ contains the standard even-sum lattice $D_8$ with finite
index \cite{Huy}. In each orthonormal negative pair take sum and
difference. This gives sixteen mutually orthogonal vectors of
square $-2$. Rational Witt cancellation now leaves the displayed
$W$. Reversing the same change of basis in four coordinates gives
the last embedding, with complement $\langle-2\rangle$. Finally
$T$ is perpendicular to every algebraic class. This proves its
inclusion and the equality criterion.
\end{proof}

\begin{theorem}[Orientation character]\label{orientation}
On $\mathcal U[1/\ell]$, the determinant of
$W_\ell(1)=H^2_{\mathrm{\acute et}}(S_{\bar s},\Q_\ell)^-(1)$
is the quadratic character
\begin{equation}\label{disc}
             \det W_\ell(1)=\chi_{BD}.
\end{equation}
Here $\chi_a$ denotes the character given by adjoining $\sqrt a$.
For \eqref{rowfive} this reduces to $\chi_D$.
Twisting \eqref{grid} by a unit $m$ multiplies the character by
$\chi_m$. These formulas concern the entire anti-invariant part.
\end{theorem}

\begin{proof}
\textbf{Bounding the possible characters.}
Start with $\ell=2$. The cup product after twisting makes the
determinant a sign character, unramified on $\mathcal U$ by smooth
proper base change. By the Kummer sequence its square class is a
unit modulo squares, since the coordinate ring is a localization
of a unique factorization domain and has trivial Picard group.
Such a unit is a product of $-1,2$ and the irreducible factors
of the inverted polynomial. Each $Q(b_i,t,c_j)$ is irreducible
by its nonsquare discriminant. There are no vertical prime factors
apart from $2$.

The two permutations within pairs and the interchange of axes
preserve the cover up to isomorphism. Hence the four $Q$ exponents
agree. Interchanging $b_1,b_2$ changes the sign of $b_1-b_2$
alone after regrouping the other factors into orbits. Since $-1$
is not a square in the rational function field, this difference
has even exponent. The argument for $c_1-c_2$ is identical.
Changing signs of $x,b_1,b_2,t$ preserves \eqref{grid} and
exchanges the two roots $\pm2$ in the corresponding parameters.
Using also the exchange of axes, we obtain exactly the following
list of candidates.
\[
             (-1)^u 2^v B^a L^d D^e,\qquad
             u,v,a,d,e\in\{0,1\}.
\]
Thus finitely many independent character evaluations will prove a
universal formula.

\textbf{Computing a sign.}
Let $q=p^n$ and let $\eta_q$ be the quadratic character extended by
zero. At an $\F_p$-point of the base write $s_n$ for the trace of
the $n$th power of geometric Frobenius on the \emph{untwisted}
anti-invariant cohomology. The trace formula gives
\begin{equation}\label{trcount}
 s_n=\#S(\F_q)-\#R(\F_q)
      =-2+\sum_{x,y\in\F_q}\eta_q(f(x,y)).
\end{equation}
Indeed, over a rational node the exceptional line is replaced in
the cover by a double cover of that line with two distinct branch
points. This is a smooth genus-zero curve over a finite field,
with $q+1$ points even for conjugate branch directions. A node
which is not rational contributes no rational points above it.
Thus exceptional fibres cancel in the difference. On $x=\infty$
the remaining one-variable sum is
$\sum_y\eta_q((y-c_1)(y-c_2))=-1$, by the ratio
$(y-c_1)/(y-c_2)$ which omits $1$. The other ruling gives $-1$
and the corner is a node. This proves \eqref{trcount}.

Compute elementary symmetric functions $e_i$ of the seven
eigenvalues from $e_0=1$ and
$i e_i=\sum_{j=1}^i(-1)^{j-1}e_{i-j}s_j$.
On division of each eigenvalue by $p$ the multiset is stable under
inversion. Thus $e_4/p^4=\epsilon e_3/p^3$ where $\epsilon$ is
the twisted determinant. We need only four sums when $e_3\ne0$.

\textbf{Five exact evaluations.}
The following small sums are reproduced by \texttt{orientation.cpp}.
The parameter column is the ordered word $b_1 b_2 c_1 c_2 t$.
Every entry is obtained by \eqref{trcount} and Newton's recurrence.
\begin{center}\small
\begin{tabular}{ccrrrrrrc}
\toprule
$p$&word&$s_1$&$s_2$&$s_3$&$s_4$&$e_3$&$e_4$&$\epsilon$\\
\midrule
5&14140&3&79&267&3991&$-25$&$-125$&$+$\\
5&01010&$-3$&$-41$&$-27$&$-169$&$-75$&375&$-$\\
5&01011&$-1$&$-9$&$-361$&3031&$-125$&$-625$&$+$\\
5&01140&1&31&121&1111&25&$-125$&$-$\\
7&01011&$-5$&$-17$&43&$-985$&$-49$&343&$-$\\
\bottomrule
\end{tabular}
\end{center}
For an independent implementation use the basis $1,X,\ldots,X^{n-1}$
and the relation $X^n=\sum_{i=0}^{n-1}r_iX^i$, where the integers
$\sum_i r_i p^i$ for $n=1,2,3,4$ are respectively $(2,8,7,32)$
at $5$ and $(3,11,12,60)$ at $7$. Successive powers of $X$
enumerate the nonzero vectors once before returning to $1$.
Alternating signs on this enumeration gives the quadratic character.

The sign triples $(\eta_p(B),\eta_p(L),\eta_p(D))$ are, in order,
$(+++),(++-),(+-+),(-++),(++-)$. At $5$ the signs of $-1,2$
are $+,-$. The first four rows therefore force $v=0$, $e=1$,
$d=0$, $a=1$. At $7$ the signs of $-1,2$ are $-,+$, so the
last row gives $u=0$. This proves \eqref{disc} at $2$.

\textbf{Independence of the coefficient prime.}
At each closed point in common good characteristic the trace
calculation for all extension degrees is independent of $\ell$.
Newton's recurrence through degree seven therefore identifies the
determinants even if $e_3=0$. Chebotarev density for the connected
normal arithmetic base gives equality of the two finite characters
on $\mathcal U[1/\ell]$. In \eqref{rowfive} every factor
$(\tau z)^2-4=(z-z^{-1})^2$ is a square. Finally the twist acts
through the deck involution, so contributes $\chi_m^7=\chi_m$.
\end{proof}

\begin{corollary}[Unordered roots]\label{unordered}
Replace the two split quadratic factors in \eqref{grid} by
arbitrary monic separable quadratics $P(x),R_0(y)$ on the same
good locus, and interpret $B,D$ symmetrically in their roots.
Formula \eqref{disc} is unchanged. In particular for
$P(x)=Q(A_1,A_2,x)$ and $R_0(y)=Q(A_4,A_5,y)$ the answer is
$\chi_D$ already over the field of the $A_i$.
\end{corollary}
\begin{proof}
The simultaneous resolution used above needs only the finite
\'etale scheme of nodes, so descends to the coefficient space.
On the connected cover ordering the two pairs, the quotient of
the actual character by $\chi_{BD}$ is trivial. It therefore
factors through the deck group $\mathfrak S_2^2$. Exchange of
axes forces its two exponents to agree. The sole possible extra
factor is the sign of the product of the discriminants.

Take $p=5$, $P=x^2+3$, $R_0=y(y-1)$, $t=0$. Only $P$ is
irreducible. The character of $B=P(2)P(-2)R_0(2)R_0(-2)$ is
negative. At either root of $P$ the value of $Q$ is $y^2-7$,
so $D$ is a nonzero square. Equation~\eqref{trcount} gives
$(s_1,s_2,s_3,s_4)=(1,-9,361,3031)$ and $(e_3,e_4)=(125,-625)$.
Thus $\epsilon=-1$, excluding the extra sign. Finally
$Q(a,b,\pm2)=(a\mp b)^2$, proving the last assertion without
adjoining the roots.
\end{proof}

\subsection{The sixteen forbidden products}
On the torus of \eqref{rowfive} one has the identity
\begin{equation}\label{sixteen}
 D=h_1^{-8}\!\!
   \prod_{\sigma_2,\ldots,\sigma_5=\pm1}
   \left(1-h_1\prod_{i=2}^5 h_i^{\sigma_i}\right).
\end{equation}
Indeed $\tau a-\tau b=a^{-1}(1-ab)(1-a/b)$, so
\[
 Q(\tau a,\tau b,\tau c)
  =a^{-2}\prod_{\delta,\epsilon=\pm1}(1-ab^\delta c^\epsilon).
\]
Take $a=h_1h_2^{\sigma_2}$, $b=h_3$,
$c=h_4h_5^\kappa$ and multiply over the choices of
$\sigma_2,\kappa$. The last two signs are
$(\epsilon,\kappa\epsilon)$, each pair obtained once for each
fixed $\sigma_2,\delta$. This proves \eqref{sixteen}.

These are exactly the forbidden transversal products in the
reciprocal construction, taking one representative per inverse
pair. Each divisor is simple and the sixteen are distinct, so
the sign remains nontrivial on the generic five-row base. A
relative cycle over this base cannot realize a nonzero volume
without changing the field. The sign is recorded by the
double cover branched along these divisors on the torus.
At a Picard jump the formula for $\det T_\ell(1)$ requires removing
the determinant on the additional algebraic part of $W_\ell(1)$.

\section{Algebraicity, mixed fibres and comparison with Zheng}
\subsection{What follows from the quadratic-locus preprint}
We isolate an external input. Let (QH) denote the ordinary
rational Hodge assertion of \cite[Theorem 1.2]{OAI} for powers
of complex projective K3 surfaces with $T$ isometrically contained
in $U^2\perp\langle-1\rangle^4$. The paper states a stronger
generalized Hodge assertion as well. We check its lattice
hypothesis here. For a derivation of the ordinary assertion
within this paper see Theorem~\ref{Cproof} and
Corollary~\ref{innerQH}. We do not use the generalized assertion. This is the September quadratic-locus
preprint. The withdrawn general assertion for products of
arbitrary K3 surfaces \cite{OAIwithdrawal} is not an input.

\begin{theorem}[Consequences of (QH)]\label{conditional}
Assume (QH). Every smooth fibre of \eqref{grid}, including all
Picard jumps, satisfies the rational Hodge conjecture on every
self-power. The line $\bigwedge^7 W$ is algebraic. Over a number
field $k$ an algebraic generator of the twisted line can be taken
over $k(\sqrt{BD})$, and no smaller extension suffices if $BD$
is nonsquare. All rational potential Tate classes on self-powers
are algebraic.

For any finite list of such fibres of geometric Picard number
fifteen, with repetitions, all rational Hodge classes in the
product of their cohomologies tensored with $V^{\otimes b}$ are
algebraic, for arbitrary $b$. Over number fields the same holds
for rational potential Tate classes.
\end{theorem}

\begin{proof}
Proposition~\ref{quadratic} verifies the lattice condition in (QH) even if $T$ drops in
rank. The anti-invariant space always has extreme Hodge numbers
$1,1$ and middle number five, so its top exterior power has type
$(7,7)$. The projector to it uses $(1-\iota)/2$ in each slot,
followed by $(7!)^{-1}\sum_{\sigma\in\mathfrak S_7}
\operatorname{sgn}(\sigma)\sigma$. These operations are algebraic.

A cycle defined over $\CC$ on a variety over $\bar k$ can be
replaced by one over $\bar k$ with the same class. Spread its
components over a connected smooth variety of finite type over
$\bar k$, shrink for flatness and specialize at a $\bar k$-point.
The cohomology of the constant ambient family is constant, and
the family of cycle classes is locally constant. Apply Betti--\'etale
comparison. The resulting cycle is defined over a finite extension.
Over $k(\sqrt{BD})$ its cohomology class is fixed by
Theorem~\ref{orientation}, so the normalized trace from a common
finite extension preserves the class. Conversely, definition over
an extension forces the character there to vanish. The K3
Mumford--Tate theorem \cite{Tan} identifies rational potential
Tate tensors with the scalar extensions of Hodge tensors, proving
the self-power claim.

For clarity we give the multiple-fibre argument. Group the
rank-seven spaces $T_i=W_i$ by Hodge isomorphism, initially
ignoring the form. The following simple-factor argument also
appears in \cite[Lemma 6A.2]{RSt}. The connected Hodge group
projects onto $\mathrm{SO}(T_i)$ in each slot. Its semisimple
Lie algebra over an algebraic closure is a sum of simple ideals.
Each projection picks just one such ideal isomorphically, since
the target is simple and distinct ideals commute. If two slots
pick the same ideal, their vector representations are equivalent:
type $B_3$ has no nontrivial diagram symmetry. An intertwiner
exists over $\Q$, since the space of intertwiners is the kernel
of rational linear equations and extends by scalars. It is a
Hodge isomorphism by connectedness and irreducibility. Conversely
a Hodge isomorphism identifies the group actions. Thus one
independent special orthogonal group occurs per class. The
elliptic group has no such simple quotient, as in
Proposition~\ref{mixed}.

It remains to realize each identification by a cycle. Pullback
of the second form by a Hodge isomorphism $g$ is $\lambda$ times
the first, because $\End_{\rm Hdg}(T_i)=\Q$. The two spaces have
the same rational Gram matrix $G$ in suitable bases by
Proposition~\ref{quadratic}. Taking determinants in
$g^tGg=\lambda G$ gives $(\det g)^2=\lambda^7$, so
$\lambda=(\det g/\lambda^3)^2$. Rescale $g$ to an isometry.
Witt extension in the rational K3 lattice extends this to the
full second cohomologies. The complements have type $(1,1)$,
so the extension is Hodge. Buskin's theorem \cite{Bus} makes it
algebraic, and the algebraic projectors recover $g$. Moving
each slot to a representative now reduces the invariants to
pairings and volumes there, together with the elliptic cycles.
This proves the Hodge claim. For the arithmetic assertion use
the product theorem for abelian motives \cite{Com} with the K3
and elliptic Mumford--Tate theorems. The K3 second cohomology
belongs to this category by the motivated Kuga--Satake
correspondence. The elliptic summand comes with algebraic arrows.
Thus connected invariants are obtained by scalar extension as
above. Descent of classes fixed over a smaller number field uses
normalized trace again.
\end{proof}

\begin{corollary}[A larger geometric locus]\label{rationalbase}
Assume (QH). Let a complex projective K3 surface admit a
generically finite morphism of degree two to a smooth projective
rational surface of Picard number $r\ge14$. All its powers satisfy
the rational Hodge conjecture. In the case $r=\rho(S)=15$ such
surfaces can be used together with the fibres of \eqref{grid} in
the mixed assertion of Theorem~\ref{conditional}.
\end{corollary}
\begin{proof}
The rational intersection form of the target is
$U\perp\langle-1\rangle^{r-2}$. Indeed a common resolution with
$\PP^2$ gives an isometry after adding one negative unit for each
point blowup on either side. Cancel common negative lines. The
remaining $\langle1,-1\rangle$ is a hyperbolic plane over $\Q$.
Pullback is injective and scales the form by two by the projection
formula. Hence $T$ is perpendicular to a copy of
$U\perp\langle-2\rangle^{12}$. The computation of
Proposition~\ref{quadratic} identifies this complement with the
eight-dimensional quadratic space of (QH). When $r=\rho(S)=15$
one more orthogonal vector of square $-2$ is removed and the
rational form in the mixed proof is unchanged.
\end{proof}

\subsection{Back to the reciprocal fourfold}
The same determinant controls the distinguished rank-seven
character of the fourfold itself. This last passage requires the
geometric correspondence of \cite{Ruled}, beyond a comparison
of dimensions. Let $Y_5$ be its smooth reciprocal model before
the reduction by two dimensions. Put $J\subset H^4(Y_5)$ for the
negative deck character with reciprocal eigenvalue $-1$.
On the good open, \cite[Theorems A and B]{Ruled} gives an
algebraic isomorphism on realizations
\[
                  C:J(1)\xrightarrow{\ \sim\ } W.
\]
In particular $\det J_\ell(2)=\chi_D$ over the ordered row data.

We explain why a cycle construction in one direction suffices
for both. Project to the anti-deck part on the source. On this
part the reciprocal graph acts by an involution. Indeed this
cohomology is pulled back from the singular quotient as proved
in \cite{Ruled}. On a resolution of the graph the two projections
to the quotient differ by reciprocity, so pullback along the
second projection and pushforward along the first induce that
same involution. The graph is symmetric since the rational map
is its own inverse. Sandwiching its negative eigenspace projection
between the deck projectors thus gives a self-adjoint algebraic
projector on cohomology with image $J$. In particular the cup
product restricted to $J$ is nondegenerate. The anti-deck
projector on $S$ is also self-adjoint. Insert both projections
in $C$. Its transpose $C^\dagger$ is the adjoint on these
spaces and is an isomorphism by nondegeneracy. Therefore
$(C^\dagger C)^{-1} C^\dagger$ is algebraic on realizations:
the inverse of the invertible endomorphism $C^\dagger C$ is
a polynomial in that endomorphism by Cayley--Hamilton.
Acting separately on all tensor positions now transports the
volume problem, its positive answers under (QH), and the
unconditional pairing constructions of Proposition~\ref{mixed}.
The transported volume on $Y_5^7$ has codimension fourteen.
This argument proves no equality of Chow projectors in degree
four and does not address the complementary character.

\subsection{A finite-field construction independent of (QH)}
\begin{proposition}\label{finitevolume}
At every closed point of $\mathcal U$ the line
$\bigwedge^7(W_\ell(1))$ is spanned by an algebraic class for
$\ell$ different from the residue characteristic. A cycle can
be defined over the extension cut out by \eqref{disc}.
\end{proposition}
\begin{proof}
On the twisted space write $W_\ell(1)=A\perp M$, where $A$ is
the anti-invariant divisor span over the algebraic closure.
It is nondegenerate by the Hodge index theorem using an invariant
ample class. Its projection is algebraic by the inverse Gram
matrix. Write $F$ for normalized Frobenius. The Tate theorem for
divisors on K3 surfaces in odd characteristic \cite{MP} excludes
any root of unity as an eigenvalue on $M$: a corresponding
eigenvector would be fixed over an extension and would lie in
$A$. Hence $F-F^{-1}$ is invertible on $M$. It is skew-adjoint
and algebraic there, using the Frobenius graph divided by the
field size, its transpose and the projector to $M$.

The pairing turns this skew operator into an algebraic alternating
tensor in $M\otimes M$. Its matrix is nonsingular, hence
$\dim M=2r$ and its $r$th exterior product is nonzero by a
symplectic basis computation. Wedge this tensor with a basis of
$A$ consisting of projected divisor classes. The result spans
the required line, also when $r=0$. All operations are products,
permutations and algebraic correspondences. Trace to the
orientation field as before. Frobenius depends on the closed
point, so this construction does not lift the cycle to a
characteristic-zero fibre.
\end{proof}

\subsection{What can be transported from Zheng's quartic?}
Zheng \cite[Theorem B and Proposition 2.2]{Zhe} works with a
rank-$21$ primitive quartic pencil. Its determinant character is
$\chi_{1-u}$ in his parameter $u$. He claims a relative Chow
isomorphism to a Tate motive times this Artin character, using
a comparison of compactifications and the algebraic volume
construction in \cite[Theorem 16.1]{ZheVol}. A determinant
character by itself proves no such Chow isomorphism.
Here the rank is seven, the character is \eqref{disc}, and
Theorem~\ref{conditional} concerns cycle classes. For the
stronger relative Chow statement we separately prove
finite-dimensionality in Theorem~\ref{kim9}.

Here is a precise possible transfer. Suppose a smooth quartic
member $Y$ has Picard number fifteen and its primitive volume is
algebraic, as predicted by that preprint. Write
\[
 H^2_{\rm prim}(Y)=A_0\perp T_Y,\qquad
 A_0=\operatorname{NS}(Y)_\Q\cap H^\perp,\quad \dim A_0=14,
\]
where $H$ is the hyperplane class. Choose a rational divisor basis
of $A_0$ and its dual for the intersection form. Contract the
first fourteen positions of the primitive volume against these
dual divisors by intersection and pushforward. In a basis adapted
to the decomposition all terms except those matching the chosen
ordered duals vanish. The surviving terms are a nonzero multiple
of the alternating tensor on $T_Y$. Thus an algebraic Hodge
isomorphism $T_Y\to T_S$ suffices for transfer. A rational Hodge
isometry suffices by Witt extension and \cite{Bus}.

For a Picard-one quartic this direct transfer is impossible.
Its transcendental Hodge structure is simple: a proper summand
missing the holomorphic form has type $(1,1)$, contradicting
the divisor theorem, and polarizability supplies complements.
A nonzero Hodge map to or from the simple seven-dimensional
transcendental structure would then be an isomorphism, impossible
by ranks. We have no matching Picard-fifteen specialization.
The common feature is the role of a volume after orthogonal
invariant theory, not an identification of the two variations.

\section{Characteristic zero without the quadratic-locus input}\label{jumps}
We first locate the part of the family accessible by a published
Kuga--Satake theorem. We then exhibit these jumps directly in the
branch parameters and determine how frequently their periods occur.

\begin{theorem}\label{floccari}
For a complex fibre of \eqref{grid} with $\rho=16$ write
\[
 W=T\perp\Q v,\qquad (v,v)=-2d,
\]
rescaling the rational generator so that $d$ is a positive squarefree
integer. A rational isometric embedding
\begin{equation}\label{flocembed}
 T\hookrightarrow U^3\perp\langle-m\rangle
 \qquad(m\in\zz_{>0})
\end{equation}
exists precisely when $d\not\equiv7\pmod 8$. It always exists for
$\rho\ge17$ and never for $\rho=15$.

Whenever \eqref{flocembed} exists, the Kuga--Satake correspondence
is algebraic and the rational Hodge conjecture holds for all
self-powers. In particular $\bigwedge^7 W$ is algebraic. Over
number fields the self-power potential Tate assertion and the
exact field for the line in Theorem~\ref{conditional} follow in
these cases without (QH).
\end{theorem}
\begin{proof}
The signature of $T$ is $(2,r-2)$, with $r=22-\rho$. For $r=7$
the target has the wrong positive index. For $r=6$ the image must
meet a maximal rational isotropic three-plane of the target in
dimension at least two. Conversely, an isotropic plane splits
off $U^2$ by Witt decomposition. Of the remaining two orthogonal
negative lines put one in the third $U$ and the other in
$\langle-m\rangle$, after clearing denominators by a square.
Here and below $U$ represents every rational number $a$ by the
vector $(1,a/2)$ in a hyperbolic basis.

Suppose now that $r=6$. By the Hodge index theorem the extra
divisor direction in $W$ is negative. Its normalization uses
exactly the square class of $-(v,v)/2$. If $T$ contains $U^2$,
cancel these two planes in the two decompositions of $W$ from
Proposition~\ref{quadratic} and the statement. The ternary form
$\langle-2\rangle^3$ must represent $-2d$. Conversely any such
vector can be carried to $v$ by Witt extension, carrying the two
orthogonal hyperbolic planes into $T$. The resulting condition is
that $d$ be a sum of three rational squares. By the three-square
theorem \cite{HW} all squarefree $d\not\equiv7\bmod8$ are represented
integrally. If $d\equiv7\bmod8$, clearing denominators gives a
sum of three integer squares equal to $dn^2$. Whenever $n$ is
even all three entries must be even by reduction modulo four.
Dividing repeatedly gives an odd $n$ and the impossible residue
seven modulo eight.

For $r\le3$ use one plane for each diagonal entry. For $r=4$
reserve one negative line for $\langle-m\rangle$ and proceed in
the same way. For $r=5$ Meyer's theorem on indefinite rational
quadratic forms \cite{Cas} gives an isotropic vector, hence a
hyperbolic plane. The residual signature is $(1,2)$, so put one
negative line in $\langle-m\rangle$ and the remaining entries
in the two available planes.

Apply Floccari's published Theorem~5.11 \cite{Flo} to this
isometric embedding. Projection to the line and the arithmetic
descent now use only the projector, trace and Mumford--Tate
arguments in the first two paragraphs of the proof of
Theorem~\ref{conditional}. Failure of \eqref{flocembed} only
limits this application of Floccari's theorem.
\end{proof}

\paragraph{The CM case.}
Whenever $\End_{\rm Hdg}(T)$ is a CM field, the self-power Hodge
assertion also follows independently of \eqref{flocembed}, by
the CM argument of Ram\'on-Mar\'i \cite{Mari} with the isometry
theorem \cite{Bus}. Indeed the complexified Hodge group acts in
paired standard and dual representations of general linear groups
by Zarhin's description. Their tensor invariants are generated
by pairings between dual constituents. The projectors selecting
the constituents belong to the scalar extension of the
endomorphism field. To realize that field, denote its conjugation
by a bar. The elements $u$ with $u\bar u=1$ span the field over
$\Q$. One verification uses $u(t)=(1+ta)/(1-ta)$ with
$\bar a=-a$ and $t\in\Q$. A linear functional vanishing on
these values kills $1,a,a^2$ by comparing the Taylor coefficients
of the rational function at zero. Polarization gives all products
$ab$ of imaginary elements, which span the real subfield by
fixing any nonzero imaginary $a$. This proves spanning. Such
$u$ are Hodge isometries and extend by the identity on divisors,
so Buskin supplies cycles. Rational descent of the invariant
spanning statement is linear algebra. This use of \cite{Mari}
is confined to the CM case.

\begin{corollary}[Two explicit splitting conditions]\label{splitcurves}
Any fibre in $\mathcal U_{\CC}$ satisfying
\[
 c_1+c_2=tx_0,\qquad c_1c_2=x_0^2+t^2-4
\]
for some $x_0$ satisfies the conclusions of
Theorem~\ref{floccari} on cycles. The same holds after exchanging
$b$ and $c$. If both conditions hold then $\rho\ge17$.
\end{corollary}
\begin{proof}
The vertical line $x=x_0$ meets the nodal $(2,2)$ curve in the
distinct points $(x_0,c_j)$ because
$Q(x_0,t,y)=(y-c_1)(y-c_2)$. The condition $D\ne0$ excludes
$x_0=b_i$. At each point the line has tangent different from
both branch tangents, since the two roots are simple and the
other component is horizontal. These two nodes account for all
four intersections counted with multiplicity. Its strict
transform in $R$ therefore misses the branch and has square
$0-1-1=-2$. The unramified double cover of this projective line
is a disjoint pair of rational curves $C_+,C_-$ over $\CC$.
They are exchanged by $\iota$, each has square $-2$ by adjunction,
and $v_x=[C_+]-[C_-]$ lies in $W$ with square $-4$. This gives
$d=2$ if the jump has rank one.

Under the exchanged condition the horizontal line $y=y_0$ also
splits. Its intersection with the first line is away from the
branch since $y_0\ne c_j$ and $Q(x_0,t,y_0)\ne0$. Label its
lifts so that the two positive lifts meet. The negative lifts
meet at the other point above the crossing. The resulting two
difference classes have Gram matrix
$\left(\begin{smallmatrix}-4&2\\2&-4\end{smallmatrix}\right)$,
of determinant twelve. Thus both are independent of each other
and of the invariant divisor classes.
\end{proof}

The first condition defines a divisor on $t\ne0$ by eliminating
$x_0=(c_1+c_2)/t$. In row coordinates one can impose $h_4=h_3$
and take $x_0=\tau h_5$, since
$\tau(ab)+\tau(a/b)=\tau(a)\tau(b)$ and
$\tau(ab)\tau(a/b)=\tau(a)^2+\tau(b)^2-4$.
Likewise $h_2=h_3$ gives the second condition with $y_0=\tau h_1$.
The simultaneous choice $(h_1,\ldots,h_5)=(2,3,3,3,5)$ is good.
The parameters $t,x_0,y_0$ vary independently in the simultaneous
construction, giving a locus of dimension three.

\begin{proposition}[Density for each square class]\label{dense}
For every fixed positive squarefree $d$, the fibres with $\rho=16$
and extra divisor direction of square $-2d$ up to rational squares
are dense in $\mathcal U(\CC)$ for the analytic topology. Very
general fibres have $\rho=15$.
\end{proposition}
\begin{proof}
Work in a small marked neighbourhood. The period lies in the
space of oriented positive real two-planes in $W_{\mathbb R}$
with its type IV complex structure. This has dimension five.
We show that the period map is open.

By local Torelli for K3 surfaces \cite{Huy} equal marked periods
in a sufficiently small deformation neighbourhood give the same
marked surface. We can recover its map to $\PP^1\times\PP^1$
from the two marked ruling classes. Indeed, for the pullback
$F_i$ of a ruling on $R$ the double cover gives
\[
 H^0(S,\pi^*\mathcal O_R(F_i))=
 H^0(R,\mathcal O_R(F_i))\oplus H^0(R,K_R+F_i).
\]
The first summand has dimension two. The second vanishes because
$(K_R+F_i)\cdot F_i=-2$ and $F_i$ is nef. The first Chern class
determines each line bundle since $H^1(S,\mathcal O_S)=0$.
Consequently both pencils and their product map are determined
up to changes of coordinates. Its divisorial branch set is recovered
from the degree-two function field extension. The unique $(2,2)$
component has node over $(\infty,\infty)$, and its normalization
has branch values $\{2,-2\}$ in each projection. A projective
coordinate fixing infinity and preserving this pair has only two
choices. Once they are fixed the coefficient of $xy$ determines
$t$, and the four lines determine the two ordered pairs up to
permutation. Hence the local period map has discrete fibres.
A holomorphic map between manifolds of equal dimension with
isolated fibres is open by the local finite mapping theorem
\cite{GR}.

The planes perpendicular to a nonzero rational negative vector
form a complex hypersurface. Avoiding the countably many such
hypersurfaces gives $\rho=15$ by the divisor theorem. To see the
density assertion, choose a real vector of square $-2d$ perpendicular
to any given plane. Rational vectors of that exact square are
dense on the affine real quadric. Indeed $U$ supplies a rational
point $a$, and the second intersection with the line $a+s u$
is at $s=-2(a,u)/(u,u)$, a rational parametrization off the
proper tangent section. Approximation of $u$ by rational vectors
gives the assertion, including the exceptional section by
continuity. Orthogonally projecting a positive basis off an
approximating vector gives nearby positive planes on the
corresponding hypersurface. Inside this hypersurface the additional
independent rational orthogonality conditions are proper analytic
subsets. Avoid their countable union by Baire's theorem. The
openness just proved gives the assertion on the base.
\end{proof}

Thus even a single admissible square class yields analytically
dense unconditional cases. A single excluded class yields an
equally dense set where this embedding test gives no answer.
This observation makes it essential to specify a uniformity
condition before passing to a generic volume.

\section{How much of the quadratic-locus argument is needed?}\label{curveinput}
For the volume alone we can stop at a geometric input substantially
earlier in the argument of \cite{OAI}. We give the details because
the jump from eight to seven dimensions changes the relevant
spin representation.

\begin{lemma}[Closing a chain of curve tensors]\label{spintrace}
Let $X$ be a complex projective K3 surface with transcendental
space $M$ of dimension $n=7$ or $8$ and Hodge group
$\mathrm{SO}(M)$. Suppose a correspondence on $X\times C_1\times C_2$
for smooth projective curves induces a nonzero map
\[
 M\longrightarrow H^1(C_1,\Q)\otimes H^1(C_2,\Q).
\]
Then $\bigwedge^n M\subset H^{2n}(X^n,\Q)$ is algebraic.
\end{lemma}
\begin{proof}
The argument uses the elementary spin representation theory in
\cite{FH} and the curve source viewpoint of \cite[\S7]{OAI}.
Let $H=H^1(C_1)\oplus H^1(C_2)$. The Lie algebra of the connected
Hodge group of $M\oplus H$ is reductive by polarizability. Its
surjection to $\mathfrak{so}(M)$ splits as one rational simple
ideal $\mathfrak g$ mapping isomorphically onto this absolutely
simple algebra and a commuting kernel. Let $H_a=\mathfrak g H$.
It is a rational Hodge summand since the ideal is normal and the
complement is the fixed space. Use the Poincar\'e forms to identify
one tensor leg with a dual, keeping the twist. The correspondence
is a $\mathfrak g$-map $M(1)\to\End(H)$.

We check which representations can occur. Normalize the infinitesimal
Hodge circle by dividing its derivative by $i$, so that on $M$
its eigenvalues are $2,0,-2$ and on $H$ they are $1,-1$.
Its $\mathfrak g$ component is conjugate over $\CC$ to the Cartan
element $(2,0,\ldots,0)$ in standard orthogonal coordinates. The
commuting kernel component is semisimple and acts on the multiplicity
spaces. On a constituent of highest weight $\lambda$ the spread
of eigenvalues of the first component is $4\lambda_1$ by the Weyl
orbit of the highest weight. In type $D_4$ one can reverse the
first and a second sign together. Restrict to one eigenline in the
multiplicity space. The kernel component adds a constant, so
$4\lambda_1\le2$. Nontrivial dominant weights in types $B_3,D_4$
with this bound have all absolute coordinates $1/2$, by the
integral or half-integral weight lattice and dominance. These are
the spin module in dimension seven and the two half-spin modules
in dimension eight. Their extreme eigenvalues are already $1,-1$.
Thus the added constant is zero on all of $H_a$.

Consequently every rational endomorphism of $H_a$ commuting with
$\mathfrak g$ is Hodge, since it commutes with the circle.
It is algebraic on the curve summands by the divisor theorem on
products of curves. The same holds after complexification as a
linear combination of rational correspondences, since the
commutation conditions are rational linear equations. The curve
degree-one projectors are algebraic by subtracting the point
projectors from the diagonal. No nontrivial standard representation
occurs in a spin module or a trivial module. Thus the original
nonzero map has a nonzero block between two spin copies in $H_a$.

Here are the multiplicities used in this block. In dimension
seven $\End(S)$ is the even Clifford algebra as an orthogonal
Lie algebra module, hence decomposes as
$\bigoplus_{j=0,2,4,6}\bigwedge^j M_{\CC}$.
Only $\bigwedge^6$ is standard, and Clifford multiplication by
a vector on either extension of $S$ realizes this copy.
In dimension eight the full Clifford algebra is
$\End(S^+\oplus S^-)$ and the odd part is the sum of the two
off-diagonal blocks. Only exterior degrees one and seven are
standard. Multiplication by a nonisotropic vector is invertible
and exchanges the halves, so each off-diagonal block contains
one copy. These decompositions follow by antisymmetrizing
Clifford products, using duality in complementary degrees and
the usual splitting in the middle degree for even dimension.

Project to a nonzero block using the preceding endomorphisms.
In dimension seven we may identify its source and target by an
intertwiner. In dimension eight transposition for the curve
pairing supplies the reverse arrow, moving dual copies back by
intertwiners. Indeed the half-spin modules for $D_4$ are self-dual.
By multiplicity one these arrows are nonzero scalar multiples
of Clifford multiplication in the indicated directions.
Take $n$ copies of the original correspondence, using alternating
directions in dimension eight. Contract the output and input of
successive arrows, closing the last with the first. This is
ordinary matrix trace up to the fixed sign from ordering the
odd cohomology factors. Every contraction uses a curve pairing
and a correspondence, so the resulting functional is algebraic
with complex coefficients. The twists give a functional on
$M(1)^{\otimes n}$ of weight zero.

Antisymmetrize and evaluate on an orthogonal basis of nonzero
norms. Distinct basis vectors anticommute. The result, up to a
nonzero scalar, is $n!$ times the trace of the Clifford product
of all basis vectors on a single spin copy or a single half.
This product commutes with the even Clifford algebra and is
invertible, hence is a nonzero scalar on that copy. Taking the
trace on both halves at once in dimension eight would cancel
the two contributions. Finally the projector onto $M$ on a K3
surface is algebraic by subtracting the point projectors and
the divisor projector formed with the inverse intersection
matrix. Poincar\'e duality and alternation therefore give a
nonzero algebraic class in the desired line. A nonzero complex
linear combination of projected rational cycles has at least
one nonzero rational term.
\end{proof}

\paragraph{The geometric input (C).}
Put $M_8=U^2\perp\langle-1\rangle^4$. In some open ball in its
period domain suppose that in every nonempty subball, outside
any prescribed countable union of proper closed analytic subsets
of the subball, one can
find a period of a projective K3 surface $X$ with $T_X$ rationally
isometric to $M_8$, full special orthogonal Hodge group and a
curve correspondence as in Lemma~\ref{spintrace}. Periods are
identified by rational isometries throughout.

\begin{theorem}\label{weakinput}
Assume (C). Every complex fibre of \eqref{grid} has algebraic
volume $\bigwedge^7W$. In particular the Picard-fifteen assertions
of Theorem~\ref{conditional}, including the mixed assertions and
descent over number fields, follow using (C) in place of (QH).
\end{theorem}
\begin{proof}
Fix the target fibre. Denote the pullbacks of the exceptional
curves of $R$ by $e_1,\ldots,e_{13}$ and put
\[
 a=(e_1+e_2-e_3-e_4)/2,\qquad
 L_0=H^2(S,\Q)^+\cap a^\perp .
\]
Then $a^2=-2$. It matters that we have removed a direction
orthogonal to an ample class. Indeed the pullback of
$N(F_1+F_2)-\sum E_i$ from $R$, with $E_i$ the exceptional curves
there, is ample for $N$ large by relative ampleness on the blowup
and finiteness of $\pi$, and belongs to $L_0$. Removing just one
effective exceptional curve would forfeit this argument.
The rank-fourteen space $L_0$ has perpendicular
$M'=W\perp\Q a\simeq M_8$.

By local Torelli take a small marked deformation ball preserving
$L_0$, with periods open in the six-dimensional domain of $M'$.
The integral ample class just chosen remains ample after shrinking.
The marked family is locally projective, since the integral class
lifts to a line bundle on the small ball by the relative exponential
sequence and a large power embeds the family. On every fibre the
projector onto $M'$ is algebraic using the marked divisor classes
and the inverse Gram matrix of $L_0$.

In this ball consider effective dimension-eight cycles in the eighth
power. For each fixed degree their relative Chow space is proper
over the ball. One can use the projective embeddings just chosen
and pull back the universal projective incidence spaces for
cycles contained in a given projective fibre. The cycle class in
the marked cohomology is locally constant on each connected
component \cite{Voi}. The locus where some cycle has nonzero
projection onto $\bigwedge^8 M'$ is therefore a countable union
of closed analytic images by the proper mapping theorem \cite{GR}.
Here the projector in cohomology is constant under the marking.
Allowing rational cycles gives the same locus by linearity.

Suppose each image were proper. The rational orthogonal group of
$M_8$ has dense orbits on the period domain. Indeed any real
isometry is a product of reflections, which can be approximated
by reflections in rational nonisotropic vectors. The real group
is transitive on oriented positive planes. Choose one rational
isometry carrying a nonempty subball of the source into the
target ball. The inverse images in that subball are still proper
by openness. Apply (C) there.

At the resulting period also avoid the countably many rational
hyperplanes in the target. Then $M'=T$ on that target member.
The period isometry from $T_X$ to this $T$ extends to the full
rational K3 lattices by Witt extension, and is Hodge because it
preserves the period line and its conjugate. Buskin's theorem
\cite{Bus} makes it algebraic. Transport the cycle of
Lemma~\ref{spintrace} along eight copies, contradicting avoidance.
Thus a successful component maps onto the entire ball.
At the original fibre contract the resulting alternating
eight-tensor with $a$ in one position, using a divisor and
pushforward. In a basis starting with $a$ the surviving factor
is $a^2=-2$, giving a nonzero volume on $W$.

The remaining claims follow from Proposition~\ref{mixed}, the
trace argument, and the multiple-fibre proof of
Theorem~\ref{conditional}, which on the Picard-fifteen locus
requires only the individual volume classes.
\end{proof}

\begin{corollary}[Rational transport beyond the five rows]\label{arbitrary}
Assume (C). For every projective K3 surface with a rational
isometric embedding $T\hookrightarrow M_8$, the line
$\bigwedge^{\dim T}T$ is algebraic. If $\End_{\rm Hdg}(T)=\Q$
this gives the rational Hodge conjecture on every self-power.
\end{corollary}
\begin{proof}
The rational K3 lattice contains $M_8$ by
Proposition~\ref{quadratic} and the construction of $M'$.
Witt extension moves the specified embedded $T$ onto the actual
transcendental space. Hence the K3 lattice contains
$T\perp A\simeq M_8$ with $A$ a negative definite rational
subspace of $\operatorname{NS}(S)_{\Q}$. We must arrange that
its orthogonal complement there contains an ample class.
Fix a rational ample class $h$. A real orthogonal transformation
of the N\'eron--Severi space takes $A_{\mathbb R}$ into
$h^\perp$ by the signatures. Approximate this transformation
by a rational one using reflections. For the moved $A$,
orthogonal projection of $h$ onto $A^\perp$ is rational and
arbitrarily close to $h$. It is ample by openness and a positive
integer multiple is integral. This move is the identity on $T$.

Now keep the rank-fourteen algebraic subspace
$A^\perp\cap\operatorname{NS}(S)_{\Q}$ fixed. The proof of
Theorem~\ref{weakinput} through the construction of the
eight-tensor applies verbatim in the resulting polarized ball.
Contract with divisors dual to a basis of $A$ to obtain the
volume on $T$. For rational endomorphism field, Zarhin and
orthogonal invariant theory leave only pairings and this tensor,
as in Proposition~\ref{mixed}. For a nontrivial totally real
field the full rational determinant alone need not supply
the separate determinants at the real embeddings.
\end{proof}

\paragraph{Audit of the external dependency.}
The text examined is the 30 September manuscript \cite{OAI}.
Its regular period chart in \S3, ordered choices in \S4.4,
pencil realization in \S5, comparison in \S6.6 and first lemma
in \S7.1 together assert the input (C). Here is the exact
implication. Restrict the regular period chart to a preimage of
the requested subball. Pullbacks of the countably many excluded
period loci are proper by the period submersion. The ordered
choices allow one to fix the abelian surface first, then the
pencil, and finally to exclude additional countably many points
on that pencil. For the selected parameter the comparison must
give an algebraic map from the K3 transcendental part to the
specified eigenspace of the abelian double cover. Pullback under
the dominating product of curves is injective by push-pull.
Its projections to the point and top cohomology summands vanish
by simplicity and Hodge type. This gives the two-curve map.
The factor of two in the comparison changes the pairing on the
cover side. The form used for rational transport is always the
K3 form on the source.

Three distinctions matter. Nonzero differential in one direction
would not give an open six-dimensional chart. Domination of the
auxiliary surface alone supplies no cycle from the K3 surface.
A comparison of local systems alone supplies no such cycle either.
The latter step in \cite{OAI} uses the two substitutions
$t=s+u^2$ and $s=b+v^2$, together with algebraic splittings on
compactifications.

One normalization in that step can be checked directly.
The two substitutions give the conic
$u^2+v^2=(t-b)w^2$. At $t=b$ the two lines $L_\pm$ meet
transversally in the smooth total surface. Their sum is a
fibre with intersection zero against either line. Hence
$L_+L_-=1$, $L_\pm^2=-1$ and $(L_+-L_-)^2=-4$. For a cylinder
over this difference the transpose composite on the surface
factor is therefore $-4$ times the identity. If the proposed
fourfold comparison identifies the two cylinder classes on
the open containing both complete lines, the factor $-1/4$
recovers the exact map. This check does not prove that
identification. Its boundary argument needs the excluded
cohomology to be controlled by a fixed Hodge structure
independent of $b$. Indeed maps from simple $U_b$ to such a
fixed structure must be injective when nonzero. In a marking
there are countably many rational injections, each forcing
a single period. A nonconstant period on a curve meets each
such value in a discrete set. A boundary term varying with
$b$ would invalidate this countability argument.

Section~\ref{curveeight} now constructs the source,
including the boundary comparison with a fixed cohomological
kernel. The dependence on the geometric ideas in \cite{OAI}
is substantial. The two deductions from (C) in this paper
share that dependence. Lemma~\ref{spintrace}
and Theorem~\ref{weakinput} do not invoke the general tensor
criterion of \S2, the prescribed Clifford tensor recovery after
\S7.1, or the subsequent exact restriction and generalized Hodge
assertions. They establish the volume and its indicated
consequences under (C).

\section{Constructing the two-curve correspondence}\label{curveeight}
The construction below is a reworking of the abelian cover,
tetragonal construction and two square substitutions in
\cite[\S\S3--6]{OAI}. Credit for that strategy belongs to the
September manuscript. We give the argument needed for (C)
directly. In the comparison we use a single global cohomological
kernel on the original relative surface product. It stays fixed
during both substitutions. This lets us compare cylinders by
the projection formula without choosing a splitting of the
relative surface complex. The argument uses neither the general
Hodge assertion (QH) nor the withdrawn manuscript.

\begin{theorem}\label{Cproof}
There is an open period ball for
$M_8=U^2\perp\langle-1\rangle^4$ on which condition (C) holds.
In particular the volume conclusion of Theorem~\ref{weakinput}
requires no assumption about Hodge classes on arbitrary powers
of K3 surfaces.
\end{theorem}

We work over $\CC$. The source of periods will be a surface $X$
of general type. We use $S$ for a K3 surface realizing those
periods. Obtaining a cycle from $S$ to $X$ is a separate step.

\subsection{The source of the periods}
Take an indecomposable principally polarized abelian surface $B$
with symmetric theta bundle $M$, a line bundle $\chi$ of exact
order four in $\operatorname{Pic}^0 B$, and a section $d$ of
$M^2$ up to scale. Use finite level and a local affine section
chart so all choices, including the scale of $d$, are actual
families. The linear system of $M^2$ is base point free and
realizes the Kummer quartic through inversion, with all sections
even for the linearization normalized at zero. We use here the
classical theta description of the Kummer map, for example
Birkenhake and Lange, \emph{Complex Abelian Varieties}, second
edition. Thus $D=(d=0)$ is smooth and avoids $B[2]$ on a
nonempty open. The parameters have dimension $3+3=6$.
For the isogeny $\pi:B'\to B$ with
$\pi_*\mathcal O_{B'}=\mathcal O_B\oplus\chi^2$ put
\[
 L=\pi^*(M\chi),\qquad X:\ z^2=\pi^*d
       \quad\text{in the total space of }L .
\]
Here we choose $\pi^*\chi^2\simeq\mathcal O_{B'}$. Inversion
lifts to $j$ by the normalized symmetric structure on $L$,
whose square is the one on $\pi^*M^2$ by normalization.
Let $\delta$ be the sheet involution. Write $e=(1+j)(1-\delta)/4$
for the algebraic projector.

\begin{lemma}\label{c8lattice}
There is an integral variation $V$ of signature $(2,14)$ with
even form and elementary two-group discriminant, containing
eight orthogonal divisor directions of square $-4$ locally.
Their rational perpendicular $U_0$ has form $M_8$ and pulls
back to $eH^2(X)$ with intersection form multiplied by two.
The projector $e$ kills all other degrees. Along a pencil
varying $d$ alone the discriminant group of $V$ is constant.
\end{lemma}
\begin{proof}
The sixteen points of $B'[2]$ come in pairs differing by the
kernel generator of $\pi$. The $M$ factor gives the same sign
in a pair, the $\chi$ factor opposite signs. Indeed in a
lattice model the character $c$ for $\chi$ has values in
$\mu_4$, the upstairs lattice is $\ker c^2$, and the sign
at $v$ from this flat factor is $c(2v)$. Adding a representative
$k$ of the kernel generator multiplies it by $c(k)^2=-1$.

Over $K=\operatorname{Km}(B')$ resolve the inversion quotient
of $X$. At a positive sign there are two quotient nodes,
giving two disjoint lifts of the exceptional $(-2)$-curve.
At a negative sign the sheets are exchanged, with smooth
quotient locally mapping to $\CC^2/\{\pm1\}$. Blowing up its
origin gives a double cover branched along the exceptional
curve of $K$. The resulting smooth double cover $Y\to K$ thus
has branch the eight negative exceptional curves and the
quotient of $\pi^{-1}D$ by inversion. The latter has genus five
by adjunction and the free involution, since $(\pi^*D)^2=16$.
The pullback curve is connected by ample vanishing. Hence
$\chi_{\rm top}(Y)=48-(-8+16)=40$.

Ample vanishing gives $H^1(X)=H^1(B')$ and $j$ acts by $-1$
there. Thus $q(Y)=0$. The anti-sheet two-forms on $X$ correspond
to
$H^0(B',L)=H^0(M\chi)\oplus H^0(M\chi^{-1})$,
two lines exchanged by inversion. This exchange follows also
by trivializing $\chi$ on its cyclic fourfold isogeny, where
inversion reverses the character. Together with the invariant
two-form this gives $p_g(Y)=2$. Thus the free second cohomology
of $Y$ has rank $38$ and signature $(5,33)$. Its sheet-invariant
part is rationally the pullback from $K$, scaled by two.
Its complement $V$ has the asserted signature and is even by
the characteristic class formula $v^2\equiv v K_Y\bmod 2$.
The two eigensublattices are primitive in a unimodular lattice
and their direct sum contains twice that lattice. Their
discriminant groups are therefore elementary two-groups
identified by gluing. The invariant space is constant for
fixed $B'$, hence so is the discriminant action.

At the eight positive signs subtract the two exceptional
classes. These are the indicated square $-4$ vectors. The
negative signs add only invariant blowup classes. On a common
resolution, quotient pullback identifies the remaining part with
$eH^2(X)$ by transfer, with factor two by the projection formula.
In degree one and its dual the sheet involution is trivial, as
it is in degrees zero and four.

For the rational form one can use Witt cancellation directly.
The unimodular lattice of $Y$ is odd because the ramification
over each negative exceptional curve has square $-1$.
The indefinite odd unimodular classification gives rational
form $U^5\perp\langle-1\rangle^{28}$. The pullback of the
K3 lattice has form $U^3\perp\langle-2\rangle^{16}$, with the
last sixteen entries isometric to sixteen negative units by
pairwise sums and differences. Cancel this summand and the
eight lines of square $-4$ to obtain $M_8$.
\end{proof}

\begin{lemma}\label{c8period}
The period map of $U_0$ has rank six on a nonempty open.
\end{lemma}
\begin{proof}
Let $E=T_B(-\log D)$ be the sheaf of vector fields tangent
to $D$. In the sequence
$0\to E\to T_B\to K_D\to0$ the first map on global sections
has zero source, since translations stabilizing $D$ are finite.
We have $h^0(K_D)=5$. Composing the normal maps with the
boundary of
$0\to\mathcal O_B\to M^2\to K_D\to0$
gives contraction with $c_1(M^2)$, as is seen by differentiating
a local equation in two trivializations and dividing their
difference by that equation. On translation fields this
contraction is an isomorphism to $H^1(\mathcal O_B)$.
On $H^1(T_B)$ it is a nonzero form with kernel the
three-dimensional tangent space to polarized deformations.
Indeed this is the obstruction to lifting the polarization
bundle, and in period coordinates on the abelian moduli
space the polarized tangent directions are the symmetric
two by two matrices.
Consequently $H^1(E)$ is exactly the tangent space of our
family. The three section directions modulo $d$ account for
$H^0(K_D)/H^0(T_B)$, and every polarized first-order deformation
lifts because $H^1(M^2)=0$. The symmetric choice and torsion
data are discrete.

For the differential trivialize $\chi$ by the cyclic fourfold
isogeny and take there the ordinary double cover associated to
$M$. The quotient by the product of its sheet involution and
the square of a cyclic generator gives $X$. On the anti-sheet
space the surviving characters are $i,-i$, exchanged by $j$.
Projection to either character identifies the $j$-fixed part
with that character over $\CC$. Choose the one giving $\chi$.
The anti-sheet differential forms downstairs are logarithmic
forms with twist $M^{-1}$ before the character twist. Locally
at $w^2=u$ the anti-invariant one-forms are generated by
$w\,du/u$ and $w\,dv$, proving the assertion also by wedging
with invariant forms. Thus the $(2,0)$ line is $H^0(M\chi)$.
Under contraction with a fixed invariant two-form the period
differential is induced on $H^1$ by
\[
 E\xrightarrow{\ \theta\ }E\otimes M\chi
  =\Omega^1_B(\log D)\otimes M^{-1}\chi ,
 \qquad 0\ne\theta\in H^0(M\chi).
\]
Indeed a tangent field with $u$-component $a u$ lifts with
$w$-component $a w/2$. Contracting the lifted field with the
form $\theta\,du\wedge dv/w$ gives the displayed logarithmic
formula. Applying this on overlaps computes the
Kodaira--Spencer contraction.

Put $F=(\theta=0)$, a smooth genus-two translate of the theta
curve, $K_F=K_0$ and $\eta=\chi^{-2}|_F$. Restriction on
$\operatorname{Pic}^0$ is an isomorphism because $B$ is the
Jacobian with its principal polarization, so $\eta$ is
nontrivial of order two. By adjunction $M\chi|_F=K_0$.
Restriction of $H^0(M^2)$ onto $H^0(K_0^2\eta)$ is surjective
by ample vanishing, with kernel generated by $\theta\theta'$
for a generator $\theta'$ of $H^0(M\chi^{-1})$. Its restriction
$t_0=\theta'|_F$ is nonzero as $\chi^{-2}$ has no sections.
Fix a general $s=d|_F$ with four distinct zeros $Z$ disjoint
from those of $t_0$, possible by base point freeness in degree
four. To make multiplication by $\theta$ injective on $H^1$
it suffices that $H^0((E\otimes M\chi)|_F)=0$.
Transverse restriction identifies this space with the kernel of
\[
 A_d:H^0(K_0)^2\longrightarrow
 H^0((K_0^3\eta)|_Z),\qquad v\longmapsto v(d)|_Z.
\]
Use a translation basis and let $\theta_1,\theta_2$ be the
normal derivatives of $\theta$ on $F$. They form a basis of
$H^0(K_0)$ by finiteness of the translation stabilizer.
Adding $\lambda\theta\theta'$ to $d$ adds $\lambda A'$ to
this square matrix, where
$A'(a,b)=t_0(a\theta_1+b\theta_2)|_Z$.
Multiplication of canonical sections identifies their symmetric
square with $H^0(K_0^2)$ and $K_0^2(-Z)\simeq\eta$ has no
sections. Hence $A'$ has rank three and kernel spanned by
$(\theta_2,-\theta_1)$, a nowhere-zero section of
$T_F\otimes K_0$. Its image under $A_d$ is a nonzero constant
times $ds|_Z$.

The class of $(ds)/t_0|_Z$ under the boundary for
$0\to\eta\xrightarrow{s}K_0^2\to K_0^2|_Z\to0$
pairs nontrivially with $t_0$ by Serre duality. In a local
coordinate where $s=f(du)^2\epsilon$ and
$t_0=g\,du\,\epsilon$, with $\epsilon^2=1$, the paired principal
part is $(f'/f)du$. Its four residues sum to four. Thus $A_d$
sends the kernel outside the image of $A'$, so the coefficient
of $\lambda^3$ in the determinant is nonzero. This open
condition meets the smooth branch open. The differential is
injective and both dimensions are six.
\end{proof}

\subsection{An actual product of curves}
The signed selections below use the tetragonal construction
of Donagi, \href{https://arxiv.org/abs/alg-geom/9206008}{\emph{The
fibers of the Prym map}}, \S2. The additional halving argument
is due to \cite[\S4]{OAI}.

\begin{lemma}\label{c8curves}
For general data, $X$ admits a generically finite dominant
morphism from a product of two smooth projective curves.
\end{lemma}
\begin{proof}
The Gauss map of $D$ factors through the free inversion
quotient $C$ of genus three. Write $\varepsilon$ for its
nontrivial two-torsion cover class. The invariant differentials
on $B$ restrict to the anti-invariant differentials on $D$.
They are independent since $D$ generates $B$, and have no
common zero. Dimension two on both sides identifies the
pencil on $C$ with $|K_C\varepsilon|$, of degree four.

We will use that no fibre of this pencil has only even
multiplicities. To verify genericity, fixing $(C,\varepsilon)$
fixes $D$. Maps from it generating an abelian surface arise
from quotients of its Jacobian and translations. The connected
kernel has a rational homology subspace and the remaining
isogeny choices are countable. Compatibility with inversion
fixes twice the translation. Polarization and finite level
choices add at most countably many possibilities. Thus the
six-dimensional family maps with zero-dimensional fibres to
the moduli of pairs $(C,\varepsilon)$. By Torelli the same
holds on passing to the principally polarized Jacobian with
marked nonzero two-torsion. That moduli space is irreducible
of dimension six by the connected Siegel space and transitivity
of the symplectic group on nonzero vectors modulo two. The image
is dense. For a theta characteristic $\kappa$, a totally even
member is equivalent to a half of $\varepsilon$ lying on the
symmetric theta divisor defined by $\kappa$, by the Riemann
theta theorem. This is closed after a finite level choice and
independent of $\kappa$ since all halves are tested. It fails
on a product of three elliptic curves with $\varepsilon$ nonzero
in each coordinate. Every half then has exact order four in
each coordinate, whereas a symmetric product theta divisor
requires at least one two-torsion coordinate. We may also
suppose $D$ has no nonzero stabilizing translation. Such a
translation would be in $B[2]$, and its action on the linear
system is nonscalar by the nondegenerate commutator pairing
of the theta group.

Label a regular Gauss fibre $\{\pm x_1,\ldots,\pm x_4\}$.
A selection $s$ picks one point in each pair. There are
compatible algebraic values $h(s)\in B$ satisfying
\[
 2h(s)=\sum_{p\in s}p,\qquad h(s[p])=h(s)-p,
\]
where $s[p]$ flips $p$. In fact, choosing one half for one
selection determines all the others by commuting flips. The
choices form a finite \'etale torsor under the constant group
$B[2]$ on the regular open. Near a missing value choose one
cluster of branches at each limiting pair, possible because
inversion is free. This yields a local monodromy-invariant
selection. Its sum extends over the disc and has a holomorphic
half there. Local monodromy is therefore a translation with
a fixed point, hence trivial. The torsor extends across the
punctures and splits on $\PP^1$. The same invariant selections
show that the two parities of flips split globally. Let
$C_\pm$ be the completed smooth selection curves of the two
parities, allowing disconnected curves. Properness extends $h$.

No signed sum of a nonempty subset of the four local branches
is constant. For odd size this follows by differentiating all
monodromy translates of a putative relation. The permutation
action on the four pairs is transitive since $C$ is connected.
Modulo two, the orbit of a singleton or its complement gives
four independent vectors. For complements the matrix is the
identity plus the all-ones matrix over $\mathbb F_2$, whose
square is the identity. Thus the signed derivative equations
force every branch constant. A two-term relation makes $D$ an
opposite translate of itself and contradicts the translation
condition, since opposite points belong to the same pair.
A four-term relation would give a selection with constant sum.
Its translates can differ only by all four flips or none, by
subtracting the relations. Each local monodromy has a fixed
signed point, since the allowed partitions of four have a
singleton and the double cover of $C$ is unramified. It cannot
exchange a selection with its opposite. These generators would
therefore preserve that selection, contradicting connectedness
of $D$.

Each component map $h$ is nonconstant and its tangent direction
is the Gauss parameter, by differentiating the half sum.
If images from opposite parities were opposite translates,
at a general point their tangent directions would identify the
parameters. On a common regular disc we would have constant
$h(s)+h(t)=\sum_{p\in s\cap t}p$, an odd-size relation. Hence
addition $F:C_+\times C_-\to B$ is finite. A contracted curve
would project onto both factors in its component and force
just such a translation.

For either parity $\sum_\sigma\sigma_i\sigma_j=8\delta_{ij}$
over its sign vectors. Pull back an invariant real two-form
by $h$, sum over the sheets and use
$dh=\sum\sigma_i dx_i/2$. The cross terms vanish, leaving
twice the sum over the four $x_i$, precisely the sum on $D$.
Integration gives $h_*[C_\pm]=[D]$ since invariant forms span
cohomology. Intersecting with a general opposite translate
shows $\deg F=D^2=8$. For each regular signed point $x$ of
$D$ there are four selections $s$ of positive parity containing
$x$. Pair each with the selection retaining only $x$ and
flipping the other three signs. The sum of the two $h$ values
is $x$. Along each of these local branches both differentials
take values in the tangent line to $D$, so the pullback of a
local normal coordinate vanishes at least twice. These four
branches account for the entire degree. Since $F$ is finite
there are no components over individual points, and $F^*D$ is
twice an effective divisor.

Choose connected components and separately lift their maps to
$B'$ by finite \'etale covers. Their sum $F'$ still has
$F'^*\pi^*D=2E_0$. The pullback square root, divided by the
section of $E_0$, now defines an unramified double cover,
since the resulting square is nowhere zero in the square of
$F'^*L(-E_0)$. Its fundamental group character is a sum of
characters of the two factors. Trivialize each by a further
finite \'etale curve cover. Multiplying back by the section of
$E_0$ gives a morphism to $X$. It is dominant and generically
finite by its composite to $B'$, since $X$ is irreducible
by its reduced nonempty branch divisor.
\end{proof}

\subsection{Realizing an algebraic K3 pencil}
Fix $B,M,\chi$ and use $d=d_0+t d_1$ with a general direction
and a smooth leading member avoiding two-torsion. We will
choose the pencil to meet the full period rank locus and to
have one point with full special orthogonal Hodge group. The
choice with the required exclusions is justified at the end.

\begin{proposition}\label{c8pencil}
Over an open $O\subset\mathbb A^1_t$ there is a smooth projective
K3 family $S\to O$ realizing $U_0$ with its indicated pairing,
with orthogonal complement entirely of type $(1,1)$. For each
$s$ in a nonempty open of the same line, both surface families
$S,X$ after $t=s+u^2$ have uniruled smooth projective threefold
models.
\end{proposition}
\begin{proof}
We separate the integral lattice, the local degenerations and
the descent, since an identification of complex period domains
alone would not suffice.

\paragraph{Integral extension.}
For the discriminant group $A$ of $V$ let $b$ denote its
bilinear form modulo $\zz$ and $q$ its quadratic form modulo
$2\zz$. If $n=\dim_{\mathbb F_2}A\ge5$, restrict $2b$ modulo
two to the kernel of its diagonal functional. This alternating
space of dimension at least $n-1$ has a totally isotropic
subspace of dimension at least two, by taking a Lagrangian
modulo its radical and pulling back. There $b=0$ and $q$ is
an integral linear functional modulo two. It has a nonzero
kernel vector. Adjoining this isotropic class gives an even
overlattice with discriminant the orthogonal quotient by that
line, of length $n-2$. The pencil group acts trivially throughout
by Lemma~\ref{c8lattice}. Repeat until the resulting lattice
$V'$ has discriminant length at most four. Nikulin's primitive
embedding criterion \cite[Chapter 14, Theorem 1.12]{Huy}
applies to the K3 lattice $\Lambda$ because both indices can
increase and $22-16\ge4+2$. Extend the monodromy by the identity
on the perpendicular using unimodular gluing. Choose a primitive
positive vector $h$ in that perpendicular of signature $(1,5)$.
A reflection in a vector of square $-2$ in $V$ remains its
literal integral reflection on $\Lambda$.

\paragraph{Finite critical values.}
A general line of hyperplanes cutting the Kummer quartic avoids
the intersections of the node planes and the dual surface,
and the exceptional loci within these components. At a general
smooth dual point the contact point is unique by biduality
and the quadratic contact nondegenerate by separability of
the conormal projection. A dual component of smaller dimension
would be avoided. At a general node-plane point the hyperplane
cuts the tangent cone in two distinct directions. Thus on $B$
there are either two ordinary nodes exchanged by inversion or
a node at a two-torsion point. The latter assertion follows
also from the local quotient coordinates $x^2,xy,y^2$.
The constant term is a transverse parameter. Base points give
no singularity because the two gradients there are independent.
After the \'etale isogeny the local events on $B'$ are disjoint.

We check monodromy on the full $V$. For an exchanged pair of
nodes the double cover of $K$ has one ordinary node locally
$z^2=xy+t$ after translating the critical value to zero. Its
vanishing root is anti-sheet and has square $-2$. At a fixed
point the Morse coordinates may be taken equivariant. Indeed the
even branch function minus its constant term is a quadratic
expression with even holomorphic coefficient matrix invertible
at zero, reducible to the identity by a local analytic change
of frame. The equation upstairs is $z^2=x^2+y^2+t$. At a
positive sign, $j(x,y,z)=(-x,-y,z)$, so the resolved quotient
chart has
\[
 z^2=a(1+w^2)+t,\qquad a=x^2,\quad w=y/x .
\]
There are two disjoint node smoothings at $a=0$, $w=\pm i$,
each contributing an anti-sheet root. At a negative sign $j$
negates all three coordinates and acts by $-1$ on the
vanishing sphere. The extra resolution curve over the smooth
nearby quotient is sheet-invariant, as it is the ramification
over the exceptional curve of $K$.

For completeness the dimension count excludes extra actions
in this last chart. On $X$ ordinary Picard--Lefschetz theory
gives commuting reflections. In $eH^2(X)$ there is one negative
eigenvector per exchanged pair and one per positive fixed point,
with none at a negative fixed point, by the degrees on the
vanishing spheres. Of the eight difference lines in $V$, only
the affected positive ones change sign, because the labels
are $z=\pm\sqrt t$. This gives exactly as many negative directions
as the orthogonal roots already constructed in $V$. The full
operator is an involution by this decomposition, so it is the
product of their reflections.

After $t=v^2$ at a node the simultaneous resolution upstairs
can be seen by blowing up $(x,z-v)$ in $xy=(z-v)(z+v)$.
In coordinates $(x,A,v)$ the map is
$z=v+xA$, $y=A(2v+xA)$. In coordinates $(B,y,v)$ it is
$z=By-v$, $x=B(By-2v)$. Both charts are smooth over $v$.
The relative residue $dx\wedge dz/x=-dy\wedge dz/y$
becomes $dx\wedge dA$ and $dB\wedge dy$ respectively.
The small resolutions glue to the unchanged open away
from the disjoint node neighbourhoods. The global form
$\theta_+\,dx\wedge dy/z$, where $dx\wedge dy$ denotes a fixed
invariant volume form and $0\ne\theta_+\in H^0(L)^{j=1}$,
extends and is nonzero on the smooth locus of the central
resolution away from its own zero divisor. Its positive norm
gives an interior limiting period, and single-valuedness fixes
the limiting vector under inertia. Although a choice of
simultaneous resolution need not be equivariant, the flat
actions on the punctured disc extend as linear maps in the
trivialization and preserve the limiting filtration by
continuity. This tests the period of $U_0$ via its scaled
identification with the upstairs eigenspace. The exceptional
differences are orthogonal to it throughout. Thus the vanishing roots
are perpendicular to the limiting period. At infinity the
coordinate $t^{-1}$ and rescaling by $t^{-1/2}$ give the smooth
leading cover with the sole monodromy $\delta$, equal to $-1$
on $V$.

\paragraph{From periods to polarized contractions.}
We use a published moduli theorem in its stack form. For the
primitive class $h$, quotient the corresponding type IV domain
by the integral isometries of $\Lambda$ fixing $h$ and preserving
the chosen component. This is the stable group on $h^\perp$
by gluing. Di Lorenzo, Fringuelli and Vistoli,
\href{https://doi.org/10.1112/blms.12968}{\emph{Integral Picard
group of moduli of polarized K3 surfaces}}, Lemma 1.12, give
a morphism from this period stack to the moduli stack of
polarized K3 surfaces with rational double points. On the
surjective \'etale charts of smooth quasi-polarized K3 surfaces
it is contraction by the polarization.

Here are three compatibilities we need. First the Hodge line
is the tautological line with its stabilizer action. On a
smooth quasi-polarized chart the pullback of canonical forms
under the contraction is an isomorphism fibrewise by crepantness.
In families one may first identify the forms off the exceptional
locus and extend on the smooth total chart across codimension
two, since these curves occur over root walls. This identification
is compatible on overlaps by the identification on the dense
ample locus. Second, a reflection in a root perpendicular to
both $h$ and a period maps to the identity on the contracted
surface. Along the corresponding wall this holds at a general
point with a single contracted root up to sign, by the
stabilizer computation in the same paper, proof of Lemma 3.6.
It extends over the wall by separatedness of the polarized
automorphism space. Equivalently the reflection acts along
the wall on the pulled-back polarized family, where equality
with the identity is closed. Products of such reflections
therefore act trivially too.

Third, the cohomology of a contraction is identified in marked
cohomology with the perpendicular of its contracted roots.
Indeed the exceptional trees have zero $H^1$ and negative
definite intersection matrix, so the contraction exact sequence
identifies the image with the kernel of restriction to the
trees. The comparison agrees on overlapping marked charts even
over a wall. A class on a contracted fibre extends to the inverse
image of a small neighbourhood by proper base change, using
the stalk of the higher direct image. Its pullbacks to the
two smooth charts are locally flat and agree under the marking
on the dense ample open of the full charts. They thus agree
at the point. This comparison is made before restricting to
the pencil, which might itself lie in a wall.

\paragraph{Descent and algebraization.}
After $t=s+u^2$ with $s$ regular, the only ramification is at
$s$ and infinity. The latter kills the sign and gives trivial
monodromy on $\Lambda$. All finite singular monodromies are
products of the reflections just treated. Pull the periods
to a disc killing local inertia at each missing point, extend
to the interior period there, and apply the stack morphism.
The resulting polarized analytic family on the disc carries
the cyclic descent action. Inertia acts trivially on the
central contracted fibre. To see why this gives descent even
at the ramification point, use an \'etale chart of the polarized
Deligne--Mumford stack and choose a lift of the central object.
After shrinking, this lift extends on the disc by the local
isomorphism property of the pulled-back chart. The translates
as lifts with their identifying isomorphisms agree at the
origin because the central action is trivial. They consequently
agree on a smaller disc by the same \'etale property. The chart
map is invariant and factors through the quotient disc by
the power-series expansion. Its pulled-back family downstairs
has the required identifying data on the punctured disc.
This constructs a flat analytic ADE family on $\PP^1_u$.

Its relative polarization class lifts to a line bundle since
the obstruction belongs to $H^2(\PP^1,\mathcal O^*)=0$
by the exponential sequence. A large common power gives a
relative projective embedding by compactness and cohomology
and base change. The vector bundle of sections is algebraic
by GAGA, and the embedded total space is algebraic by Chow's
theorem. It is normal by flatness and normality of the fibres.
The involution $u\mapsto-u$ acts on this family with its
given descent data on the smooth parameter open. It extends
across the filled discs by functoriality of the same descent.
At infinity this can be checked before applying the stack
morphism. In a flat marking on the disc with coordinate $1/u$
the deck map acts by the original order-two monodromy on
$\Lambda$, and the period map is equivariant by continuation.
At the other branch point $u=0$ the original marking is
unramified. At paired finite critical points choose the two
disc constructions by transport under the deck map. Thus
the involution is defined everywhere on the compact analytic
family. Its graph is algebraic by projectivity. For one
choice of $s$, descend along this involution off the branch
points to get an algebraic polarized contraction over an open
of the $t$-line. For another $s$ the analytic identifications
over a common open are algebraic after shrinking. Indeed the
polarized isomorphism scheme is separated and quasi-finite
of finite type, by embedding by a common polarization power
and finiteness of polarized K3 automorphisms. After removing
finitely many points its dominating reduced components are
finite \'etale. A holomorphic section of a finite \'etale cover
picks out a degree-one component, hence is algebraic.
This proves agreement of function fields for the different
square substitutions.

Resolve the generic ADE surface minimally and spread over a
smaller open $O$. One may perform successive blowups at the
reduced singular points, including the infinitely near ones,
since the rational double point resolution by these blowups
is crepant and the centres are defined as unions of conjugates.
After shrinking the centres are finite \'etale over the base
and the result is a smooth projective K3 family $S$. On a
marked chart the contracted classes continuing on an open of
this pencil are orthogonal to $U_0$. Indeed their projections
would be flat rational $(1,1)$ classes, and by continuation
would give such classes at the full group point. Remove also
the finitely many changes in the ADE type, using the same
resolution strata. The third compatibility above now identifies
$U_0$ with a subvariation on $S$ on the original open. Its
orthogonal complement is of type $(1,1)$ because $U_0$
contains the holomorphic two-form. No base change remains
in this assertion.

\paragraph{Why the square pullbacks are uniruled.}
Let $f:\mathcal Z\to\PP^1_u$ be the projective ADE model.
The Hodge line has degree one. Indeed in the upstairs equation
$z^2=d_0+(s+u^2)d_1$ the frame with denominator $z$ extends
nonvanishingly as a section of the Hodge line at all finite
parameters by the node calculation. At infinity put $v=1/u$
and $w=z/u$. Then $w^2=d_1+(d_0+s d_1)v^2$ and the frame
with denominator $z$ is $v$ times the one with denominator
$w$. By the Hodge-line compatibility and the trivial inertia
on finite limiting forms, no other zero or pole is introduced.
The relative dualizing sheaf of this flat Gorenstein family
is the pullback of that line. Evaluation is an isomorphism
fibrewise since every ADE K3 has trivial dualizing sheaf.
Thus $K_{\mathcal Z}=f^*\mathcal O(-1)$. On a projective
resolution its canonical class has negative intersection
with the square of the pullback of an ample class of
$\mathcal Z$, since exceptional divisors pair to zero there.
It is not pseudoeffective. The uniruledness criterion of
Boucksom, Demailly, P\u aun and Peternell,
\href{https://doi.org/10.1090/S1056-3911-2012-00574-8}{J. Algebraic
Geom. 22 (2013)}, gives the assertion. On the $X$ side the
same substitution gives a conic over $\CC(B')$. After a finite
extension it is rational, so a surface times $\PP^1$ dominates
a projective model. Both conclusions are birational.
\end{proof}

\subsection{One cohomological kernel and two changes of base}
On $O$ let $\mathcal T$ denote the copy of $U_0$ in
$R^2(S/O)_*\Q$. Let
\[
 a:R^2(S/O)_*\Q\longrightarrow eR^2(X/O)_*\Q
\]
be orthogonal projection onto $\mathcal T$ followed by the
resolved quotient identification of Lemma~\ref{c8lattice}.
Here $R^k(S/O)_*$ denotes the $k$th higher direct image for
the indicated family. We prove the necessary comparison using
ordinary cohomology, with the natural mixed Hodge structures
for open varieties. We use Deligne's
\href{https://doi.org/10.1007/BF02684692}{\emph{Th\'eorie de
Hodge II}}, in particular the global invariant cycle theorem
and strictness for weights, and
\href{https://doi.org/10.1007/BF02685881}{\emph{Th\'eorie de
Hodge III}} for functoriality and localization.

\begin{lemma}\label{c8kernel}
There exists a rational cohomology class $A$ on $S\times_O X$
which restricts on every fibre to the tensor of $a$ under
Poincar\'e duality and is the restriction of a class of type
$(2,2)$ on a smooth projective compactification. For a smooth
base change $P\to O$ or a morphism from a smooth variety $P$
write $A_P$ for the resulting cohomological action from $S_P$
to $X_P$. For a smooth divisor $i:D_0\hookrightarrow P$
mapping to $b\in O$ and $\xi\in H^2(S_b)$,
\[
 e A_P i_{S*}(\xi\boxtimes1)=i_{X*}(a_b\xi\boxtimes1).
\]
Here subscripts on inclusions denote the corresponding
inclusions of the inverse images in the surface families.
\end{lemma}
\begin{proof}
The tensor is a global invariant section of the fourth
cohomology of the relative product of type $(2,2)$. Restriction
from a smooth projective compactification to one fibre has
image the invariant space. Split onto this image by
semisimplicity of polarizable pure Hodge structures and lift
that tensor. Restriction of the lift to all fibres agrees by
flatness. This produces $A$ without making any algebraicity
assertion about the lift. Pull it back to the relative product
over $P$. The action uses pullback, cup product and integration
over the first surface, which is proper over $P$. The inverse
images of the divisor are products and on their relative
product the restricted kernel is exactly the pullback of
$A_b$ from the point $b$. Smooth base change for the first
projection, the projection formula for the divisor, and
composition of the proper pushforwards now give the identity.
In particular it applies separately to two crossing divisors.
\end{proof}

\begin{lemma}\label{c8three}
Every rational Hodge map between the third cohomologies of
smooth projective uniruled threefolds is algebraic on this
degree.
\end{lemma}
\begin{proof}
A covering family of rational curves, cut down to a surface
of parameters and split by a generically finite cover if
necessary, supplies a generically finite rational map from
$T\times\PP^1$ with $T$ a smooth projective surface. Resolve
by smooth blowups. Pullback and pushforward divided by the
degree split the cohomology of the target. The initial degree
three is $H^3(T)\oplus H^1(T)(-1)$. A point blowup adds
nothing in this degree and a curve blowup adds $H^1(C)(-1)$
with maps $j_*q^*$ and $-q_*j^*$ for the exceptional inclusion
and projection, by the normal degree $-1$.
For a smooth ample curve on $T$ the composite of restriction
and Gysin is hard Lefschetz $H^1(T)(-1)\simeq H^3(T)$.
A Hodge retraction of the restriction and a Hodge section of
the Gysin map exist by polarizability. Both are represented
by divisors on the curve-surface product, since their tensors
by duality have underlying type $(1,1)$ in $H^1\otimes H^1$.
Thus all splittings through sums of twisted curve cohomologies
are algebraic in this degree. Hodge maps between the latter
are divisors on products of curves, proving the claim.
\end{proof}

\begin{proposition}\label{c8compare}
On a nonempty open in the pencil, for all but countably many
$b$, the restriction of $a_b$ to $\mathcal T_b$ is induced by
a rational codimension-two cycle on $S_b\times X_b$.
\end{proposition}
\begin{proof}
Choose the pencil so that its period is nonconstant and
$\mathcal T$ has full special orthogonal Hodge group at one
point. Below we ensure that its fibres are simple off a
countable set. We may shrink the algebraic open as needed.

\paragraph{First change of base.}
For $t=s+u^2$ write
$I_s=\{u\in\mathbb A^1:s+u^2\in O\}$. For either surface
family $Y=S,X$ put $E_s^Y=Y\times_O I_s$. Choose projective
compactifications $Z_s^Y$ smooth in $s$ on a common open
$G\subset O$ as follows. Compactify $Y$ over $\PP^1_t$
projectively, resolving off the open $Y$. Pull back by
\[
 \PP^1_u\times\mathbb A^1_s\longrightarrow\PP^1_t,\qquad
 [u:w]\longmapsto [u^2+sw^2:w^2].
\]
Resolve the component containing the open by a projective
resolution preserving that open. Generic smoothness gives
the required $G$. The structures over $I_s$ are unchanged,
and Proposition~\ref{c8pencil} gives uniruledness after
shrinking $G$.

We claim there is a single relative algebraic correspondence
$\Gamma$ of codimension three over a smaller $G$ with
\begin{equation}\label{c8threeeq}
 e\,{\rm res}_{X}\Gamma_{s*}
       =e A_{I_s}\,{\rm res}_{S}
 \quad\text{on }H^3(Z_s^S)\text{ for every }s\in G.
\end{equation}
First fix $s$. Consider the map from the open product
$E_s^S\times_{I_s}E_s^X$ to the compactification used for
$A$, obtained by forgetting $u$. Close its graph in the
product of $Z_s^S\times_{\PP^1_u} Z_s^X$ with that
compactification. Resolve it without changing the open. This is a
smooth projective fivefold with proper maps $p_S,p_X$ to the
two threefolds and a pulled-back Hodge class $\widetilde A$.
The map
$(p_X)_*(\widetilde A\smile p_S^*(-))$ on $H^3$ is Hodge
and agrees on restriction with $A_{I_s}$, because over $I_s$
the two compactified families and the graph have exactly
their prescribed opens. Lemma~\ref{c8three} realizes the map
in this degree by a cycle.

To make the cycle relative, the equality to be imposed is
flat in $s$. The missing points $u^2=c-s$ for
$c\in\mathbb A^1\setminus O$ move without collisions for
$s\in G$. Their complements are locally trivial in $s$,
and the smooth proper surface bundles above them are
topologically locally trivial over such a parameter disc
by homotopy lifting along the disc. The open restrictions,
the global kernel and integration along the proper surface
projection therefore give morphisms of local systems.
Relative Hilbert schemes, their finite products and rational
multiplicities provide countably many finite-type parameter
spaces. On connected smooth strata of these spaces the
universal cycle classes are flat. For instance the codimension
three part of the Chern character of a flat structure sheaf
in the smooth ambient product restricts to the fundamental
class of each fibre with multiplicities, by
\cite[\S15.2]{Ful}. Hence each stratum satisfies
\eqref{c8threeeq} everywhere or nowhere. A successful stratum
dominates the parameter curve since countably many finite
images cannot cover it. Choose a closed point of its generic
fibre, spread to a finite \'etale multisection after shrinking,
and average by trace. This gives $\Gamma$ since the equality
is linear. After a last shrinking all its components are flat
over $G$ by generic flatness. Fix $G$ and $\Gamma$ now, before
choosing $b$.

\paragraph{Compactifications for the second change of base.}
For $b\in G$ let $s=b+v^2$, let $V_b$ be its inverse image
of $G$ in $\mathbb A^1_v$, and put
\[
 P_b=\{u^2+v^2=(t-b)w^2\}\subset O\times\PP^2_{[u:v:w]} .
\]
This is a smooth surface, with well-defined projection
$[v:w]$ to $\PP^1_v$. Its open above $V_b$ is denoted by
$P_b^\circ$. In the affine chart $w=1$ we then have
$t=b+v^2+u^2$. For each $Y$ we need a smooth projective
fourfold $M_b^Y$ containing both $Z_G^Y\times_G V_b$ and
$Y_{P_b}$, with intersection $Y_{P_b^\circ}$.

Here is a construction that retains the complete lines at
$t=b$. Normalize $\PP^1_t\times\PP^1_v$ in the field obtained
by adjoining $\sqrt{t-b-v^2}$. Over $O$ this is $P_b$, and
over finite $v$ it is $\PP^1_u\times\mathbb A^1_v$, since
both displayed models are normal, finite over the corresponding
open and have that function field. Pull the original compactified
$Y$ back to this projective surface. On finite $v$ make the
same blowups as in the first resolution by flat base change
$s=b+v^2$. The first resolution can be chosen by a sequence of
blowups with centres over $t\notin O$. Extend the centres
successively by scheme-theoretic closure. They remain over
$t\notin O$ and do not touch $Y_{P_b}$. Resolve the remaining
singularities preserving both smooth opens. The maps to the
two projective lines ensure that the indicated opens are
the full inverse images of $V_b$ and $O$ respectively.

Pull $\Gamma$ back to $V_b$ and close it on the product of
the fourfolds over $\PP^1_v$. As a cycle in their ordinary
product its codimension is four. Denote this correspondence
by $\widehat\Gamma$. Its action restricts on $V_b$ to the
relative action, since the closed supports lie over equal
$v$ on the two sides and both projections are proper.
The lines $L_\pm=\{t=b,\ u=\pm iv\}$ in $P_b$ are complete.
Write $D_Y$ for the difference of the corresponding cylinders
$Y_b\times L_\pm$ as correspondences from $Y_b$ to $M_b^Y$
via the inclusions and projections. These have codimension
three and take $H^2(Y_b)(-1)$ to $H^4(M_b^Y)$.

\paragraph{Why degree three suffices.}
The restrictions of $D_{S*}\xi$ for $\xi\in\mathcal T_b$ to
each threefold $Z_s^S$ at a fixed $v\in V_b$ are zero.
Indeed every class in $H^2(Z_s^S)$ restricts on a smooth
surface fibre to a monodromy invariant over $I_s$. The
monodromy image on $\mathcal T$ there is the full image on
$O$. A loop around $s$ changes sheets of the square cover
and acts trivially on the coefficient system, so it can
correct the parity of any loop in $O\setminus\{s\}$.
There is no fixed vector in $\mathcal T$ on $O$. By the
fixed-part theorem the invariant space would give a constant
Hodge summand, impossible by simplicity at a general point
and nonconstancy. Hence the restrictions of degree-two
classes pair to zero with $\xi$ on both cylinder sections.
Their intersections with a fixed $v$-fibre are transverse
even at $v=0$, separately for the two sections. Poincar\'e
duality on the threefold gives the assertion.

Over the affine curve $V_b$ the fourth cohomology of a
fibration with locally constant higher direct images fits
in the functorial sequence
\[
 0\longrightarrow H^1(V_b,R^3)
   \longrightarrow H^4
   \longrightarrow H^0(V_b,R^4)\longrightarrow0 .
\]
This follows from Leray because an affine smooth complex
curve has the homotopy type of a graph. It also applies to
$X_{P_b^\circ}$ by the moving puncture description. On the
open over $V_b$ compare the maps to that last space in
cohomology obtained by
\[
 e\,{\rm res}_{X}\widehat\Gamma_*
       \quad\text{and}\quad e A_{P_b^\circ}{\rm res}_{S}.
\]
Both act over $V_b$. Pullback, cup with a global class and
integration along a smooth proper projection give maps of
the direct-image complexes, hence of these exact sequences.
For $\widehat\Gamma$ use its relative class over $V_b$
and the proper threefold projection. Their maps on $R^3$
agree by \eqref{c8threeeq}. The preceding vanishing places
$D_{S*}\xi$ in the left term, where this equality suffices.
The second map sends its restriction to the restriction
of $D_{X*}(a_b\xi)$ by Lemma~\ref{c8kernel} on each affine
section. We have obtained
\[
 e\,(\widehat\Gamma_*D_{S*}\xi)|_{X_{P_b^\circ}}
       =D_{X*}(a_b\xi)|_{X_{P_b^\circ}} .
\]

\paragraph{Boundary terms and return.}
Consider the difference on $X_{P_b}$, applying $e$ there.
This is a morphism of Hodge structures from
$\mathcal T_b(-1)$ to the fourth cohomology of the open
variety. The complement of the last comparison open in
$X_{P_b}$ is a disjoint union of smooth divisors. Above
finite $v$ they are copies of
\[
            X\times_O\{u\in\mathbb A^1:c+u^2\in O\}
       \quad(c\in\mathbb A^1\setminus G),
\]
two for each $c$ since $b\in G$. At infinity they are two
copies of the original total space $X$ over $O$, corresponding
to $u=\pm iv$ at $w=0$. Thus their isomorphism types are fixed
before $b$ is chosen. Localization and the complex orientation
give the kernel of restriction as the image of the sum of
their $H^2(-1)$ under Gysin. In particular the image of
the difference, of pure weight four, lies in the image of
the \emph{weight-four part} of this fixed source by strictness.
This source has weights at least four, and its weight-four
part is polarizable pure. Semisimplicity lifts the difference
to a Hodge map into that fixed pure space.

On countably many marked discs a nonzero such lift at a
simple point must be one of countably many rational
injections. Each injection determines the period line by
pulling back the fixed Hodge filtration. A nonconstant
holomorphic period on a curve meets a given value only
discretely. Outside the resulting countable set and the
nonsimple points the difference is zero on $X_{P_b}$.
In particular it can be tested on the complete cylinders.
Their transpose integrates over $L_\pm$ and commutes with
$e$ on that open. Their self-pairing is $-4$ by the
intersection calculation preceding this section. Therefore
\[
 -\tfrac14 e_b\circ{}^tD_X\circ\widehat\Gamma\circ D_S
           \in\CH^2(S_b\times X_b)
\]
acts by $a_b$ on $\mathcal T_b$. Codimension is
$3+4+3-4-4=2$ before the final degree-preserving projector.
Only the threefold correspondence and the cylinders enter
this algebraic cycle. The auxiliary Hodge class $A$ was used
solely to prove the equality of its cohomological actions.
\end{proof}

\subsection{Choice of the period and specialization}
\begin{proof}[Proof of Theorem~\ref{Cproof}]
Intersect the open sets of Lemmas~\ref{c8period}
and~\ref{c8curves}. Take a marked local period isomorphism
to a ball in the domain of $M_8$ by Lemma~\ref{c8lattice}.
The periods with full Hodge group can be obtained by deleting
countably many proper analytic subsets. Indeed first delete
the rational hyperplanes, so the K3-type structure is simple
by polarizability and the one-dimensional holomorphic line.
Next delete the loci where a nonscalar rational endomorphism
preserves that line. Each is proper since the period quadric
spans the space and cannot be contained in a finite union of
proper eigenspaces. Zarhin's theorem gives the full special
orthogonal group at the remaining points.

In a prescribed subball delete also the specified countable
list in (C). By Baire choose a point outside the union. Keep
its abelian data fixed and pass a general line of sections
through its branch divisor. This order of choice suffices.
The node planes and dual discriminant do not contain the
chosen smooth point. Projection from it to the space of line
directions is generically finite and separable on each
discriminant component, and directions meeting codimension
two bad sets form a proper subset. Choose a regular point
at infinity as well. Local section normalizations differ by
a nonvanishing scalar with a holomorphic square root, so this
does not change the marked periods on a small disc. Their
derivative is nonzero by Lemma~\ref{c8period}. None of the
excluded loci contains the disc because the original point
avoids all of them. The exclusions on this disc are countable.
On the full pencil the rational hyperplane conditions likewise
hold only at countably many parameters by continuation from
the chosen point on its universal cover. In particular
simplicity holds outside a countable set, even after the
algebraic open has been shrunk.

Propositions~\ref{c8pencil} and~\ref{c8compare} now remove only
finitely or countably many more points of that disc. At a
remaining $b$ one has $T_{S_b}=\mathcal T_b$ with its required
rational form and full special orthogonal group. Compose the
comparison cycle with transpose graph pullback for the product
of curves in Lemma~\ref{c8curves}. This is injective on
$\mathcal T_b$ by the degree formula. Its projections to the
two Tate summands in degree two vanish by simplicity, so the
image lies in $H^1(C_1)\otimes H^1(C_2)$. The curve projectors
cut this out algebraically. This proves (C).
\end{proof}

\paragraph{Scope of the passage from eight to seven.}
The curve correspondence just obtained only has to exist
at the selected periods. Lemma~\ref{spintrace} first gives
the rank-eight volume there. The trace on the full spin space
would vanish, so retaining one half is essential. More
explicitly, the normalized volume operator in the complex
even Clifford algebra has central components $+1,-1$ on
the two halves, both of dimension eight. The two possible
traces are $8,-8$. Selecting a half after scalar extension
uses only complex linear combinations of the rational algebraic
endomorphisms in Lemma~\ref{spintrace}. A nonzero projection
of such a combination to a rational line certifies a nonzero
rational projected cycle. Theorem
\ref{weakinput} then uses the algebraic alternating projector
on the fixed perpendicular and proper cycle spaces in the
target ball.
One can equally use Hilbert spaces here. On a small ball
embed by a fixed high power of the retained ample class.
The resulting family gives a holomorphic map to the
projective Hilbert scheme of the ambient projective space.
For each Hilbert polynomial, the incidence space of
subschemes in a member of the eighth power is proper over
the ball by pullback of the flag Hilbert scheme. A connected
family of such subschemes has constant top cycle class in
marked cohomology by compatibility with specialization,
tested on analytic curves or by the relative Chern character
on smooth parameter strata and passage to their boundaries
by flatness. Each nonzero projected rational combination
contains a nonzero projected component. Thus if every
successful component had proper analytic image, all could
be avoided in the source period ball, exactly the countable
avoidance guaranteed in Theorem~\ref{Cproof}.
The rational isometry in that step acts on the
K3 cup-product form before the pullback scaling by two.
At the desired fibre contract with the single divisor $a$
of square $-2$. The construction does not specialize a
chosen product of curves or assume all Hodge classes at a
Picard jump come from the general member. It gives no effective degree bound.
For finite-dimensionality see Section~\ref{abelian9}.

\subsection{Checks on the integral extension, the walls and the degree}
\label{c8additional}
We give further details of Proposition~\ref{c8pencil}. In
particular, a map to the coarse moduli space by itself would
lose the action on canonical forms.

\paragraph{Polarization and markings.}
One can and will choose $h$ with $h^2>2$. In a basis of
$(V')^\perp\subset\Lambda$ starting with a primitive positive
vector $p$, let $q$ be the second vector. Then $np+q$ has
unbounded positive square as $n$ grows and is primitive in
this perpendicular and hence in $\Lambda$. For this choice
a very general period in the \emph{full} polarized domain has
trivial stabilizer. An isometry which is not scalar on
$h^\perp$ preserves a period line only on a proper analytic
subset, since the quadric is irreducible and spans that
space. The scalar $-1$ on $h^\perp$ cannot extend fixing $h$.
The gluing identifies its discriminant group with that of
$\zz h$, cyclic of order $h^2>2$. These two actions would be
opposite on that group. This check is made on the full
domain even when the actual pencil has a persistent stabilizer.

On a small marked domain let $g$ denote the family of
contractions from the period stack and let $f_i$ denote
two local quasi-polarized smooth lifts, each with its map
to $g$. Such charts exist by the surjective \'etale period
map of Di Lorenzo, Fringuelli and Vistoli,
\href{https://arxiv.org/abs/2305.07574}{arXiv:2305.07574},
\S1 and Lemma 1.12. The induced sheaf maps
\[
       R^2g_*\Q\ \longrightarrow\ R^2(f_i)_*\Q
                   \simeq\underline{\Lambda_{\Q}}
\]
are identical. On the ample locus this follows from the
marked isomorphisms there. Alternatively, the identifications
are unique on the dense set of periods with trivial stabilizer.
For any germ on the left choose a representative on a connected
neighbourhood. Its two images are constant sections there,
so equality on the dense locus suffices. Proper base change
identifies the stalks with the cohomology of the actual fibres.
For a fibre with exceptional tree configuration $E$ on the
resolution $S$, contraction identifies the image with
\[
 \ker\bigl(H^2(S,\Q)\longrightarrow H^2(E,\Q)\bigr)
       =\langle [E_i]\rangle^\perp .
\]
Indeed collapsing each connected tree gives the topological
quotient, $H^1(E,\Q)=0$, and pairing with its components
computes the restriction. This argument proves equivariance
under changes of marking by applying it also to translated
charts. It never extends a class \emph{of a resolution}
across a wall unless it comes from the contraction.

\paragraph{Triviality on a contracted wall.}
This gives a second way of checking the inertia calculation
in the proof of Lemma 3.6 of the same reference. At a point
of a root wall $\delta^\perp$ away from other walls there
is exactly one irreducible exceptional curve. Indeed the
root or its negative is effective by Riemann--Roch and
all its components are perpendicular to the nef polarization.
The reflection fixes every class of the contracted surface
by the sheaf calculation above. Its induced automorphism
lifts uniquely to the minimal resolution and fixes the class
of the sole exceptional curve because it preserves effectivity.
Thus it acts trivially on all of $H^2$ of the resolution
and is the identity by faithfulness in K3 Torelli. This
argument alone would not rule out a permutation of several
exceptional curves. Instead, over the entire wall the
reflection is a section of the automorphism space of the
contraction, and its equalizer with the identity is closed
by separatedness. The single-root points are dense there
since any other root defines a proper hyperplane on the wall,
unless it is $\pm\delta$. This proves the assertion also at
intersections. In particular the two reflections at a positive
fixed point act trivially after contraction, even though the
difference of the two labelled lifts of the exceptional curve
has square $-4$ and is not the vanishing root.

\paragraph{The two local degrees.}
On the full charts $f_i$ the map from the relative
dualizing line of $g$ to the line of fibrewise two-forms
for $f_i$ is defined first away from the exceptional locus
in the total smooth family. That locus has codimension at
least two, since its fibres have dimension at most one
and lie over the wall divisor in the full base. Pullbacks
of local generating forms extend there by Hartogs.
On every fibre the map is nonzero on its smooth open and
hence an isomorphism of the one-dimensional spaces of forms.
The identification with the period line is equivariant
by agreement on the dense ample locus. It is therefore
valid on the pencil even if its entire image lies in a wall.

In the finite local coordinate $t-t_0=v^2$ the line has a
frame given by the extended upstairs form in the node
calculation. The deck action takes the frame at $v$ to
that at $-v$ on the punctured disc, hence also at the
origin. In a descended local frame the coefficient is
accordingly an even holomorphic unit, and is still a unit
as a function of $t-t_0$. This excludes an extra twist
supported at a finite critical point. At infinity of the
square line, the new frame with denominator $w=z/u$
is nonvanishing, whereas the old frame vanishes to order
one. The involution of the square line acts there by the
original sheet sign on the limiting period line. We do
not descend this frame through infinity to compute the
degree. The degree-one calculation and the canonical
class argument take place on the square line itself.

\subsection{A relative cylinder formula without a boundary exception}
\label{c9relative}
We give a second proof and strengthening of
Proposition~\ref{c8compare}. The two quadratic substitutions
and the cylinder originate in \cite[\S6]{OAI}.
We work directly on the open conic after the first comparison.
The key is that the target projector annihilates the entire
source of the boundary homomorphism. In particular we can
construct a single correspondence over the original pencil
open, retaining all its Picard jumps. No assertion concerning
the singular fibres outside that open is needed.

\begin{theorem}[Relative comparison]\label{c9all}
For the pencil of Proposition~\ref{c8compare} there is a class
$\mathcal B\in\CH^2(S\times_O X)_{\Q}$ whose restriction to
every fibre over $O$ acts as $a_b$ on the whole of $H^2(S_b)$.
Here $O$ is the smooth open of Proposition~\ref{c8pencil} on
which the variations are identified. The statement concerns
the specified rank-eight summand, even if the transcendental
rank at $b$ is smaller.

More generally take two smooth projective surface families
$f:S\to O$ and $g:X\to O$ over a nonempty Zariski open in
$\mathbb A^1_{\CC}$. Suppose the following conditions hold.
\begin{enumerate}
\item An idempotent $e$ in the rational group algebra of
relative automorphisms of $X$ kills $R^1g_*\Q$. For
$\mathcal V=eR^2g_*\Q$ the restriction to every finite
\'etale cover of every nonempty open has no nonzero
invariant vector.
\item For $s$ in a nonempty Zariski open of the line, the
two threefolds obtained by $t=s+u^2$ have smooth projective
uniruled models.
\end{enumerate}
Then every rational morphism of variations of Hodge structures
$a:R^2f_*\Q\to\mathcal V$ is induced on this degree by a
rational relative correspondence of codimension two.
\end{theorem}

\begin{proof}
For the application $e=(1+j)(1-\delta)/4$ and Lemma~\ref{c8lattice}
give the required vanishing in degree one. Over a finite
\'etale cover of a smaller open the fixed part of $\mathcal V$
is a constant subvariation. Indeed apply Deligne,
\href{https://www.numdam.org/item/PMIHES_1971__40__5_0/}
{\emph{Th\'eorie de Hodge II}}, Theorem 4.1.1 and Corollary
4.1.2, to the pulled-back smooth proper family and then take
the summand. Simplicity at a general point would force a
nonzero fixed part to exhaust the summand. That contradicts
the nonconstant period map, which remains nonconstant on a
cover. Simplicity here requires no assertion about the
special fibre $b$. Indeed the chosen pencil has a full
special orthogonal point. Its period avoids every rational
hyperplane there, so on the universal cover the hyperplane
exceptions are countable. A polarizable K3-type structure
with no rational class of type $(1,1)$ is simple, since one
summand of any proper splitting would have that type alone.

\paragraph{The first comparison.}
For the general statement, the tensor of $a$ in the fourth
cohomology of the fibre product is a flat Hodge class. Apply
the same Theorem 4.1.1(ii) to this smooth proper fibre product
over $O$. The restriction of fourth cohomology from a smooth
projective compactification maps onto the invariant subspace
of a chosen fibre. Both the source and that subspace are
polarizable pure of weight four. A Hodge section of this
surjection therefore lifts the tensor to a rational class of
type $(2,2)$. This is precisely Lemma~\ref{c8kernel}. Only the
action of this one class $A$ is used over the varying bases.

The first change of base in Proposition~\ref{c8compare}, up to
and including \eqref{c8threeeq}, works without any condition
on the period map of the source. Here are details relevant to
applying it in this generality. On the resolved fivefold the
projections to the threefolds have relative dimension two
generically. Cup product by $\widetilde A$ adds four degrees,
and proper pushforward removes four. The resulting Hodge map
on $H^3$ is realized by Lemma~\ref{c8three}. In that lemma, for
a surface $T$ and a smooth ample curve $C\subset T$, the two
non-graph maps are of the forms
\[
 H^1(C)\longrightarrow H^1(T),\qquad
 H^3(T)\longrightarrow H^1(C)(-1).
\]
Dualizing the sources gives, respectively, tensors in
$H^1(C)\otimes H^1(T)$ and $H^1(T)\otimes H^1(C)$, both with
one Tate twist. The divisor theorem therefore applies in
both directions. The section and retraction need only act
on these degrees. Pullback to a generically finite resolution
has left inverse given by pushforward divided by its degree.
Thus no inverse Lefschetz correspondence in an uncontrolled
degree is needed.

For precision about the passage from one $s$ to all $s$,
the compact threefolds form smooth projective families on a
common open $G\subset O$. The open threefolds are locally
trivial topologically there. Over a small parameter disc a
smooth isotopy of the $u$-sphere identifies all moving
punctures, including infinity. Pulling back the smooth proper
surface bundles along this isotopy gives bundles over the
fixed punctured sphere times the disc. A bundle over this
product is pulled back topologically from a single slice by
homotopy invariance. Restriction, the global kernel and proper
integration are consequently flat operations. The two maps in
\eqref{c8threeeq} agree for a single algebraic correspondence
$\Gamma$ over a possibly smaller $G$ by the Hilbert-stratum
and trace argument there. Fix that $G$ and $\Gamma$.

\paragraph{Pull back the input sections before closing.}
Write $O_b$ for a second copy of $O$, and use
\[
 \mathbf P=\{u^2+v^2=(t-b)w^2\}\subset
 O_b\times O_t\times\PP^2_{[u:v:w]},\qquad
 \mathbf V=\{(b,v)\in O_b\times\mathbb A^1:b+v^2\in G\}.
\]
The map $\mathbf P\to O_b$ is smooth. In the chart $w=1$
one eliminates $t$, and at $w=0$ one of the partials in
$u,v$ is nonzero. The projection $[v:w]$ is everywhere
defined. Denote by $\mathbf P^\circ$ the open above
$\mathbf V$. Pull back $X$ via $t$, and pull back $S$ via $b$.
On the chart $w=1$ the input sections $u=\pm iv$ give closed
immersions over $\mathbf V$
\[
 j_\pm:S\times_{O_b}\mathbf V\longrightarrow
         Z^S_G\times_G\mathbf V,\qquad s=b+v^2.
\]
The image lies over $t=b$, hence in the original smooth open.
Each immersion has codimension one. The open
$X_{\mathbf P^\circ}$ in $Z^X_G\times_G\mathbf V$ is given
by $u$ finite and $s+u^2\in O_t$. With products over
$\mathbf V$ understood, restrict $\Gamma$ to this target open
after base change and set
\[
 B^\circ=\big((j_+\times1)^*-(j_-\times1)^*\big)
          \Gamma_{\mathbf V}
 \ \in\CH^3(S\times_{O_b}X_{\mathbf P^\circ})_{\Q}.
\]
Use pullback on smooth schemes, without requiring proper
intersection of representatives. Choose any extension
$B\in\CH^3(S\times_{O_b}X_{\mathbf P})_{\Q}$ by localization,
for instance by taking closures of representatives. The two
divisors $t=b,\ u=\pm iv$ in $\mathbf P$ are copies of
$O_b\times\PP^1$. Their inverse images define maps
\[
 k_\pm:S\times_{O_b}X\times\PP^1\longrightarrow
                S\times_{O_b}X_{\mathbf P}.
\]
In the source both surfaces have parameter $b$. Write $p$ for
projection forgetting the projective line. Our cycle is
\begin{equation}\label{c9formula}
 \mathcal B=-\tfrac14\,e\circ p_*(k_+^*B-k_-^*B).
\end{equation}
All integrations in this construction are proper. The last one
lowers codimension from three to two. Pullbacks, proper
pushforwards and restriction to a fibre are compatible here
by the smooth ambient products and the refined Gysin identities
\cite[\S\S1.8, 6.2, 6.6, 19.2]{Ful}. In particular even if a
closure acquires extra components, the restriction of its
fibre class to the open is the prescribed class. No simultaneous
compactification of the two fourfolds is involved.

\paragraph{Comparison on the open for a fixed $b\in O$.}
Write $V=V_b$, a nonempty smooth affine curve, even if $b$
is outside $G$. For $\xi\in H^2(S_b)$ form the difference of
the two Gysin images of $\xi\boxtimes1$ under $j_\pm$ over
$V$. Call this class $\alpha\in H^4(Z^S_G\times_G V)$.
On every threefold fibre of this bundle, $\alpha$ vanishes.
In fact pair with any class in $H^2(Z_s^S)$, whose restriction
to surface fibres over $I_s$ is flat. If $v\ne0$, the two
points $u=\pm iv$ over $t=b$ can be joined in $I_s$ by a path
projecting to a null-homotopic loop in $O$. Go from $b$ to
$s$ along a path within $O$, returning along its reverse,
and switch branches of the square root at $s$. This requires
$s\in G\subset O$, which holds by construction. The two
restrictions in $H^2(S_b)$ agree, so their pairings cancel.
At $v=0$ the points coincide and both sections separately
intersect the fibre transversally. Poincar\'e duality proves
the vanishing for all $\xi$, including any extra divisor
classes.

The base $V$ has the homotopy type of a graph. For our bundles
over $V$ the kernel of the edge map from $H^4$ to
$H^0(V,R^4)$ is canonically $H^1(V,R^3)$. On this kernel the
two operations in \eqref{c8threeeq} agree after pullback to
$V$. To spell out functoriality, pullback gives a morphism
of the derived direct images over $V$, cup product by the
class of the relative kernel gives a morphism with degree
shift, and the trace of the smooth proper projection gives
the opposite shift. These operations, including restriction
to an open, are over $V$. Their degree-zero composite induces
the fibrewise operation on the cohomology sheaves, and
canonical truncation gives the stated action on the edge
kernel. Thus no choice of splitting of the exact sequence
is involved. The projection formula for each input section
identifies the first action on $\alpha$ with
$e(B_b^\circ)_*\xi$. Lemma~\ref{c8kernel} identifies the
other action with the restriction of
\[
 \beta=(i_{+*}-i_{-*})(a_b\xi\boxtimes1)
                  \in eH^4(X_{P_b}),
\]
where $i_\pm:X_b\times L_\pm\hookrightarrow X_{P_b}$.
The two sections are treated separately even at their crossing.

\paragraph{No projected boundary source.}
The complement of $X_{P_b^\circ}$ in $X_{P_b}$ is a disjoint
union of smooth divisors. At finite excluded values of $v$,
they are the pullbacks of $X$ to $I_c$ via $t=c+u^2$, where
$c=b+v^2\notin G$. At $v=\infty$ there are two copies of $X$
over $O$. If $b\notin G$ and $c=b$, take the single reduced
divisor over $v=0$. Localization depends only on the closed
support. Each such divisor $D$ is thus a smooth proper surface
family over an affine curve $J$ equal to $O$ or $I_c$. By
Leray, the vanishing of $eR^1g_*$, and cohomological dimension
one of $J$ for local systems, we have
\[
                 eH^2(D)=H^0(J,\mathcal V|_J)=0.
\]
Explicitly, after the invariant term vanishes, $e$ maps
$H^2(D)$ into the first filtration step and kills that step
because $eR^1g_*=0$ and the second step is zero. Thus
$e=e^2$ kills the whole group. For $I_c$ the invariant
vanishing follows by deleting the possible branch point
of $t=c+u^2$ and using the finite-cover hypothesis. A flat
section on $J$ is determined by its restriction to that open.
The automorphisms defining $e$ preserve each boundary component
and commute with Gysin. Consequently the localization sequence
\[
 \bigoplus_D eH^2(D)(-1)\longrightarrow eH^4(X_{P_b})
       \longrightarrow eH^4(X_{P_b^\circ})
\]
gives an injection in the second arrow. It follows that
$e(B_b)_*\xi=\beta$ on the whole open conic family for
\emph{every} extension $B$. This is a statement about actions
in cohomology. Equality of all such extensions in Chow is
not required.

Each $L_\pm$ has self-intersection $-1$, since their sum is a
fibre and they intersect transversally once in the smooth
surface $P_b$. The normal bundles and the transverse
intersection pull back under the smooth surface family.
Applying the difference of the two restrictions and integrating
over the complete lines therefore gives
$(-1-1-2)a_b\xi=-4a_b\xi$. This proves
\eqref{c9formula} and the theorem.
\end{proof}

\begin{corollary}[A four-intersection test on the auxiliary pencil]
\label{c9test}
Use the rank-eight pencil of Theorem~\ref{c9all} and put
$P=(1+j)(1-\delta)=4e$. Let $Z$ be any integral-coefficient
relative cycle of codimension two on $S\times_O X$. One can
also start on any smaller nonempty open and take a closure.
Write $Z_b$ for its refined restriction to a fibre and let
$P$ act on the second factor. Then the integer
\[
 m^2=\deg\big(Z_b\cdot P_*Z_b\big)
\]
is a nonnegative perfect square independent of $b$. If $m>0$,
the class $2P_*Z/m$ realizes $a$ up to a single sign throughout
$O$. An integral $Z$ with positive test exists. One can even
take $Z$ to be a single horizontal integral subvariety.
\end{corollary}
\begin{proof}
Both $P_*Z$ and $a$ give flat maps. At a full special
orthogonal point the complementary part of $H^2(S_b)$ is
algebraic and maps to zero in the simple non-Tate target.
The endomorphism algebra of the standard rank-eight
representation is $\Q$. Thus $(P_*Z)_*=c\,a$ there for a
rational $c$, and everywhere by flatness. Equivalently one
can test at any full group point in the remaining open,
which exists by the period exclusions used above.
Since $e$ kills all other target degrees, the sole
K\"unneth component of $P_*Z_b$ is in bidegree $(2,2)$.
Its square is the trace of the adjoint composite. By
Lemma~\ref{c8lattice} the target pairing is twice the source
pairing on the rank-eight part. Thus
\[
 \deg((P_*Z_b)^2)=2\cdot 8\,c^2
               =4\deg(Z_b\cdot P_*Z_b),
\]
where the second equality uses $P^t=P$ and $P^2=4P$.
This gives $m=2|c|$, an integer since $m^2$ is integral.
The normalized action follows immediately. Clear denominators
in Theorem~\ref{c9all} and take a component whose projected
action is nonzero. Vertical components cannot contribute
since their fibre action vanishes on a nonempty open.
\end{proof}

\paragraph{A search of lower dimension.}
For a proposed horizontal integral subvariety, take a fibre
on its flat locus. There the test is the signed sum over
$1,j,\delta,j\delta$ with signs $+,+,-,-$. For a translate
$hZ_b$ its term is
\[
 \sum_{i=0}^{4}(-1)^i
  \chi(S_b\times X_b,
   \operatorname{Tor}^{\mathcal O_{S_b\times X_b}}_i
          (\mathcal O_{Z_b},\mathcal O_{hZ_b})).
\]
Indeed the two Chern characters start in codimension two, so
Riemann--Roch leaves just the product of the fundamental
classes. The formula permits improper intersections.
This test also works for flat subschemes of pure top dimension
two using their top cycles. If explicit projective pencil
models, the automorphisms and an effective algebraically
closed field of definition are available, enumerate equations
in their relative product, testing on the generic fibre.
Such a search terminates under the hypotheses above. To see
that coefficients outside the field do not obstruct the
search, spread a successful subscheme over a finitely generated
algebra of coefficients. Shrink its integral parameter space
so that there is a nonempty smooth parameter open and the
subscheme is flat on a nonempty open of its product with the
pencil base. On each such connected open the intersection
number is constant by specialization. A point over the given
algebraically closed field exists in the projection of this
open and leaves a nonempty open of the pencil. Take the
closure of that family. This argument reduces a search to
four intersection numbers in dimension four once the
auxiliary models are given. It does not provide their
equations, an effective search cutoff, or a numerical degree
on the seventh power. A positive test on an isolated fibre
without a relative proposal would lack the flatness argument
at a Picard jump.

\begin{corollary}[Integral test for the four intersections]
\label{c9div}
In Corollary~\ref{c9test}, let $M_b$ denote the saturated
lattice in $\mathcal T_b$ inside $H^2(S_b,\zz)$, and let
$d_M$ be the exponent of $M_b^\vee/M_b$. Use the convention
$d_M=1$ for the trivial group. Then
\[
                 8d_M\mid m^2,\qquad 4\mid m .
\]
The invariant $d_M$ is constant over $O$. Here one uses the
rank-eight lattice even at a Picard jump.
\end{corollary}
\begin{proof}
Let $\pi_M$ be orthogonal projection to $\mathcal T_b$.
The integral action of the composite
$\,{}^t Z_b\circ P\circ Z_b$ on $H^2(S_b,\zz)$ is
\[
 \tfrac14(P_*Z_b)^\dagger(P_*Z_b)
       =\frac{c^2}{2}\pi_M=\frac{m^2}{8}\pi_M ,
\]
where the dagger denotes the adjoint on second cohomology.
The factor $1/4$ comes from $P^tP=4P$, and the factor of
two in the adjoint composite is the pairing scale.
For $\Lambda_b=H^2(S_b,\zz)$ one has
$\pi_M\Lambda_b=M_b^\vee$. Indeed an integral linear form
on the primitive sublattice extends to the full lattice and
unimodularity realizes the extension by pairing. Therefore
$(m^2/8)M_b^\vee\subset M_b$, since the image lies in both
$\Lambda_b$ and $\mathcal T_b$. Applying this first to a
primitive basis vector of $M_b$ gives integrality of $m^2/8$,
and applying it to the dual lattice gives divisibility by
$d_M$. In particular $v_2(m)\ge2$ if $m\ne0$. Finally
parallel transport carries the saturated lattices to one
another. The divisibility test is necessary. We have not
proved attainment of its smallest positive compatible value.
\end{proof}

\subsection{Inertia tests and exact dependence on the base curve}
\label{basechange9}
The quadratic substitutions in \cite[\S5]{OAI} and
Proposition~\ref{c8pencil} have a special feature. The pole of
the affine parameter becomes a single pole of order two.
We check the finite inertia and the resolution used above,
then determine exactly which finite substitutions give uniruled
models. All curves and varieties in this subsection are over
$\CC$.

\paragraph{An independent count on the punctured disc.}
Over the good parameter open, blow up $X$ along the preimage
of $B'[2]$. This is a finite \'etale multisection of degree $32$.
The quotient of the blowup by $j$ is precisely the smooth
model $Y$ from Lemma~\ref{c8lattice}. At a positive sign
inversion fixes each of the two exceptional lines pointwise.
The quotient along each has transverse coordinate $x^2$.
At a negative sign inversion exchanges the two blown-up charts.
The sheet action exchanges the two lines upstairs in both
cases. By transfer for the finite quotient and the blowup
formula there is an orthogonal decomposition of rational
local systems on this open
\[
 V_{\Q}\simeq eH^2(X,\Q)
          \ \perp\! \bigoplus_{q\in B'[2],\ +}\Q R_q .
\]
On the first summand we divide the form by two. Here $R_q$
denotes the difference of the two exceptional
classes downstairs, with labels chosen locally. At a negative
sign only the sum survives $j$ and it is fixed by the sheet
action. This construction commutes with continuation around
every puncture, whether or not the central quotient is smooth.

In the table $a$ and $d$ are the dimensions of the $-1$
eigenspaces of local monodromy on the first and second
summands. The last column counts disjoint vanishing spheres
visible in isolated node charts on the quotient.
\[
\begin{array}{lccc}
\toprule
\text{critical locus on } B & a & d & \text{spheres}\\
\midrule
\text{two exchanged points outside }B[2] &2&0&2\\
p\in B[2]\setminus\pi(B'[2])&1&0&1\\
p\in\pi(B'[2])&1&1&2\\
\bottomrule
\end{array}
\]
Indeed, the four lifts in the first row form two exchanged
pairs. In the second row the two lifts form one exchanged
pair. Each such pair supplies one $j$-invariant vanishing
direction. In the third row the two lifts have opposite
signs. In real sphere coordinates the determinants of
$j$ on the three ambient coordinates are $+1$ and $-1$,
respectively, while $\delta$ has determinant $-1$ in both
charts. Only the positive lift contributes to $a$, and there
the two labels $\pm\sqrt{t-t_0}$ exchange. Every other label
is single valued near $t_0$.

There is a potential trap in the third row. In the negative
chart, putting $T=t-t_0$, $a_0=x^2$, $w=y/x$ and $b_0=xz$
gives a model
\[
       b_0^2=a_0\bigl(a_0(1+w^2)+T\bigr).
\]
Its central fibre is singular along $a_0=b_0=0$. One cannot
apply the isolated-node formula to the whole quotient model.
Instead the two positive-chart smoothings at $w=\pm i$
give classes on a nearby compact fibre. The self-intersection
of each vanishing sphere is $-2$ by the local normal bundle
calculation, and distinct spheres have disjoint supports.
The classes are therefore independent. Each is anti-sheet by
the sign of the reflection of the sphere in its last coordinate,
and is negated by local monodromy. Their number exhausts $a+d$.
The same argument applies to the exchanged pairs, with one
sphere per pair. The decomposition on the punctured disc
shows the full operator squares to one. Its action on $V$
is consequently the product of the indicated orthogonal
root reflections. A root stays primitive in the even extension
lattice, since division by an integer greater than one would
give a nonintegral or odd square. No reflection in a vector
of square $-4$ is used.

\paragraph{Resolution over the original function field.}
Only the generic contracted K3 and a suitable open of the
parameter line need an algebraic simultaneous resolution.
Over $\CC(t)$ blow up the reduced singular closed points of
the generic ADE surface and repeat on the successive surfaces.
The centres are separable in characteristic zero, and formation
of these blowups commutes with passage to the algebraic closure.
For termination see the
\href{https://stacks.math.columbia.edu/tag/0BGE}{Stacks Project,
Tag 0BGE} on rational double points. At each geometric centre
the surface is a hypersurface of multiplicity two in a smooth
threefold. The ambient discrepancy is two and the total
transform of the equation contains the exceptional divisor
with multiplicity two. Adjunction thus gives discrepancy zero
at every step. The resulting smooth surface has trivial
canonical bundle and has no exceptional $(-1)$-curve by
adjunction. This is the minimal resolution.
After shrinking the curve, all the finitely many centres
spread as finite \'etale schemes. The blowups and their
geometric fibres agree there, by generic flatness applied
to the normal cones. Indeed the graded pieces of a flat
associated graded algebra are flat, so induction gives flatness
of every quotient by a power of the ideal. Its powers then
commute with restriction to a fibre by the ideal exact
sequences, hence so does the blowup. Smoothness
of the final family follows after deleting finitely many
further parameters by properness. This procedure never
requires naming the individual exceptional components over
$\CC(t)$. In particular the analytic choice of small resolutions
used to compute a limiting period is not used for descent of
a resolution at a critical parameter.

\begin{theorem}\label{sharpbase9}
Let $\varphi:C\to\PP^1_t$ be a finite map of degree $m$ from a
smooth connected projective curve. Write
\[
  \begin{gathered}P=\varphi^*(\infty)=\sum n_i p_i,\qquad
  b=\#\{i:n_i\text{ odd}\},\\
  H=\sum\lceil n_i/2\rceil p_i,\qquad
  \lambda=2g(C)-2+(m+b)/2.\end{gathered}
\]
The pullbacks of the generic fibres of $S$ and $X$ in
Proposition~\ref{c8pencil} admit normal projective birational models
$p:Z_C\to C$ and $q:X_C\to B'\times C$ with canonical
singularities, the latter map finite of degree two. The generic
fibre of $p$ is the polarized contraction, with the pullback
of $S$ as its minimal resolution. Their
dualizing sheaves are
\[
 \omega_{Z_C}\simeq p^*\omega_C(H),\qquad
 \omega_{X_C}\simeq q^*(L\boxtimes\omega_C(H)).
\]
The Kodaira dimensions of smooth projective models are
\[
\begin{array}{c|ccc}
 &\lambda<0&\lambda=0&\lambda>0\\ \hline
 S\text{ side}&-\infty&0&1\\
 X\text{ side}&-\infty&2&3
\end{array}
\]
Each side is uniruled precisely when $C\simeq\PP^1$ and
either $m=1$ or $P=2p_1$. For $\lambda=0$ the model $Z_C$
has trivial dualizing sheaf and $H^1(\mathcal O_{Z_C})=
H^2(\mathcal O_{Z_C})=0$.
\end{theorem}

\begin{proof}
\textbf{An auxiliary double cover.}
Choose a finite $s$ in the common good open for the models
and their identifications, away from the branch values of
$\varphi$. Let $h:C'\to C$ be the normalization in
$u^2=\varphi-s$ and let $\psi:C'\to\PP^1_u$ be the map
given by $u$. The $m$ simple zeros ensure connectedness.
The branch points of $h$ are these zeros and the $b$ odd
poles. The identity $2\deg\psi=2m$ gives $\deg\psi=m$.
Pull the polarized ADE model $\mathcal Z_s$ on the square
line from Proposition~\ref{c8pencil} back by $\psi$, obtaining
$p':Z'\to C'$. All geometric fibres are still integral ADE
K3 surfaces. Flatness and normal fibres over the smooth
curve give normality. The total space is canonical by
\href{https://arxiv.org/abs/alg-geom/9712018}{Kawamata,
\emph{Deformations of canonical singularities}, Main Theorem},
applied locally at each fibre. The fibration is Gorenstein
and its relative dualizing line is
$(p')^*\psi^*\mathcal O_{\PP^1}(1)$ by base change.

Use the diagonal involution $\tau$ given by $u\mapsto-u$
on both factors of the fibre product. Its finite quotient
$Z_C$ is normal and projective. For projectivity one can
tensor an ample line bundle with its translate and take
the invariant section ring. The descent over the common
parameter open in Proposition~\ref{c8pencil} identifies the
generic contraction downstairs with the given one after
pullback by $\varphi$. Thus its function field is that of
the required base change of $S$.

\paragraph{Descent of the canonical divisor.}
Write $\omega$ for the relative form on $Z'$ obtained from
the finite-parameter frame with denominator $z$. It is
invariant for the natural action on relative forms and has
divisor $(p')^*\psi^*(\infty)$ by the two frame computations
above. The frame is meromorphic on the compact square line
and hence algebraic. For a nonzero rational differential
$\eta$ on $C$, the top form $h^*\eta\wedge\omega$ (with
base pullbacks understood) descends rationally. Its divisor
downstairs is computed at the generic points of the fibres.
There are no horizontal contributions.

At a finite unramified point of $h$, $\omega$ is a unit. At
a point over $s$ the whole ADE family descends locally across
$u=0$ by the trivial stabilizer action on the contraction.
In a parameter $r=v^2$ on the base the order one from
$dr=2v\,dv$ cancels exactly the ramification of the quotient
map of total spaces. These neighbourhoods downstairs are
canonical by the same theorem of Kawamata. Over an even pole
$n_i=2k$ the base cover is unramified, $u$ has pole order
$k$, and the coefficient in excess of $\operatorname{div}\eta$
is $k$.

At an odd pole $n_i=n$ choose $r=v^2$ locally on $C'\to C$.
Then $u$ has pole order $n$ on $C'$. The involution on the
central contracted surface acts by $-1$ on its canonical
forms, from the frame with denominator $z/u$. It cannot fix
that surface pointwise. Since the fibre is integral, the
quotient is \'etale in codimension one in this neighbourhood.
At the generic point upstairs the order of $dr\wedge\omega$
is $1+n$. The pullback of $p^*(p_i)$ has multiplicity two
there, so the contribution is $(1+n)/2$ times $p^*(p_i)$.
This calculation uses the Cartier fibre, which need not be
reduced. We obtain the actual Weil divisor
$p^*(\operatorname{div}\eta+H)$ of the descended top form.
In particular the canonical divisor is Cartier.

To check canonicity at an odd pole, let $E$ be any
exceptional valuation downstairs and $E'$ a prolongation
of ramification index $e'$ to $Z'$. Normalizing a model
carrying $E$ in the finite extension and using the tame
different of order $e'-1$ at $E'$ gives
\[
 a(E',Z')+1=e'\bigl(a(E,Z_C)+1\bigr).
\]
There is no boundary term on the original spaces because
the quotient is \'etale in codimension one here. The left
side is positive and $a(E,Z_C)$ is integral by the Cartier
calculation. Hence $a(E,Z_C)\ge0$.

\paragraph{The other pencil.}
On $B'\times C$ interpret $\pi^*(d_0+\varphi d_1)$ as a
section of $(L\boxtimes\mathcal O_C(H))^2$. Take its finite
flat double cover. At finite points its fibres over $C$ are
smooth or have only ordinary double points, so the total
space is canonical as above. At an even pole the rescaled
branch section restricts to a nonzero multiple of $\pi^*d_1$,
whose divisor is smooth. At an odd pole it is $r$ times a
section with the same smooth restriction. At the crossing of
the two branch components the equation is analytically
$z^2=r y$ with one extra free coordinate. This is an $A_1$
surface singularity times a smooth curve, hence canonical.
Elsewhere at that pole the cover is smooth. Adjunction in
the total space of $L\boxtimes\mathcal O_C(H)$ gives the
asserted dualizing line since $\omega_{B'}$ is trivial.

\paragraph{Plurigenera and rational curves.}
Canonical singularities preserve plurigenera on resolution.
On the K3 side $p_*\mathcal O_{Z_C}=\mathcal O_C$ by Stein
factorization and geometric connectedness of the generic
fibre. Thus the $k$th plurigenus is $h^0(C,\omega_C(H)^k)$.
On the other side the direct image of the structure sheaf
is the sum of the trivial bundle and
$L^{-1}\boxtimes\mathcal O_C(-H)$. Writing $D=\omega_C(H)$,
the $k$th plurigenus is therefore
\[
 h^0(B',L^k)h^0(C,D^k)
  +h^0(B',L^{k-1})h^0(C,D^k(-H)).
\]
Here $\deg D=\lambda$, $\deg H>0$, and $h^0(B',L^k)$ grows
quadratically by Riemann--Roch and ampleness. When
$\lambda=0$ necessarily $C=\PP^1$ and $D$ is trivial.
Riemann--Roch on the curve gives the table.

For $\lambda<0$ on the K3 side, intersect the canonical
divisor on a resolution with the square of a pulled-back
ample class as in Proposition~\ref{c8pencil}. The result is
negative, so the uniruledness criterion used there applies.
On the $X$ side, over a general point of $B'$ the covering
curve branches at $m$ simple finite zeros and $b$ odd poles.
Indeed $-d_0/d_1$ is nonconstant and thus avoids the branch
values of $\varphi$ at a general point. Riemann--Hurwitz
gives genus $1+\lambda$, which is zero in the negative case.
The generic genus-zero curve splits after finite extension,
giving uniruledness. For $\lambda\ge0$ the nonzero
pluricanonical sections exclude uniruledness on either side.
Finally $\lambda<0$ means $g(C)=0$ and $m+b=2$, yielding
the two cases stated.

For the last assertion, cohomology and base change and
relative duality give $R^1p'_*\mathcal O_{Z'}=0$ and
$R^2p'_*\mathcal O_{Z'}=\psi^*\mathcal O(-1)$. The latter
line has negative degree. Leray gives
$H^1(Z',\mathcal O)=H^1(C',\mathcal O)$ equivariantly
and $H^2(Z',\mathcal O)=0$. Taking invariants is exact
for the finite group in characteristic zero and commutes
with coherent cohomology of the finite quotient by averaging.
The groups downstairs are $H^1(C,\mathcal O)$ and zero,
which proves the assertion.
\end{proof}

\paragraph{Boundary examples and scope.}
On $\PP^1$ the complete list of pole partitions at
$\lambda=0$ is
$(1,1),(2,1),(3),(2,2),(4)$.
For instance $t=u+1/u$ and $t=u^2$ both have degree two
but only the latter works for the uniruledness argument.
The criterion concerns these two pencils with smooth leading
member. It makes no assertion of a smooth crepant resolution
at the boundary. For the broader canonical bundle formula
see \href{https://doi.org/10.4310/jdg/1090347529}{Fujino and
Mori, \emph{A canonical bundle formula}}. A related analysis
of ramification for a different family appears in
\href{https://arxiv.org/abs/1501.04019}{Doran, Harder,
Novoseltsev and Thompson, \emph{Calabi--Yau threefolds fibred
by mirror quartic K3 surfaces}}, Proposition 2.4.

\section{A uniform degree test and a relative summand}\label{uniformsec}
Set $B_0=\mathcal U_{\Q}$ and let $p:X=S^7_{/B_0}\to B_0$ be the
relative seventh power. All Chow groups in this section have
rational coefficients. The projector
\[
 e=\frac{1}{7!}\sum_{\sigma\in\mathfrak S_7}
       \operatorname{sgn}(\sigma)\Gamma_\sigma
       \circ\prod_{i=1}^7\frac{1-\Gamma_{\iota_i}}2
\]
is a relative Chow idempotent. Indeed the product is invariant
under permutation of its factors and each of the two averaging
operators is idempotent. It is self-transpose since inversion
preserves the sign. The involution is trivial in degrees zero
and four, so the image in cohomology is exactly the middle
line $\bigwedge^7 W$, even at a Picard jump. This line is
nondegenerate since the determinant of the pairing of $W$ is
nonzero.

Fix a relative projective embedding. For $b\in B_0(\CC)$ let
$\delta(b)$ be the least degree of an effective dimension-seven
cycle $Z$ on $X_b$ with
\[
                 \deg\big((e_* Z)\cdot(e_* Z)\big)\ne0,
\]
and let it be infinite if none exists. This is a test using an
intersection number. Nondegeneracy in dimension one identifies
it with nonvanishing of the projected class. By linearity a
single effective component suffices whenever any rational cycle
has nonzero projection.

\begin{theorem}\label{boundtest}
The following are equivalent.
\begin{enumerate}
\item The volume is algebraic on the geometric generic fibre.
\item Some integer $N$ bounds $\delta$ on a Zariski dense set of
complex fibres.
\item One integer bounds $\delta$ on every complex fibre.
\item Every complex fibre has algebraic volume.
\end{enumerate}
In (2) it suffices to bound $\delta$ on Zariski dense subsets
of infinitely many distinct irreducible divisors of the base.
If (1) fails, then for each $N$ at most finitely many distinct
divisors can satisfy this test for $N$.
\end{theorem}
\begin{proof}
For each $j\le N$ take the projective relative Chow variety of
dimension-seven cycles of degree $j$. On each connected component
the integer obtained by clearing the fixed denominators of the
displayed intersection test is constant. Indeed cycle classes in
a smooth proper ambient family are locally constant under
parallel transport in a connected family of cycles. This can
also be checked along curves in the parameter space by pulling
back to their normalizations and using compatibility of cycle
classes with specialization. The projector is defined on the
entire ambient family and the self-pairing is unchanged by
monodromy. Thus the successful components have closed image in
the base. There are finitely many for bounded degree. The union
$Z_N$ of these images is exactly $\{\delta\le N\}$.

Consequently (2) gives (3), and (3) gives (4). If (4) holds,
the irreducible complex base is covered by the countably many
$Z_N$. A closed ball in a coordinate chart cannot be covered
by countably many proper analytic subsets, so some $Z_N$ is the
whole base. A successful component therefore dominates the base.
The relative Chow spaces, projector and intersection test are
defined over $\Q$, and geometric components of a finite type
parameter space descend to $\overline{\Q}$. A closed point on
the generic fibre of a dominating component yields the required
cycle over a finite extension of $\overline{\Q}(B_0)$. This
proves (1). Conversely a geometric generic cycle descends to a
finite extension and spreads over an open there. At least one
effective component has nonzero projected class, and its degree
is fixed after shrinking. This gives (2). Finally a proper closed
subset of an irreducible base contains at most finitely many
irreducible divisors, proving the last assertion.
\end{proof}

For example, Proposition~\ref{dense} with $d=2$ supplies a dense
set with finite $\delta$. A bound there would suffice. Neither
analytic density nor the existence of individual exceptional
cycles bounds their degrees. The fixed splitting locus of
Corollary~\ref{splitcurves} alone lies in a proper closed subset.

\subsection{A lower bound for cycles built from proper powers}
At a Picard jump the obvious construction takes the product of
the extra divisor with a volume in six slots. There is a precise
integral obstruction to making this construction uniform. Work in
a simply connected marked coordinate ball in $B_0(\CC)$ and set
\[
 H=H^2(S,\zz)^-,\qquad \Delta=|\det H|.
\]
Thus $H_{\Q}=W$. Choose a generator $\omega$ of $\bigwedge^7H$.
For a dimension-seven integral cycle $Z$ on the seventh power,
let $a(Z)$ be the integer determined by
\[
 a(Z)\omega=
 \operatorname{wedge}\left((1-\iota^*)^{\otimes7}
       [Z]_{2,\ldots,2}\right).
\]
Here the K\"unneth projection is integral since K3 cohomology
is torsion free, and the last map is the exterior quotient,
without division by $7!$. In particular $a(Z)\ne0$ precisely
when the test defining $\delta$ succeeds.

\begin{theorem}\label{indexbound}
At a Picard-sixteen fibre with $\End_{\rm Hdg}(T)=\Q$ let
$\nu$ be a primitive generator of the integral divisor direction
in $H$, and put $g=\gcd\{(\nu,h):h\in H\}$. Suppose for some
positive integer $M$ that $M[Z]$ is an integral sum of classes
of external products of integral algebraic cycles on disjoint
proper blocks of the seven factors, allowing any permutation.
Then
\[
                 \frac{|(\nu,\nu)|}{g}\ \mid\ M a(Z),
                 \qquad g\mid\Delta .
\]
For a compact subset $K$ of the marked ball there is a constant
$C_K>0$ such that every such effective $Z$ above $K$ with
$a(Z)\ne0$ satisfies
\begin{equation}\label{degreelower}
                 \deg Z\ \ge\ \frac{|(\nu,\nu)|}{M\Delta C_K}.
\end{equation}
There are sequences of fibres with these hypotheses and $d=2$
converging to any chosen period locally in the family, with
$|(\nu,\nu)|$ tending to infinity.
\end{theorem}
\begin{proof}
The divisibility and compact estimate are
\cite[Proposition 4.2]{Seventeen} applied to $k=1,m=6$.
For the last assertion use the construction in
\cite[Theorem 5.1]{Seventeen} with a single odd prime,
choosing successively smaller period neighbourhoods.
The chosen line represents $-4$, giving $d=2$.
These steps do not use the uniform cycle input there.
\end{proof}
\subsection{The relative determinant}
\begin{corollary}[What descends in Chow]\label{relative}
Under any of the equivalent conditions of Theorem~\ref{boundtest},
the relative summand $(X,e)$ contains a direct summand isomorphic
to the seventh Lefschetz power with the sign character of the
cover $B_1\to B_0$ given by $s^2=BD$. Its complement has zero
cohomology on every geometric fibre.
\end{corollary}
\begin{proof}
The cover is finite \'etale and geometrically connected since
$BD$ has odd order at the generic point of $b_1=2$ in the
ambient affine space. Let $\epsilon$ denote its deck involution.
Take a nonzero projected geometric generic cycle. Its class
after twist by seven is fixed over $\Q(B_1)$ by
Theorem~\ref{orientation}. Normalized trace from a finite
field of definition over $\Q(B_1)$ keeps that class. Take a
closure on $X_{B_1}$ and apply $e_*$ and $(1-\epsilon^*)/2$.
The resulting cycle $z$ is exactly anti-invariant in Chow and
still has the same nonzero generic class. The relative pairing
\[
 \mu=p_*(z\cdot z)\in\CH^0(B_1)=\Q
\]
is nonzero by nondegeneracy on the generic line. Compatibility
of the pairing with restriction gives the same nonzero number
on every fibre.

The correspondence $q=(z\boxtimes_{B_1} z)/\mu$ satisfies
$q^2=q$ by multiplying and integrating the middle factors.
It obeys $eq=qe=q$ by self-transposition of $e$. The maps given
by $z$ and its transpose divided by $\mu$ split off
$\Lef^{\otimes7}$. Both maps are anti-invariant, so their product
is invariant. Descent uses pullback and half the pushforward
of the double cover, whose composition upstairs is averaging.
Equivalently the sign object downstairs is the image of
$(1-\epsilon)/2$ on the finite \'etale motive of $B_1$, and
the two maps descend with that source or target. The complementary
projector $e-q$ realizes zero since $q$ already spans the line.
\end{proof}

\begin{lemma}[Removing a generically zero projector]\label{vertical}
Let $Y\to B$ be smooth projective of relative dimension $r$ over
a smooth integral base of finite type in characteristic zero.
A rational idempotent in $\CH^r(Y\times_B Y)$ that vanishes over
the geometric generic point vanishes over $B$.
\end{lemma}
\begin{proof}
Vanishing over the geometric generic point descends to the
generic point by finite extension and trace, since any rational
equivalence uses finite data. Write $P$ for the idempotent.
There is a nonempty open over which $P$ is zero by the direct
limit description of Chow groups. By localization $P$ is
represented over the complementary proper closed subset $Z$.
Discard from $B$ a closed subset of $Z$ of strictly smaller
dimension so that the remaining components of $Z$ are smooth,
disjoint and have trivial normal bundles. This is possible by
generic smoothness and local triviality. Work on this open.
Flat pullback to $Y^3_{/B}$ of the two copies defining $P^2$
keeps them supported on the inverse images of the same
components. Different components are disjoint. For the same
component $i:Z_j\hookrightarrow B$ of codimension $c>0$, write
$I$ for its inverse image inclusion on this triple product.
The two factors have the form $I_*\beta,I_*\gamma$. Their
product is
\[
 I_*\big(\beta\cdot\gamma\cdot c_c(N_I)\big)=0
\]
by self-intersection \cite{Ful}, since $N_I$ is pulled back
from the trivial normal bundle of $Z_j$. Pushing forward gives
$P=P^2=0$ on the chosen open. The remaining support now has
smaller dimension. Finite induction proves the claim.
\end{proof}

This extends the curve-base argument of \cite[\S3]{Zhe} to
the base dimension needed here. Under the hypotheses of
Corollary~\ref{relative}, assume in addition that the geometric
generic motive of $S$ is finite-dimensional in Kimura's sense.
Then the same holds for its seventh power. The idempotent
$e-q$ over the geometric generic point is homologically trivial,
hence numerically trivial and nilpotent \cite{Kim}. An idempotent
that is nilpotent is zero. Lemma~\ref{vertical} now gives $e=q$
over the full base. Thus the relative Chow isomorphism would
follow from a geometric generic volume and geometric generic
finite-dimensionality. The latter is established separately in Theorem~\ref{kim9}.

\paragraph{An obstruction to direct transfer from a pencil.}
Suppose a connected smooth quartic pencil has at least one
Picard-one fibre, as claimed for the pencil in \cite{Zhe}.
Its Picard-jump points are countable. On a universal cover each
nonzero primitive rational vector imposes an analytic period
equation. None holds identically by the Picard-one fibre,
and a discrete subset of a second countable curve is countable.
Take their countable union and project to the pencil.
Consequently the contraction procedure of Section~9 applied
to rank-seven transcendental members of this pencil gives at
most countably many periods up to rational change of basis.
The local finite-fibre argument in Proposition~\ref{dense}
then gives at most countably many Picard-fifteen parameters
of \eqref{grid} accessible by this direct identification.
This does not rule out dense countable subsets. It shows
exactly why a separate control such as the degree bound in
Theorem~\ref{boundtest} would still be needed to deduce the
generic assertion by this method.

\begin{proposition}[The rigidity test for the natural ruling]\label{rigid}
For general branch parameters the rank-two weight-one system
$\mathcal E$ on the smooth locus of the $x$-ruling of \eqref{grid}
is irreducible and has rigidity index at most $-4$. In particular
it cannot be a tensor product of rigid systems up to a rank-one
twist on that punctured line.
\end{proposition}
\begin{proof}
At fixed $x$ the four branch values in $y$ are $c_1,c_2$ and
the two roots of $Q(x,t,y)$. At $x=2,-2$ the latter coalesce.
At the four roots of $Q(x,t,c_1)Q(x,t,c_2)$ one of them
coalesces with a fixed value. Generically these six values of
$x$ are distinct and avoid $b_i$. Each collision gives
nonscalar monodromy. Indeed after a finite base change ordering
the points and removing the quadratic twist, the elliptic
double cover has Legendre parameter their cross ratio. A collision
of just one pair sends this parameter to $0,1$ or $\infty$ with
positive local degree. At each of these values a positive power
of the local Legendre monodromy is nontrivial unipotent by the
nodal degeneration formula. Therefore the original matrix
cannot be scalar.

The same cross ratio is nonconstant. After compactifying its
parameter curve one obtains a finite map to the Legendre line.
Deleting all branch values and their inverse images gives a
finite covering, so the pulled-back monodromy has finite index
in the Legendre monodromy. The latter contains the two
transvections with off-diagonal entries $2$ and $-2$ in
opposite positions, from the two intersecting vanishing cycles
at zero and one \cite{Leg}. Powers of these still have distinct
fixed lines and imply irreducibility.

For $j$ the inclusion of the smooth open, a nonscalar two by
two matrix has centralizer dimension two, a scalar one dimension
four. Thus with $s$ nonscalar punctures, additivity of Euler
characteristic gives
\[
 \chi(\PP^1,j_*\End\mathcal E)=8-2s\le-4.
\]
An irreducible physically rigid system would give two by
\cite[Theorem 1.1.2]{Katz}. A rank-one twist leaves the
endomorphism system unchanged. Since two is prime, a tensor
factorization must have only one factor of rank greater than
one. This proves the assertion.
\end{proof}

Zheng's separate determinant preprint \cite[Theorem B,
Theorem 6.2 and Corollary 6.4]{ZhePath} concerns rigid
coefficients with specified geometric realizations. The
proposition rules out its direct application to this rank-two
coefficient on the ruling. A different presentation or a
comparison of other summands would require additional work.
The use of a single parity trace in \cite[\S1.3]{ZhePath}
is also relevant to the cancellation in Lemma~\ref{spintrace}.

\section{Degree, specialization and the remaining geometric test}\label{degree8}

A point count detects a Frobenius character. To pass from
positive characteristic to characteristic zero we need control
of actual representatives. We first give an arithmetic form
of Theorem~\ref{boundtest}, then calculate exactly what integral
contractions of lower powers can produce at odd primes. Finally
we give a deformation test on one fibre and examine the converse
to the Chow splitting argument.

\subsection{Bounded degree over varying characteristics}
Use the smooth projective model over the whole of $\mathcal U$.
Fix a relatively very ample divisor $A$ on the surface, invariant
under the deck involution, by tensoring a very ample bundle with
its transform. Use the Segre polarization on the seventh power.
Write $\delta$ for the test of Section~\ref{uniformsec} with
this embedding, over algebraically closed residue fields. This
choice does not change any of the equivalent assertions there.
The bounded complexity principle for a fixed cohomology class
over a number field goes back to
\href{https://arxiv.org/abs/0901.4853}{Br\"unjes and Serp\'e}.
Here we allow the parameter, field and projected class to vary.
Only the degree of one geometric component is bounded.

\begin{theorem}\label{arithdegree}
For each positive integer $N$, the geometric condition
$\delta\le N$ defines a closed subset $\mathcal Z_N$ of
$\mathcal U$. The following are equivalent to
Theorem~\ref{boundtest}\textup{(1)}.
\begin{enumerate}
\item One bound suffices at a Zariski dense set of closed
points of $\mathcal U$ in positive characteristics.
\item One bound suffices at all geometric points of $\mathcal U$.
\item For some $N$, the numbers
$\#\mathcal Z_N(\F_p)/p^4$ are unbounded as $p$ varies.
\end{enumerate}
No bound on the extension defining a geometric witness is needed.
If the generic assertion fails, then for each fixed $N$ there
is a constant $c_N$ such that, outside finitely many residue
characteristics depending on $N$,
\[
                 \#\mathcal Z_N(\F_q)\le c_N q^4
\]
for every finite extension of the prime field.
\end{theorem}

\begin{proof}
The relative projector $e$ is a fixed rational combination of
graphs of automorphisms. On every geometric fibre the image in
rational \'etale cohomology is a nondegenerate line, using an
auxiliary prime invertible in the field. This follows from
smooth proper base change or directly from the invariant
dimension computation. Hence we may test a single integral
closed subvariety, since an effective cycle with nonzero
projection has such a component.

Here are details on boundedness which avoid a universal cycle
on a potentially singular Chow parameter space. A dimension-seven
integral subvariety of degree $j$ in projective space is cut out
set-theoretically by forms of degree $j$. Indeed, given a point
outside it, project to $\PP^8$ from a general centre. The centre
can be chosen disjoint from the variety and the point, with the
linear fibre through the point also disjoint from the variety,
by the dimension count. The projection on the variety is finite
since the pulled-back hyperplane class is ample. Its image is a
hypersurface of degree at most $j$ missing the image point.
Pull back and raise the degree by a factor nonzero at the point
if necessary. The case of ambient dimension eight uses the
hypersurface itself.

Inside the fourteen-dimensional fibre choose seven such forms
successively avoiding the generic points of the components of
dimension above seven in the preceding intersection. This is
possible over an algebraically closed field by the base locus
just proved and finite prime avoidance. The resulting proper
intersection has the given variety as a component. The tuples
of equations of degrees $1\le j\le N$ are parametrized by
finitely many finite type schemes. Restrict to intersections
of dimension seven, a constructible condition by projectivity.

After stratifying and taking surjective finite covers of strata,
all geometric components of these intersections occur in finitely
many projective flat families with geometrically integral fibres.
For clarity, over the generic point of each reduced irreducible
parameter scheme take a finite extension defining every reduced
geometric component, allowing an inseparable extension. Normalize
in this field and take closures. Over a dense open the normalization
is finite surjective, and the closures are flat with geometrically
integral fibres by generic flatness and openness of geometric
integrality for proper flat families. Their union covers the
intersection set-theoretically there, after removing the image
of the constructible complement, whose closure misses the generic
point. The fibres all have dimension seven, so this lists their
components. Continue on the remaining closed sets by Noetherian
induction.

The degree and the intersection test are constant on each
integral parameter piece of such a list. For the latter, specialize
from its generic point along a discrete valuation ring centred at
any specified point. One can obtain such a ring by normalizing
the blowup of the closure at the point after localization and
taking a generic exceptional divisor, or by normalization in
dimension one. A flat family specializes to its fibre cycle.
Specialization commutes with products in the smooth ambient
family, the graph actions and proper degree
\cite[Chapter 20]{Ful}. Therefore the degree and test are
unchanged, also across residue characteristics. Chevalley's
theorem now shows that $\mathcal Z_N$ is constructible.

The successful condition is stable under specialization even
when the particular parameter piece ceases to exist. Choose a
trait as above from the more general point to the special one.
A generic witness is defined over a finite extension. Extend the
valuation and take its closure in the projective ambient family.
It is flat over the valuation ring by torsion freeness. The
special cycle is effective of the same degree and retains the
nonzero test. This gives closedness. All these arguments are
geometric, so passage to algebraically closed residue fields
does not change the test.

A closed subset containing the generic point or a dense set
is the whole base. Conversely a geometric generic witness gives
one such $N$. If $\mathcal Z_N$ is proper, it lies in the zero
set of a nonzero integral polynomial in the five parameters
after denominators are cleared. Outside the primes at which it
reduces to zero, slicing by coordinate lines, or the polynomial
zero bound over finite fields, gives the assertion with $c_N$
equal to its degree. Finally the complement of $\mathcal U$ in
affine five-space also has bounded degree and hence
$\#\mathcal U(\F_p)=p^5+O(p^4)$. This proves all equivalences.
\end{proof}

For a single fibre over a number field with good integral model
the same argument on the base of good primes gives an exact
alternative. A bounded geometric degree at infinitely many primes
is equivalent to algebraicity over the algebraic closure in
characteristic zero. Otherwise the minimum degrees tend to
infinity outside finite sets of primes. The finite-field
construction of Proposition~\ref{finitevolume} alone yields
neither of the required uniform estimates.

\subsection{The integral normalization and a global degree estimate}

\begin{proposition}\label{exactlattice8}
For the complex surfaces \eqref{grid}, $H=H^2(S,\zz)^-$ has
$\Delta=2^7$ and its cup form divided by two is integral
unimodular. In particular $g=2$ in Theorem~\ref{indexbound}.
Put $E=2^7\,7!\,e$, an integral correspondence. With the exterior
quotient convention of that theorem,
\[
              \deg(Z\cdot E_*Z)=-a(Z)^2 .
\]
For every effective cycle $Z$ of dimension seven on any such
complex fibre one has the uniform estimate
\[
 |a(Z)|\le C_A\deg Z,\qquad
 C_A^2=2^7\,7!\binom{14}{7}\,2^{14}(1+6/s)^7,\qquad
 s=\deg(A^2).
\]
\end{proposition}
\begin{proof}
The invariant integral lattice consists of divisor classes because
the involution negates the holomorphic two-form. Every invariant
line bundle admits a linearization. Indeed a chosen isomorphism
with its transform has square a scalar, which can be rescaled to
one. Here $\operatorname{Pic}^0(S)=0$, so invariance of the
class suffices. A nonzero invariant rational section exists by
taking a sum with its transform, or multiplying an anti-invariant
section by an anti-invariant rational function. Its divisor is
invariant. Away from the five ramification curves each prime orbit
sum descends by pullback from $R$. Thus the invariant lattice
is generated by $\pi^*\operatorname{Pic}(R)$ and the five
ramification curves. Twice each curve is the pullback of its
branch component, and their sum descends by the square-root
bundle.

There are no other binary relations. A descending subset would
give an even sum of strict branch components in
$\operatorname{Pic}(R)$, by doubling and injectivity of pullback.
At the exceptional divisor of any crossing between two different
components, this forces both or neither to be selected. Their
incidence graph is connected. The self-node at infinity gives
no additional restriction. The index is therefore $2^4$, and
the invariant discriminant has absolute value $2^{15}/2^8=2^7$.
The primitive orthogonal complement in the unimodular K3 lattice
has the same discriminant group up to reversal of the form.
It is killed by two since the sum of the two eigensublattices
contains twice the ambient lattice. All seven Smith entries on
$H$ must consequently be two. This also proves $g=2$ for a
primitive vector.

If $i(\omega)$ is the alternating tensor without factorial
denominator, then
\[
 e_*[Z]=\frac{a(Z)}{2^7\,7!}\,i(\omega),\qquad
 (i(\omega),i(\omega))=7!\det H=-7!\,2^7.
\]
The minus sign is from signature $(2,5)$. Self-adjointness and
idempotence of $e$ give the asserted intersection identity.

We give the uniform estimate even for improper intersections.
Write $X=S^7$ on a fibre and $L_X=\sum A_j$ for the sum of
the seven pullbacks. Let $Z_1,Z_2$ be integral seven-dimensional
subvarieties, $Y=Z_1\times Z_2$, and blow up $Y$ in its intersection
with the diagonal of $X$. Write $D'$ for the exceptional Cartier
divisor, $L$ for the pullback of the sum of the two $L_X$'s and
$N=L-D'$. We may omit the disjoint case. The diagonal ideal
is generated after this twist by the two by two minors in
projective coordinates. Hence $N$ and $L$ are nef. The refined
diagonal intersection formula and the blowup definition of
Segre classes \cite[Chapters 4 and 6]{Ful} give
\[
 \deg(Z_1\cdot Z_2)=
 \sum_{i=1}^{14}(-1)^{i-1}\int_{\operatorname{Bl}Y}
         (D')^i\,p_1^* c_{14-i}(T_X).
\]
Here $p_1$ maps to the first copy of $X$.
In cohomology $c(T_X)=\prod_{j=1}^7(1+24 A_j^2/s)$.
For intersection degrees one may use this expression by the
projection formula back to the smooth $X$. Each pulled-back
$A_j$ is nef and bounded by $L$ in nef order. Expand
$(D')^i=(L-N)^i$. Each mixed degree after omitting its scalar
coefficient lies between zero and $\int L^{14}$, since
$L-N$ is effective and all other factors are nef.
Moreover $\int L^{14}=\binom{14}{7}\deg Z_1\deg Z_2$.
The total of the absolute scalar coefficients is bounded by
$\sum_{k=0}^7\binom7k(24/s)^k2^{14-2k}=2^{14}(1+6/s)^7$.
Use bilinearity for effective cycles and sum over the $2^7\,7!$
graphs in $E$, all preserving the polarization. Taking the
square root gives the stated bound.
\end{proof}

Thus the compact set and the unknown metric constant in
\eqref{degreelower} can both be eliminated for this polarization.
For the products tested there the lower bound becomes
$|(\nu,\nu)|/(2M C_A)$. No estimate on the size of an arbitrary
indecomposable cycle follows in the opposite direction.

\subsection{Consequences of the integral calculation}
The proofs and the general lattice problem are separated in
\cite{Seventeen}. We record the three consequences needed to
interpret the degree test. Work at a Picard-sixteen fibre with
$\End_{\rm Hdg}(T)=\Q$. Put $n=(\nu,\nu)$.
\begin{theorem}[{\cite[Theorem 2.1 and Proposition 4.1]{Seventeen}}]\label{contract8}
At an odd prime $\ell$, start with all integral rational
$\mathrm{SO}(T)$-invariants in at most six slots of
$H\otimes\zz_\ell$, allowing $\zz_\ell$ coefficients. Take
sums, products, permutations and arbitrary cup contractions.
In seven free slots the raw exterior image is exactly
$6!n\zz_\ell\,\omega$. For integral cycles on at most six
copies of $S$, the corresponding image is contained in
that ideal.
\end{theorem}
\begin{corollary}\label{primejump8}
The sequences in Theorem~\ref{indexbound} can have
$v_\ell(n)$ tending to infinity simultaneously at any finite
nonempty set of odd primes. Bounded clearing factors and
bounded degree cannot then give a nonzero test from these
lower powers, even with auxiliary contractions.
\end{corollary}
\begin{proof}
Use the simultaneous sequence of \cite[Theorem 5.1]{Seventeen}
and combine Theorem~\ref{contract8} with
Proposition~\ref{exactlattice8}.
\end{proof}
\begin{theorem}\label{unbounded8}
At $d=2$ let $\mathcal C_\ell$ be the $\zz_\ell$-span of
integral algebraic classes in $H^{14}(S^7,\zz_\ell)$ and
$\mathcal D_\ell$ its submodule generated as above from the
first six powers. The quotient is finite with a cyclic quotient
of order at least $\ell^{\max(0,v_\ell(6!n)-v_\ell(K))}$
for an integer $K>0$ independent of the fibre.
\end{theorem}
\begin{proof}
Clear the coefficients of the relative cycle of
Corollary~\ref{relative} on the orientation cover. Refined
restriction gives integral classes with constant nonzero
absolute coefficient $K$ by Proposition~\ref{exactlattice8}.
Theorem~\ref{floccari} supplies the sixfold volume.
Apply \cite[Proposition 4.1]{Seventeen}. This supplies the
uniform input for the application there using (C) instead
of the self-power theorem of \cite{OAI}.
\end{proof}

\subsection{A test using a single subvariety}

Here is a geometric alternative to searching through bounded
degrees. We use \href{https://doi.org/10.1007/BF01390023}{Bloch's
semiregularity theorem}, including the compatibility of the
obstruction map with contraction of the fundamental class.
For the determinant application compare
\href{https://rstation.ai/problems/hodge_conjecture/papers/109}
{\texttt{claude\_ospina}, rStation 109, Theorem 5 and
Proposition 5.3}. That work discusses the countable union,
the semiregularity route and products of curves. We compute
the obstruction rank for independent deformations of the
seven K3 factors.

At a marked fibre write $I=H^2(S,\Q)^+$, of dimension fifteen.
Let $\mathrm{SO}(W)$ act diagonally on the seven copies of $W$
and trivially on the remaining cohomology. Call a class
\emph{invariant} in this subsection if this action fixes it.
An invariant rational class of middle degree stays Hodge along
the diagonal family, since the Hodge circle there acts through
this group. At Picard number fifteen every rational Hodge class
is invariant by the Hodge group computation. At a jump this is
an extra hypothesis on the entire class.

\begin{theorem}\label{normal8}
Let $Z\subset X=S^7$ be a smooth closed seven-dimensional
subvariety of a complex fibre. Suppose $[Z]$ is invariant and
$a(Z)\ne0$. Then
\[
                         h^1(Z,N_{Z/X})\ge135.
\]
If equality holds for one such $Z$, the generic determinant
is algebraic, hence all conclusions of
Theorem~\ref{boundtest} hold. The assertion uses the normal
bundle of an actual representative.
\end{theorem}
\begin{proof}
Consider all seven independent first-order deformations of
the K3 surface, including the unpolarized directions. These
give the full $140$-dimensional space $H^1(X,T_X)$ by
K\"unneth. Use a generator $\sigma$ of $H^{2,0}(S)$.
The infinitesimal period operator on each $H^2$ sends $\sigma$
to an arbitrary $v_i\in H^{1,1}$, sends $u\in H^{1,1}$ to
$-(v_i,u)\bar\sigma/(\sigma,\bar\sigma)$ and kills $\bar\sigma$.
This follows by contraction with the symplectic form and
differentiation of the pairing. Write
$v_i=w_i+b_i$ in $W^{1,1}\oplus I_\CC$.

We compute the rank of
\[
 H^1(X,T_X)\longrightarrow H^8(X,\Omega_X^6),\qquad
                    \xi\longmapsto \xi\mathbin{\lrcorner}[Z].
\]
Only the component of degree two in every factor contributes
to the component of that same multidegree. Its part in
$W^{\otimes7}$ is a nonzero multiple of the alternating tensor
$\Omega$, and there are no terms with exactly five $W$ slots,
by the orthogonal invariant theorem. If the derivative is zero,
look first at the component with $I$ in position $i$ and six
$W$ slots, alternating those six. Contributions from the
six-slot invariant terms under the $w_j$ vanish. Indeed each
such term before differentiation is a product of three
pairings, and differentiation in a single position leaves an
unchanged symmetric pair. The $b_j$ change the number of $W$
slots by one, so only the seven-slot term can contribute.
It gives a nonzero multiple of $b_i$ tensored with the
contraction of $\Omega$ by the functional extracting the
$\sigma$ coordinate. That contraction is nonzero. Therefore
$b_i=0$ for every $i$.

Write $A_i$ for the resulting traceless operator of type
$(-1,1)$ on $W$. In the all-$W$ component the equation is
$\sum_i A_i^{(i)}\Omega=0$. Apply a transposition and subtract
the resulting equation with the sign of $\Omega$ removed.
For $D=A_i-A_j$ this gives
$(D^{(i)}-D^{(j)})\Omega=0$. Evaluating with the same covector
$\lambda$ in positions $i,j$ gives twice the determinant with
$D^*\lambda,\lambda$ there. The other five covectors are free,
so $D^*\lambda$ is proportional to $\lambda$ for every
$\lambda$. Thus $D$ is scalar and traceless, hence zero.
All $w_i$ agree. Conversely these five common directions
annihilate the entire class by diagonal invariance. The rank
is exactly $140-5=135$.

The displayed map factors through $H^1(Z,N_{Z/X})$, first
by restriction and passage to the normal bundle, then by
Bloch's semiregularity map. This proves the lower bound.
At equality the second map is injective. The class remains
of type $(7,7)$ in the diagonal family, so Bloch's theorem
\textup{(Theorem 7.1)} permits deformation of the subvariety
over that family. Equivalently one can apply the formal
lifting statement to the local base at the given point. A
fixed Hilbert polynomial suffices. The corresponding relative
Hilbert scheme is projective, and the nonzero test is constant
on the connected family of cycles. Its image contains a
neighbourhood, or contains the generic point by the formal
lifting and faithful flatness of completion. Theorem~\ref{boundtest}
now applies.
\end{proof}

The same infinitesimal calculation with a nondegenerate
K3-type complement of odd rank $r\ge5$ and $r$ independent
factors gives $20r-(r-2)$ in place of $135$. The all-slot
invariant is again alternating, there is no invariant in
$r-2$ slots, and every pairing diagram in $r-1$ slots has
at least two pairs. Thus precisely the $r-2$ common allowed
directions survive. In even rank the all-slot invariants can
also contain pairings. The argument in that case would need
an extra hypothesis on the all-slot component.
\subsection{When can the whole Chow projector be the line?}

The retract in Corollary~\ref{relative} requires only the
generic algebraicity assertion. We show why eliminating the
complement is a stronger problem. We use the determinant
formalism of
\href{https://arxiv.org/abs/math/0606424}{B.~Kahn,
\emph{Motivic zeta functions of motives}}. For the K3
formulation in the finite-dimensional case compare
\href{https://rstation.ai/problems/hodge_conjecture/papers/109}
{rStation 109, Theorems 1, 2 and 4}.

\begin{lemma}\label{invertible8}
In a rigid idempotent complete rational symmetric tensor
category with $\End(\mathbf1)=\Q$, let $M$ have categorical
dimension $r$, a positive integer. If $\bigwedge^r M$ is
invertible, then $\bigwedge^{r+1}M=0$.
\end{lemma}
\begin{proof}
Write $A_j$ for normalized antisymmetrization on $M^{\otimes j}$.
The partial trace in the last slot is
\[
       \tr_j A_j=\frac{r-j+1}{j}A_{j-1}.
\]
Indeed, split the alternating sum into cosets of
$\mathfrak S_{j-1}$. Closing the last strand of the identity
coset gives $r$, and closing a transposition connecting it to
one of the other $j-1$ strands gives the identity with negative
sign. Thus $L'=\bigwedge^r M$ has dimension one and tracing
out $r-1$ slots of $A_r$ gives $\operatorname{id}_M/r$.

Compress a transposition $(i,r+1)$ to $L'\otimes M$ by
$A_r\otimes1$ on both sides. The partial trace over $L'$ of
this endomorphism is $\operatorname{id}_M/r$. In fact computing
the trace in $M^{\otimes r}$ lets us move one projector around
the trace and use $A_r^2=A_r$. Closing the swapped strand leaves
the $i$th position open and traces out the other $r-1$ positions
of $A_r$. Invertibility of $L'$ implies that every endomorphism
of $L'\otimes M$ is $1_{L'}\otimes f$. Its trace in $L'$ is
$f$ since $\dim L'=1$. Each compressed transposition is
therefore $1/r$ times the identity. Now on this summand $A_{r+1}$
is
\[
 \frac{1}{r+1}\left(\operatorname{id}-
         \sum_{i=1}^r (i,r+1)_{\rm compressed}\right).
\] It is
zero, and it vanishes on the complementary summand by
antisymmetry.
\end{proof}

\begin{corollary}\label{iffKim8}
The entire relative summand $(X,e)$ is isomorphic in Chow motives
to the signed seventh Lefschetz power of Corollary~\ref{relative}
if and only if the generic volume is algebraic and the geometric
generic surface has finite-dimensional motive in Kimura's sense.
In particular once the volume exists, equality $e=q$ for the
constructed retract is equivalent to that finite-dimensionality.
\end{corollary}
\begin{proof}
Sufficiency was proved after Lemma~\ref{vertical}. For necessity
pass to the geometric generic point. With $M$ the negative
summand of $h(S)$, the indicated Chow motive is $\bigwedge^7M$.
Its identification with $\Lef^{\otimes7}$ supplies an algebraic
generator and makes it invertible. The dimension of $M$ is seven
by the trace in cohomology. Lemma~\ref{invertible8} gives
$\bigwedge^8 M=0$, so $M$ is even in Kimura's sense.
The invariant summand is $h(R)$, since the graph and transpose
of the finite double quotient compose to twice the identity
on $R$ and the sum of the two graphs on $S$. The rational
surface $R$ is a blowup of a product of lines at points, so
its motive here is a sum of Lefschetz powers. This proves
finite-dimensionality of $h(S)$. The equivalence for the
specific projector follows by applying the sufficiency
argument to that projector.
\end{proof}

For five rows the ordinary transcendental Chow motives of the
tree models themselves agree by the surface refinement in
\cite{Ruled}. A change of tree therefore transports the volume
question. It cannot, by itself, make an unidentified determinant
class algebraic. On a complex jumping fibre the extra divisor
directions have algebraic projectors by the inverse intersection
matrix. Wedging a transcendental volume with a basis of these
directions, or contracting with a dual basis, gives the two
implications between the corresponding volume questions.
The boundedness, integral and deformation tests alone do not
supply a characteristic-zero generic cycle independently of
the inputs in Sections~9 and~\ref{curveinput}.

\section{Specialize the weight-one factors before taking the determinant}
\label{secondroute}

There is a second way to reach the degree test. We use the same
geometric source (C) of Section~\ref{curveinput}. We never assume
that a volume on an eighth power is algebraic. Instead we retain
a correspondence to two abelian varieties and show that its
essential factors have good reduction at the prescribed smooth
K3 surface. The contraction on the special fibre only uses seven
positions. The order of these operations is useful when the
endomorphism field jumps. The idea of recovering tensors through
Clifford multiplication and the quadratic locus itself come from
\cite{OAI}. We give the specialization and trace argument in
detail to identify the common input of the two proofs.

\begin{theorem}\label{directseven}
Assume (C), for which Section~\ref{curveeight} gives the
geometric argument. Let $S$ be a complex projective K3 surface
and write $T=T_S$. Suppose $\dim T\le7$ and that $T$ embeds
isometrically into $M_8$. Then the rational Hodge conjecture
holds in all degrees of every self-power of $S$, including when
$\End_{\rm Hdg}(T)$ is a nontrivial totally real field.
For the family \eqref{grid}, the geometric generic determinant
exists and the minimum degrees in Theorem~\ref{arithdegree}
are bounded by a single integer. The proof does not compute
that integer.
\end{theorem}

\subsection{Remove unused Jacobian factors}
At a period supplied by (C) write $M$ for the transcendental
space. Compose the curve correspondence with the two
degree-one curve projectors and then with inverse Abel--Jacobi
pullbacks on $H^1$. These inverses are algebraic on the
indicated degree. Indeed Abel--Jacobi pullback identifies the
two $H^1$'s. A Hodge map from $H^1(C)$ to $H^1(J)$ is represented
by a divisor on $C\times J$ by Poincar\'e duality on the
curve and the divisor theorem. We obtain a rational
codimension-two cycle inducing an injection
\[
       M\longrightarrow H_1\otimes H_2,\qquad H_i=H^1(A_i,\Q)
\]
for two abelian varieties. Here and below only the indicated
K\"unneth component is meant. Projection on $H^1$ is algebraic
by polynomial interpolation in multiplication by two. The
injectivity follows by simplicity.

In each factor take the span of the contractions of this image
against all functionals on the other. These two rational Hodge
substructures are the minimal supports of the tensor map.
They are polarized subspaces. Replace each abelian variety by
the corresponding factor up to isogeny, using the equivalence
between polarizable rational structures of type
$(1,0)+(0,1)$ and abelian varieties up to isogeny.
The maps on $H^1$ are induced by rational homomorphisms, hence
algebraic. We can even choose principal polarizations, by taking
a symplectic rational basis for the polarization and using the
lattice it spans, commensurable with the old one. Give each
factor full level at least three. The resulting cycle still
has codimension two by pullback, and both supports are full.

Use the first polarization to write the tensor as
\[
        F:M(1)\longrightarrow\operatorname{Hom}(H_1,H_2).
\]
Put $q(x)=(x,x)$ for the underlying rational quadratic form.
The arguments on highest weights and multiplicities in
Lemma~\ref{spintrace}, before taking any trace, apply to
$H_1\oplus H_2$. Indeed they use only weight one and the
full special orthogonal Hodge group of $M$. In particular,
there are no trivial constituents of the distinguished
$\mathfrak{so}_8$ ideal on the two supports. Such a constituent
could only be paired by $F$ with a standard constituent on the
other side, which the weight bound excludes.
Over $\CC$ the matrices of $F(x)$ thus have the two possible
blocks
\[
          c(x):S^\pm\longrightarrow S^\mp
          \quad\text{tensored with fixed matrices }B_\pm .
\]
We normalize $c(x)^2=q(x)$ in the full Clifford module and
absorb the scalar choices in $B_\pm$. Each nonempty
multiplicity matrix is invertible. A kernel would give a
common kernel of all $F(x)$, contradicting full support on
the first side by the polarization. A proper image would
contradict full support on the second. Hence $F(y)$ is an
isomorphism for every $q(y)\ne0$, and on each block
\begin{equation}\label{ratio8}
         F(y)^{-1}F(x)=c(y)c(x)/q(y)
                  \quad\text{tensored with the identity}.
\end{equation}
An important consequence is that any pair of rational
polarization isometries $g_i$ satisfying
$g_2 F(x)=F(x)g_1$ for every $x$ commutes with the Hodge
circles on the respective factors. Indeed $g_1$ commutes with
all the ratios in \eqref{ratio8}, hence with the spin Lie
algebra, generated by the commutators of two Clifford vectors.
For $g_2$ use $F(x)F(y)^{-1}$. The circle differential on
these supports comes entirely from that Lie algebra as shown
in Lemma~\ref{spintrace}. In particular the group of such
pairs preserving fixed integral lattices is finite. It
preserves the positive definite real Hodge metrics, so its
matrices in integral bases are bounded.

\subsection{A parameter space reaching the given surface}
Choose a rational rank-fourteen space of divisor classes
$L_0$ on $S$ containing an ample class, with
$M'=L_0^\perp\simeq M_8$ and $T\subset M'$. The elementary
choice by orthogonal approximation in the first paragraph of
the proof of Corollary~\ref{arbitrary} uses no cycle conclusion.
In that argument the projection of the original ample class
lies inside the ample cone, not merely in its closure, once
the approximation is sufficiently close. In particular an
integral divisor of square $-2$ cannot lie in $M'$. Otherwise
Riemann--Roch on the K3 surface makes one of its signs effective,
contradicting orthogonality to this ample class.
For \eqref{grid} use the specific $L_0$ of
Theorem~\ref{weakinput}. Let $P$ be the small marked
six-dimensional polarized period ball preserving $L_0$ as
there. The following use of Hilbert spaces involves only a
correspondence in codimension two.

Embed this ball of surfaces by a fixed sufficiently positive
line bundle with class in $L_0$. Choose fourteen linearly
independent sufficiently positive integral classes in $L_0$
by adding large multiples of an ample class to a basis as
needed. After shrinking, represent them by relative divisors.
Indeed the classes remain of type $(1,1)$, and high positivity
gives vanishing of higher cohomology and local freeness of
sections, so sections at the centre extend. This gives a
holomorphic map $P\to R$ into an algebraic parameter space
of embedded smooth K3 surfaces equipped with fourteen
divisors. We can use the relative flag Hilbert schemes on the
open of smooth surfaces with trivial canonical bundle and
irregularity zero. For instance triviality here follows on
the corresponding smooth connected Hilbert locus from
deformation invariance of the integral first Chern class of
the canonical bundle and vanishing of irregularity. Restrict
to the locus of the prescribed Gram matrix. Then $M'$ is a
rational local subsystem on $R$.

Over $R$ parameterize the two principally polarized abelian
varieties with level and the rational cycles on their product
with the surface. Use the fine Siegel moduli spaces, their
universal families and finite products of relative Hilbert
schemes with fixed rational coefficients. We use the standard
fine level moduli theorem and analytic uniformization by
Siegel space, as in Mumford, Fogarty and Kirwan,
\emph{Geometric Invariant Theory}, third edition, Chapter 7,
and Birkenhake and Lange, \emph{Complex Abelian Varieties},
second edition, Chapter 8. There are countably many such
finite type spaces, allowing all dimensions and Hilbert
polynomials. On each connected smooth algebraic stratum the
component $F$ from $M'(1)$ is flat. This follows from flatness
of the universal subschemes and parallel transport of their
classes, followed by the local system projections.

Keep only irreducible smooth strata having at least one
point with full orthogonal Hodge group on $M'$ and a
full-support injection of the preceding kind. Here full
orthogonal Hodge group means $\mathrm{SO}(M')$. No
constructibility of this extra condition is needed. We select
whole strata by existence of a point. The closure in $R$ of
the image of one of the retained strata contains the image
of $P$. Otherwise their inverse images in $P$ would be
countably many proper closed analytic subsets. As in
Theorem~\ref{weakinput}, a rational isometry carries a source
subball into $P$ by density of rational reflections. Apply
(C) avoiding those subsets and all extra divisor hyperplanes.
Buskin's theorem transports the codimension-two correspondence
in the surface position, preserving the full supports, a
contradiction.

Fix this stratum, and a seed point on it as above. Its
closure in a projective compactification over $R$ has a
point over the centre of $P$. One may compactify by the
closure of its graph in a projective space times $R$.
There is a smooth pointed algebraic curve mapping to this
closure, with the marked point over the centre and a dense
open mapping to the stratum. For example take a curve through
the chosen point meeting the open by successive general
hyperplane cuts through the point, and normalize. At each
cut the dimension of the closed complement through that point
drops, so a curve branch not contained in the complement
exists. If the point already belongs to the stratum a constant
family suffices. Thus the K3 family extends smoothly over
the marked point, even though the two abelian factors might
a priori degenerate.

\subsection{Good reduction on the supports}
A small loop about the marked point acts trivially on $M'$
because the marked divisor system and smooth K3 family extend.
Transport this loop's action to the seed along any path in the
connected stratum. By flatness it preserves both lattices,
both polarizations and $F$ with the identity on $M'$. The
finiteness following \eqref{ratio8} therefore applies at the
seed. It is crucial here that the support reduction was done
before choosing the stratum. Unused factors could have
infinite local monodromy. More explicitly, if $P_i$ denotes
transport from the seed to a nearby punctured fibre and
$M_i$ is local monodromy there, the operators entering the
centralizer calculation at the seed are $P_i^{-1}M_i P_i$.
The transported loop acts as the identity on the entire
marked perpendicular. Transport respects the flat tensor and
the polarizations. We do not transport the Hodge metric as a
flat tensor. Only after conjugation do we use the Hodge
circle at the seed to obtain a positive definite metric.
For comparison an extra elliptic summand degenerating
multiplicatively, on which the correspondence vanishes,
would preserve all the active data while contributing
infinite unipotent monodromy.

After a finite cover of the pointed curve both local
monodromies are trivial. Locally this just takes a root of a
uniformizer and can be made algebraic by normalization in the
corresponding function field extension. The period maps lift
on the punctured disc to Siegel space. In its bounded symmetric
matrix realization they extend across the puncture by boundedness
of every entry. The limit still has operator norm strictly less
than one. Otherwise a scalar matrix coefficient between two
fixed unit vectors attains modulus one at the centre and the
maximum principle contradicts the strict inequality elsewhere.
The maps to fine moduli thus extend across the puncture.
They extend algebraically as well, since their rational maps
to a projective compactification extend on a smooth curve and
the analytic limits belong to the open moduli space. Pulling
back the universal families proves good reduction.

Take closures of the cycle components over the local ring of
the marked point. They are flat there by torsion freeness and
their fibre classes specialize under smooth proper base
change. Thus we have an algebraic tensor $F$ on the given
surface and the two limiting abelian varieties. All identities
in \eqref{ratio8} persist by parallel transport from the seed.
In particular the invertibility assertion holds for every
nonisotropic vector. This uses a single identification of
the entire tensor along a path, so there is no issue of
choosing a uniform open for an infinite set of vectors.

\subsection{The seven-slot trace and its lower exterior degrees}
Choose $a\in M'\cap\operatorname{NS}(S)_\Q$ with $q(a)<0$
and put $W'=M'\cap a^\perp$. This is possible by $\dim T\le7$.
For the five rows use the distinguished $a$ above, giving
$W'=W$. The operators
\[
       D(x)=F(a)^{-1}F(x),\qquad x\in W'(1),
       \qquad D(x)^2=-q(x)/q(a)
\]
are algebraic tensors on $H_1$ in the following precise
sense. Restrict the two abelian varieties to smooth ample
complete-intersection curves, using the whole variety in
dimension one. Restriction of $H^1$ is injective by weak
Lefschetz. The inverse on the image extends to a Hodge map
on curve cohomology by polarizability. All maps between
the resulting curve summands, including the Hodge isomorphism
$F(a)^{-1}$, are realized by divisors by the divisor theorem.
In these coordinates the conversion of one tensor leg to a
dual uses the curve pairing and a Hodge isomorphism between
polarizations, again algebraic. Projectors to $W'$ are
algebraic by removing the point and divisor summands.
Consequently products and traces of the $D$'s are represented
by compositions and contractions of algebraic correspondences.
The square identity follows from \eqref{ratio8} and
orthogonality to $a$.

Write $D_j$ for antisymmetrized multiplication on
$\bigwedge^j W'(1)$, with factor $1/j!$ and the twist on each
slot. Put $b(x,y)=-(x,y)/q(a)$ for the rescaled pairing. Then
\[
 \tr\big(D_j(u)D_j(v)\big)
   =(-1)^{j(j-1)/2}\dim(H_1)\,(\textstyle\bigwedge^j b)(u,v).
\]
To see this, take a $b$-orthogonal basis and two increasing
index subsets of size $j$. For equal subsets anticommutation
gives the displayed scalar. For unequal subsets the product
is a multiple of a nonempty even word in distinct generators.
Conjugating by one of its letters negates it, so its trace
vanishes. This argument does not take a trace on two opposite
halves of an eight-dimensional volume.

If $u$ is any rational Hodge tensor in this exterior power,
$D_j(u)$ is a Hodge endomorphism of the weight-one factor
and hence algebraic on the curve summand. Contract it against
the algebraic tensor $D_j$ in the remaining $j$ slots. The
formula and Poincar\'e duality recover $u$ up to a nonzero
rational scalar. In particular the determinant of $W'$ is
algebraic in seven slots directly. The reasoning never presumed
the algebraicity of $u$ to construct the endomorphism.
Any sign from cohomological permutations of two curve legs is
fixed by their order and affects the resulting class at most
by a global sign.

\subsection{Real multiplication and uniformity}
If $E=\End_{\rm Hdg}(T)$ is totally real, Zarhin's theorem
\cite{Zar} gives over $\CC$ a product of special orthogonal
groups on the mutually orthogonal spaces $T_\sigma$ for the
embeddings $\sigma:E\hookrightarrow\CC$. Write $m=\dim_E T$.
Each volume in $\bigwedge^m T_\sigma$ is invariant. It belongs
to the complex span of rational Hodge tensors in
$\bigwedge^m W'(1)$, because invariants under the rational
Hodge group commute with scalar extension, and the extra
divisors in $W'$ are trivial after twisting. Hence these
individual volumes are algebraic with complex coefficients
by the preceding calculation. Contract two copies of each
volume in $m-1$ positions using the cup form. In an orthogonal
basis this gives a nonzero multiple of the inverse form tensor
of that summand, by the cofactor formula. The orthogonal
invariant theorem now gives every invariant on every power
by products and permutations. Descent to rational coefficients
is linear algebra in the subspace spanned by cycle classes.
The CM case was proved in Section~\ref{jumps}. The other
cohomology of the surface consists of point and divisor
summands, so the self-power assertion follows.

Finally apply the seven-slot result to a single point of the
five-parameter base with coordinates algebraically independent
over $\overline\Q$. This realizes the geometric generic fibre
after extension of algebraically closed fields. A nonzero
projected component of a rational representative descends
with its degree to the algebraic closure of the function
field by spreading and specializing in the constant ambient
variety, as in Theorem~\ref{conditional}. Its projected
self-intersection remains nonzero. This produces the witness
of Theorem~\ref{boundtest}\textup{(1)}. Theorem~\ref{arithdegree}
propagates that one degree to every geometric fibre. Conversely
the degree criterion alone supplies neither the initial
correspondence nor a degree estimate from point counts.
Thus the two proofs differ after (C) and must not be counted
as independent verifications of that geometric input.

\subsection{An additional check in even rank}
\begin{corollary}\label{innerQH}
The same input (C) implies the ordinary statement (QH) in full.
\end{corollary}
\begin{proof}
Only rank eight remains. Here $\rho=14$ and an isometric
embedding of $T$ into $M_8$ is an isometry onto $M_8$.
Take $L_0=\operatorname{NS}(S)_\Q$ and $M'=T$.
In particular $L_0$ already contains the class of any
projective embedding of $S$, and $M'$ contains no nonzero
rational divisor class. The ample class remains ample in
the chosen small ball. All steps down to good reduction
apply without any choice of $a$. The only issue is how to
normalize Clifford multiplication without a distinguished
divisor.

Use the adjoint $F(x)^\dagger$ for the two alternating
polarizations. At the seed, $F(x)^\dagger F(x)$ is a quadratic
polynomial in $x$ with values in $\End(H_1)$. Its polarization
is equivariant for the distinguished orthogonal Lie algebra.
The trace-free part of $\operatorname{Sym}^2 M_{\CC}$ is
irreducible of highest weight $(2,0,0,0)$, whereas every weight
of $\End(H_{1,\CC})$ has first coordinate at most one, being
a difference of spin weights. Hence
\[
 F(x)^\dagger F(x)=q(x)D_0,\qquad
 D_0=\tfrac18\sum_{i,k} q^{ik} F(v_i)^\dagger F(v_k),
\]
where $(q^{ik})$ is the inverse Gram matrix in a basis $(v_i)$.
These tensor identities persist after specialization, just
as \eqref{ratio8} did. The operator $D_0$ is invertible by
evaluation at a nonisotropic vector and is a Hodge endomorphism
by the contraction formula. On curve summands $D_0^{-1}$ is
therefore algebraic. Set
\[
 \mathcal D(x)=
 \begin{pmatrix}
     0 & D_0^{-1} F(x)^\dagger\\
     F(x)&0
 \end{pmatrix}\quad\text{on } H_1\oplus H_2 .
\]
For $q(x)\ne0$ the upper block equals $q(x)F(x)^{-1}$.
Consequently $\mathcal D(x)^2=q(x)$ for every $x$ by polynomial
continuation. Its algebraic realization uses the curve
pairings and the same divisor theorem as before.

The trace identity with $\mathcal D_j(u)\mathcal D_j(v)$
is unchanged with pairing $q$ and dimension $\dim(H_1\oplus H_2)$.
Even the word using all eight different letters, which occurs
for disjoint subsets of size four, has trace zero by conjugation
by one letter on the full sum of the two spaces. When testing
two equal top words their product instead has nonzero scalar
trace. Thus no projection to a particular half-spin representation
is required in this two-word calculation. Recover all exterior
Hodge tensors and apply the preceding real or CM endomorphism
argument. This establishes only the ordinary rational cycle
statement here.
\end{proof}

\subsection{From existence to a finite certificate for a proposed cycle}
\label{eulercheck}
There is a test at the generic point that does not require a
period calculation, counting over finite fields, or a proper
intersection of a proposal with its translates. It also clarifies
the difference between an upper bound by existence and a bound
whose value has been computed.

\begin{proposition}\label{eulertest}
On the sevenfold power $X$ of the geometric generic five-row K3
surface, take a closed integral subvariety $Z$ of dimension
seven. Let $G=(\zz/2)^7\rtimes\mathfrak S_7$ act by sheet
involutions and permutations, with character
$\varepsilon(g)=(-1)^{\#\mathrm{flips}}\operatorname{sgn}(\sigma)$.
The integer
\[
 J(Z)=\sum_{g\in G}\varepsilon(g)\sum_{i=0}^{14}(-1)^i
         \chi\big(X,\operatorname{Tor}^{\mathcal O_X}_i
                 (\mathcal O_Z,\mathcal O_{gZ})\big)
\]
is the negative of a square, namely
$J(Z)=-a(Z)^2$. Here $a(Z)$ is taken in any complex marking
as in Proposition~\ref{exactlattice8}. In particular $J(Z)<0$
certifies a uniform bound $\deg Z$ as in Theorem~\ref{arithdegree}.
If the two-curve construction is used, enumeration over finite
extensions of the generic field with this stopping test terminates.
\end{proposition}
\begin{proof}
Embed the finitely generated field of definition in $\CC$.
Euler characteristics of the coherent sheaves and the
intersection number commute with this base change.
The smooth projective variety $X$ has dimension fourteen,
so higher sheaf Tor vanishes. The inner alternating sum is the
Euler characteristic of the derived tensor product. By
Riemann--Roch \cite[Chapter 15]{Ful} it is the degree of
\[
 \operatorname{ch}(\mathcal O_Z)
 \operatorname{ch}(\mathcal O_{gZ})\operatorname{td}(T_X).
\]
Both Chern characters start in codimension seven with the
respective fundamental cycles. Only the constant term of the
Todd class contributes. Hence the sum in $g$ is precisely
$\deg(Z\cdot E_*Z)$ of Proposition~\ref{exactlattice8}.
The signs and the absence of division by the group order
are essential. A successful component specializes with the
same degree and intersection test by Theorem~\ref{arithdegree}.

For clarity, there is an enumeration without an oracle for
Hodge loci. Use a projective model over the rational function
field of the five parameters. Enumerate finite extensions by
irreducible polynomials in one variable and homogeneous ideal
generators over those extensions, in increasing total description
length. Characteristic zero permits a primitive element.
One may retain equidimensional subschemes of dimension seven
even without testing geometric irreducibility. The calculation
just given uses their top cycles with multiplicities and a
successful top cycle has a successful component of no larger
degree. Saturation, dimension and degree are computed from
homogeneous presentations. For the inner sums take successive
surjections from sums of negative line bundle powers onto
the sheaf and its kernels by homogeneous generators.
After fourteen steps the last kernel is locally free on the
smooth ambient variety by finite local projective dimension.
Tensor this resolution with $\mathcal O_{gZ}$ and take the
alternating sum of Euler characteristics of its terms, computed
by evaluating their Hilbert polynomials at zero. This avoids
even having to recognize the sheaf Tor groups individually.
All operations at a fixed proposal are finite. A successful
proposal exists by Theorems~\ref{Cproof}, \ref{weakinput}
and \ref{boundtest}. A single generic component is defined
over a finite extension, so appears in the enumeration.
\end{proof}
The test has $2^7\,7!=645120$ signed terms before any symmetries
of $Z$ are used. No successful generic tuple of equations has
been computed by this procedure. It is a verification method,
not a numerical estimate of the least degree.

\subsection{The least possible degree and obstructions from every projection}
\label{least9}
We strengthen the search in Proposition~\ref{eulertest} in
two ways. One can reject a degree altogether by a finite
calculation. Also the generic witness must carry many Hodge
classes on the resolutions of its projection images. Both
facts concern a component over the geometric generic field,
not a rationally defined sum with a sign character.

\begin{theorem}\label{decide9}
For the restriction of the specified relatively very ample
embedding in Theorem~\ref{arithdegree} to the generic field, it is decidable for each $N$ whether the
geometric generic value $\delta_\eta$ is at most $N$. This
decision does not assume (C). With the existence conclusion
of Theorem~\ref{weakinput} it gives a terminating algorithm
for the \emph{smallest} uniform degree in
Theorem~\ref{arithdegree}, together with equations over a finite
extension for a successful component. No running time bound
of practical size is asserted.
\end{theorem}
\begin{proof}
Use the algebraic closure of the computable rational function
field of the five parameters in characteristic zero, working
at each finite step with polynomials and algebraic extensions.
Parametrize tuples of $h$ forms of degree $N$ in the projective
ambient space, where $h$ is the dimension of the space of such
forms. Intersect their zero scheme with $X$. Allow zero
entries. Every integral candidate of degree $\le N$ is the
support of such an intersection by the projection argument
of Theorem~\ref{arithdegree}, taking a basis of the vanishing
forms and padding with zeroes. In raising the degree one
takes all needed multiples, so no new base points occur.

Keep dimension seven and require the \emph{reduced top
support} to have degree $\le N$. One may impose this last
condition without computing radicals in families. For general
codimension-seven linear subspaces the intersection with the
support has exactly that many distinct points, by general
linear section in characteristic zero. Lower components and
the singular locus of the reduced top support are avoided.
The existence of $N+1$ distinct points in a section is a
constructible condition on tuples and linear subspaces by
elimination over algebraically closed fields. For each tuple
it is dense in the Grassmannian exactly when the degree
exceeds $N$. On an affine chart test density using a
quantifier-free disjunction of polynomial equations and
inequations. A clause is dense precisely when all its equations
are identically zero and none of its inequations is identically
zero as a polynomial in the chart coordinates. This gives a
finite test in the tuple coefficients. Dimension seven can
likewise be imposed by testing general sections of codimension
seven and eight for nonemptiness and emptiness.

Next compute $J$ on the scheme, \emph{with} its multiplicities.
Here is why this amounts to a finite stratification. On an
irreducible coefficient space perform the homogeneous module
computations of Proposition~\ref{eulertest} at its generic
point. Retain the finite Gr\"obner bases, leading terms,
reductions and syzygy computations for the initial presentation,
the successive kernels and the tensors with every translate.
Use the graphs of the automorphisms and elimination if a
translate is not given linearly. One can work in the ambient
polynomial ring with relations. Local freeness is required
on the smooth projective variety, never at a cone vertex.
Clear the finitely many denominators and keep all necessary
leading coefficients nonzero. On this open the divisions and
zero remainders persist. In particular the syzygies still
generate, by the leading term construction of syzygies. Thus
the Hilbert polynomials used for all Euler characteristics
are constant there. Repeat on the finitely many irreducible
components of the remaining closed set. Dimension strictly
drops, proving termination. Equivalently these are applications
of elimination and the syzygy algorithm in D.~Eisenbud,
\emph{Commutative Algebra with a View Toward Algebraic Geometry},
Springer, 1995, Chapter 15.

Test nonemptiness of the resulting constructible strata with
$J<0$, a sign test on the computed integers. The top Chern
character calculation in Proposition~\ref{eulertest} is
unchanged by lower components or embedded points. For an
integral successful support its possible generic multiplicity
only multiplies $J$ by a positive square. Conversely a successful
scheme has a successful reduced top component by linearity,
of degree at most the degree of its reduced top support. This
proves the decision assertion. Find a point of a nonempty
stratum over a finite extension by elimination or enumeration,
then separate the top components by primary decomposition.

When existence is known run the decision for increasing $N$.
The first positive answer gives the geometric generic minimum.
By closedness in Theorem~\ref{arithdegree} its bound holds
on the entire integral base, since it contains the generic
point. Conversely any uniform bound applies at that point.
\end{proof}

\begin{theorem}\label{projection9}
Let $Z$ be an integral successful seven-dimensional subvariety
of the geometric generic $S^7$. For every set $I$ of $k$ factors,
$1\le k\le6$, let $Y$ be the image of its projection to $S^I$.
For any smooth projective resolution $\widetilde Y\to Y$ one has
\[
 \bigwedge^k W\ \hookrightarrow\ H^{2k}(\widetilde Y,\Q),
 \qquad
 h^{k+1,k-1}(\widetilde Y)\ge \binom{5}{k-1},\qquad
 \dim Y\ge k+1
\]
after choosing a very general complex realization. If $Y$
is proper in $S^I$, the map
$H^{2\dim Y-2k}(S^I)\to H^{2\dim Y-2k}(\widetilde Y)$
cannot be surjective. In particular a proper image cannot be
a smooth complete intersection of ample divisors. With the
polarization of Proposition~\ref{exactlattice8} we have
\[
                  7!\mid a(Z),\qquad
                  \deg Z\ \ge\ 7!(1+21s).
\]
\end{theorem}
\begin{proof}
Choose algebraically independent complex parameters with no
extra divisor and scalar transcendental endomorphisms. This
is possible by the open period map, countable avoidance of
proper analytic subsets and the eigenline argument of
Theorem~\ref{indexbound} (or \cite[Section 5]{Seventeen}).
Extend the resulting embedding of the parameter field to
its algebraic closure. The Hodge group on $W$ is then
$\mathrm{SO}(W)$. The projection of the class of $Z$ to
$W^{\otimes7}$ is a nonzero multiple of the alternating
tensor. Indeed no pairing alone has odd length and the
test assures nonvanishing. Applying $(1-\iota^*)^{\otimes7}$
instead gives an integral multiple of the primitive alternating
tensor, so the raw wedge is divisible by $7!$.

For $\alpha\in\bigwedge^k W$ use the signed inclusion into
$H^{2k}(S^I)$ and pair on $Z$ with the corresponding classes
of $\bigwedge^{7-k}W$ on the complementary factors. The
result is a nonzero scalar times the perfect determinant
pairing. A smooth resolution of the graph of the rational
lift $Z\dashrightarrow\widetilde Y$ computes the same
integral by the projection formula. Thus a class vanishing
on $\widetilde Y$ must be zero. The wedge of the holomorphic
two-form and $k-1$ of the five $(1,1)$ vectors supplies the
asserted Hodge number, forcing the dimension bound.

Write $d=\dim Y<2k$. If the indicated map were surjective,
Poincar\'e duality on $\widetilde Y$ would pair some such
nonzero restriction nontrivially with an ambient class $\beta$.
The integral is that of $\alpha\beta[Y]$ on $S^I$. Expand
$[Y]$ into K\"unneth summands and the divisor and $W$ parts.
Its $W$ positions are paired by the orthogonal invariant
theorem, since there are fewer than seven positions. In a
nonzero integral each such position must meet the $W$ in
$\alpha$ and a degree-zero position in $\beta$. A pair
then contracts two alternating indices against a symmetric
form, giving zero. If there is no $W$ in the term, $\beta$
would have to supply a $W$ in all $k$ positions, impossible
in degree $2d-2k<2k$. This proves nonsurjectivity. Weak
Lefschetz applies to the smooth ample complete intersection
in that degree since $2d-2k<d$.

We use the multidegree criterion of F.~Castillo,
Y.~Cid-Ruiz, B.~Li, J.~Monta\~no and N.~Zhang,
\href{https://arxiv.org/abs/2005.07808}{\emph{When are multidegrees positive?}}.
Here is the argument in the present characteristic-zero case,
using the linear independent-transversal criterion of Rado. Let $A_i$ be the pulled-back very ample classes.
Use the exponent vector of seven ones or any permutation of
$(2,0,1,1,1,1,1)$. For both patterns the sum on every subset
is at most the dimension of the projection. At a common general
smooth point of $Z$ the cotangent subspaces supplied by the
individual factors have sums of these projection dimensions
by generic smoothness in characteristic zero. Thus one can
select independent covectors with the given multiplicities.
Indeed repeat each subspace according to its multiplicity.
Every sublist has sum of dimension at least its length.
If a proper nonempty sublist is tight, select for that sublist
by induction and pass to the quotient by its sum for the rest.
If none is tight, choose a nonzero vector in the first space
and pass to its quotient. All remaining inequalities persist.

Realize the covectors by hyperplanes through the image points.
The intersection is transverse at the chosen point. The
incidence projection to tuples of hyperplanes is therefore
dominant by the implicit function theorem, so the multidegree
is positive. For the pattern with an exponent two it is a
multiple of $s$ by pushforward to that copy of $S$ before
intersecting with its two hyperplanes. Expansion of
$(\sum A_i)^7$ gives at least $7!+42(7!/2)s$ as claimed.
\end{proof}

These tests leave a substantial gap between a finite algorithm
and an exhibited generic cycle. In particular taking a very
high degree complete intersection is ineffective for this
purpose, since its class is a product of divisors. The four
intersections in Corollary~\ref{c9test} concern the smaller
auxiliary correspondence, not a replacement formula for the
degree of $Z$.

\begin{theorem}[A numerical exclusion]\label{exclusion9}
In Theorem~\ref{projection9} one has
\[
  2^6\,7!\mid a(Z),\qquad
  \deg_A Z\ \ge\ 7!\,66s\min(s,9)^2
\]
for any very ample surface class $A$ of square $s$, with
degree on the power taken in the Segre embedding. In particular
for the symmetrized polarization $A=L\otimes\iota^*L$ of
Theorem~\ref{arithdegree}, with $L$ very ample,
\[
 \delta_\eta\ \ge\ 7!\,66\cdot2^5 s\min(s/4,9)^2
                  \ \ge\ 2\,724\,986\,880 .
\]
The last number is specific to this degree convention.
\end{theorem}
\begin{proof}
Write the all-$W$ component as $(c/2^7)i_7(\omega)$ with
$i_7$ the unnormalized signed inclusion and $a(Z)=7!c$.
The integral argument of Theorem~\ref{projection9} gives
$c\in\zz$. The form on $H$ divided by two is unimodular of
odd rank by Proposition~\ref{exactlattice8}. Its reduction
cannot be alternating. Choose an integral basis beginning
with $u$ of odd half-norm. In slots two through seven take
integral classes in the full K3 lattice restricting to the
corresponding dual basis covectors on $H$. These lifts exist
by primitivity and unimodularity of the full lattice. Pair
the original integral class with $u$ followed by those six
lifts. All terms with a divisor in the first position vanish.
Whenever a proper subset of the positions is in $W$ and
includes the first, invariant theory pairs $u$ with another
tested position, giving zero by the chosen duals. Thus the
integer obtained is $\pm c(u,u)/2^7$, proving the divisibility.
This is the norm test in \cite{Seventeen} applied to the
original class before the projected operations.

We give the degree estimate in detail. Set $f_0=1$, $f_1=3$
and $f_j=\min(3f_{j-1},s f_{j-2})$ for $j\ge2$. Fix an
algebraically closed field of definition of the surface
and polarization. We claim that for an integral subvariety
of dimension $j$ in $S^j$ over any algebraically closed
extension, its positive all-ones multidegree $D$ is at least
$f_j$, provided the generic point in each coordinate is
generic on $S$ over the original field. This allows a moving
curve over a function field. It excludes a coordinate lying
on any fixed curve over the original field.

This genericity persists on every geometric generic component
when projecting to some coordinates and retaining others
on the fibre. Indeed an irreducible component after the
algebraic field extension dominates the original integral
generic fibre, by contraction of minimal primes under flat
base change. Viewed over the previous field, its generic point
therefore maps to the original generic point. The same is
true after projection to the retained coordinates.

For a subset $I$ of the current factors write $r(I)$ for
its projection dimension over the current extension field.
Positivity gives $r(I)\ge |I|$, since otherwise general
hyperplanes in those factors have empty intersection with
the image. The sets of equality are closed under intersections
and unions by submodularity of transcendence degree. If a
singleton is an equality, the image is a curve of degree
at least three. Indeed an integral line or conic over an
algebraically closed field is a smooth rational curve, of
square $-2$ by adjunction. Its complete linear system consists
only of that curve, by negative intersection. Its line bundle
descends by discreteness of the Picard scheme of a K3 surface.
The curve would then be fixed over the original field.
Project first to the curve. By the projection formula $D$
is its degree times the remaining mixed degree on the generic
fibre. Over an algebraic closure at least one component
contributes positively and the rest nonnegatively by nefness.
Induction gives $D\ge3f_{j-1}$, including the starting case.

Otherwise take a minimal nonempty equality set, which exists
since the whole set is one. Choose distinct $i,l$ in it.
Every equality set containing one contains the other by
intersection and minimality. Thus the two modified exponent
vectors with $(2,0)$ or $(0,2)$ in those positions obey all
projection inequalities. Their degrees $D_{il},D_{li}$ are
positive by the multidegree criterion. Project to the first
doubled copy of $S$. Its projection dimension is two. The
projection formula gives $s$ times the remaining mixed degree
on the geometric generic fibre of dimension $j-2$. Forget
the unused factor. A component contributing positively projects
generically finitely to its image of dimension $j-2$, so
its contribution is at least $f_{j-2}$ by induction. Thus both
modified degrees are at least $s f_{j-2}$.

The mixed Hodge index inequality gives $D^2\ge D_{il}D_{li}$.
Indeed on a smooth resolution perturb the remaining $j-2$
nef classes by a small rational ample class. Cut by sufficiently
divisible multiples to obtain a smooth surface, apply the
surface Hodge index inequality to the two selected nef
classes, cancel the multiples and pass to the limit. This
proves the claimed recurrence bound.

For $Z$ itself every coordinate is dominant by
Theorem~\ref{projection9} and every proper nonempty subset
has strict inequality. Thus the second case works for every
pair, giving $D,D_{il}\ge s f_5$ with $f_5=3\min(s,9)^2$.
The terms retained in the preceding Segre expansion give
$7!(1+42/2)s f_5$. On the very general surface every divisor
is invariant, so the symmetrized class is numerically $2L$.
Degree in dimension seven scales by $2^7$. Finally $L^2\ge4$
by Riemann--Roch and vanishing, since a very ample complete
system must have at least four sections on a K3 surface.
Substitution gives the second estimate.
\end{proof}

\section{The projected square and finite-dimensionality}
\label{abelian9}

The weight-one factors in Section~\ref{secondroute} suggest a
shorter argument for a different conclusion. A cohomological
injection need not split in Chow motives. For a suitable family
we compute the relevant endomorphisms over its function field
\emph{before} making an extension to define the curves. This
allows us to prove a splitting without assuming nilpotence for
the surface. All Chow groups and motives below have rational
coefficients.

\begin{theorem}\label{kim9}
Let $X$ be a complex projective K3 surface.
\begin{enumerate}
\item If $T_X$ embeds isometrically over $\Q$ in
$M_6=U^2\perp\langle-2\rangle^2$, its Chow motive is
finite-dimensional. This uses Floccari~\cite{Flo} independently
of (C).
\item Using (C) of Section~\ref{curveinput}, treated in
Theorem~\ref{Cproof}, the same conclusion holds with $M_8$
in place of $M_6$. In particular it holds on all of \eqref{grid},
including Picard jumps. Combined with Theorem~\ref{weakinput}
this gives the relative Chow equality $e=q$ of
Corollary~\ref{iffKim8} on the ordered base in characteristic zero.
\end{enumerate}
\end{theorem}

We use the idea of a Franchetta calculation on a square and a trace
from a finite cover. For the broader context see Fu, Laterveer
and Vial, \emph{The generalized Franchetta conjecture for some
hyper-K\"ahler varieties, II},
\href{https://arxiv.org/abs/2002.05490}{arXiv:2002.05490}.
The combination of square calculations, trace, Kuga--Satake and
isogenies was also proposed for Heisenberg quartics by S.~Gu,
\emph{Incidence Correspondences and Chow Motives in the Symplectic
$(\zz/2\zz)^4$-K3 Locus},
\href{https://arxiv.org/abs/2611.27800}{arXiv:2611.27800}
(withdrawn in v2). We use no result of that preprint. The square
calculation here is specific to a different branch model. Only
the endomorphisms between two negative projectors are needed.

\subsection{Three models and their boundary}
Work over $k=\overline{\Q}$ with independent parameters. Set
\[
 f_0=x^2+Bx+C,\qquad g_0=y^2+Dy+E,\qquad
 w^2=f_0(x)g_0(y)h(x,y).
\]
The quadratic roots are \emph{unordered}. We use three choices of
$h$, with the subscript recording the rank of the negative part.
\begin{align*}
 h_8&=\text{a variable $(2,2)$ form with coefficient of $x^2y^2$ equal to one},\\
 h_7&=Q(x,t,y),\\
 h_6&=(xy+a_1x+b'_1y+c'_1)(xy+a_2x+b'_2y+c'_2).
\end{align*}
In the first and third rows take the nonempty open where all
components are smooth, crossings are transverse with no triple
points, and each line at infinity meets the branch in four
distinct simple points away from the crossings. These conditions
hold for general coefficients by base-point freeness of each
complete system and of its restrictions to the ruling lines.
For the middle row take the unordered version of the open in
\eqref{grid}. Let $A_r$ be the resulting open of affine parameter
space, $K_r=k(A_r)$, and $S_r\to A_r$ the resolved double cover.
There are four grid crossings and eight crossings of the grid
with $h_r$. The residual curve has respectively zero, one or two
nodes, the last two from the intersection product
$(1,1)\cdot(1,1)=2$. Thus there are $20-r$ nodes. As in
\eqref{grid}, blow them up and branch along the disjoint strict
transforms. Their sum is twice an anticanonical class on the
blown-up surface. This gives smooth projective K3 families with
quotient the corresponding blown-up ruled surface.

For the involution $\iota$ put $p=(\Delta-\Gamma_\iota)/2$
on the relative square. Its only cohomology is the negative part
$P_r$ of $H^2$. The calculation of Proposition~\ref{quadratic}
subtracts $U\perp\langle-2\rangle^{20-r}$ from the rational K3
lattice, giving
\[
 P_r\simeq U^2\perp\langle-2\rangle^{r-4}=:M_r
\]
up to rational isometry, using sums and differences in pairs
for $M_8$. The positive summand of the motive over an algebraic
closure is a sum of Lefschetz powers by the quotient and
blowup formulas.

\begin{lemma}\label{square9}
For $S=(S_r)_{K_r}$ one has
\[
 p\circ\CH^2(S\times_{K_r} S)\circ p=\Q p .
\]
This equality concerns classes over $K_r$ itself.
\end{lemma}
\begin{proof}
Let $V$ be the relative affine chart where $w\ne0$. On
$V\times_{A_r}V$ write $x_i,y_i,w_i$ for the two triples.
On $x_1\ne x_2$ solve
\[
 Bx_i+C=\frac{w_i^2}{g_0(y_i)h_r(x_i,y_i)}-x_i^2,\qquad i=1,2 .
\]
The remaining coordinates are free subject to open conditions.
This identifies the stratum in the \emph{total space} with an
open of affine space, whose positive codimension Chow groups
vanish by localization. On $x_1=x_2$ and $y_1\ne y_2$ solve
instead for $D,E$. Here again we have an open of affine space,
now in codimension one. When the two coordinate pairs coincide,
$w_2=\pm w_1$ gives exactly the two disjoint graphs in codimension
two. Applying localization first off this last locus and then
on the whole square shows that $\CH^2(V\times_{A_r}V)$ is
generated by these graphs.

Every cycle on the generic square extends by taking closures
over $A_r$. Restrict the preceding calculation to the generic
point and use localization again. Besides the two graphs one
need only consider cycles supported on $H\times S$ or $S\times H$
for a boundary curve $H$ on $S$. For this boundary calculation
alone we may pass to a finite splitting extension, since pullback
is injective by trace.

Each geometric boundary curve is stable under $\iota$.
This holds for the strict ramification curves, and for the
inverse image of each exceptional line because its double cover
branches at the two distinct tangent directions. In the smooth
and split models the inverse image of each line at infinity
is irreducible by its four simple branch points.
In the nodal model the line $x=\infty$ meets $h_7$ only at the
node, with total multiplicity two. Its direction is distinct
from both tangents $u^2-tuv+v^2=0$. After blowing up, its strict
transform meets the branch only at the two horizontal grid
lines, giving an irreducible cover again. Interchanging the
rulings proves the assertion at $y=\infty$.

For a cycle supported on $H\times S$, lift it to a divisor on
$\widetilde H\times S$ by normalization and proper pushforward,
dividing by the degree of a component dominating the cycle if
necessary. Such divisor classes are sums of pullbacks from the
two factors since $\operatorname{Pic}^0(S)=0$ (restrict to the
fibres over $\widetilde H$ and apply the see-saw principle).
After pushforward the terms have the form $z\times S$ or
$H\times D'$ for a zero-cycle $z$ and a divisor $D'$. The first
is killed by $p$ on the second factor, the second by $p$ on
the first. The opposite boundary is identical with the factors
interchanged. Finally the two graphs compress to $p$ and $-p$,
and $p$ is nonzero in cohomology.
\end{proof}

\subsection{A trace lifting only one nonzero correspondence}
\begin{lemma}\label{trace9}
For one embedding $K_r\hookrightarrow\CC$ suppose a rational
correspondence from $S_{\CC}$ to $C_1\times C_2$ for smooth
projective curves gives a nonzero map
\[
 P_r\longrightarrow H^1(C_1)\otimes H^1(C_2).
\]
Then $(S,p)_{\overline{K_r}}$ is a Chow summand of a finite sum
of tensor products of degree-one curve motives, and
$\bigwedge^{r+1}(S,p)=0$ as a relative Chow motive over $A_r$.
\end{lemma}
\begin{proof}
Compose the correspondence on the right with $p$ and on the
left with the two pointed degree-one curve projectors. Denote
the result by $G$ and put $u={}^tG\circ G$. The trace
\[
 \tau=\deg(\Delta_S\cdot u)
\]
is nonzero. Indeed $P_r$ is primitive for an invariant ample
class, and the indicated tensor product is primitive for a
product polarization. Both cup forms give polarizations with
the same weight-two sign. The transpose on cohomology is
adjoint for these forms, hence for the positive Hodge metrics
since $G$ commutes with the Weil operators. Thus $\tau$ is the
sum of squared norms of the images of an orthonormal basis.
There is no odd cohomology contribution to the trace.

The curves, points and cycles spread out over a smooth connected
variety of finite type over $\overline{K_r}$ after shrinking,
keeping $S$ constant. Specialize to a closed point there. The
degree of the displayed intersection is constant, by compatibility
of proper pushforward and fibre pullback with intersection on
smooth families. In particular we require no assertion that an
arbitrary Hodge homomorphism specializes. The specialized data
are defined over a finite extension $L/K_r$. With $u_L$ the
specialized composition and $\pi:(S\times S)_L\to S\times S$,
the projection formula and Lemma~\ref{square9} give
\[
 \frac{\pi_*u_L}{[L:K_r]}=\lambda p,\qquad
 \lambda r=\tau .
\]
The second equality follows by intersection with the diagonal.
Only the composite is traced. We do not descend $G$ or either
curve to the unordered coefficient field.
In particular the average cannot cancel. Pulling back to
$\overline{K_r}$ writes the identity of $(S,p)$ as a sum of
composites through the conjugate curve products, scaled by
$1/(\lambda[L:K_r])$. The column of first maps and row of
second maps split this motive in the Chow category.

By Kimura~\cite{Kim} the curve motives are finite-dimensional
and this property is preserved by sums, products and summands.
Now, and only now, apply nilpotence to the antisymmetrizer on
the $(r+1)$-fold tensor of the negative summand. Its realization
vanishes because $P_r$ has even cohomological degree and dimension
$r$. It is a numerically trivial idempotent and so vanishes at
the geometric generic point. The projector is defined on the
whole family. Lemma~\ref{vertical} applied to the $(r+1)$-fold
relative power proves the claimed relative vanishing.
\end{proof}

\subsection{Finding a generic point and reaching the whole locus}
\begin{lemma}\label{open9}
For $r=6,8$ the marked period map of $S_r$ into the domain of
$M_r$ is submersive somewhere.
\end{lemma}
\begin{proof}
The parameter dimensions are $10$ and $12$ respectively.
Each ruling on a member pulls back to a complete pencil.
Indeed for a pulled back ruling $F$ on the blown-up surface $R$
the extra sections on the double cover would come from
$K_R+F$. Its intersection with the nef $F$ is $-2$, excluding
effectivity. Thus the two divisor classes on the K3 determine
the map to the product of lines up to two changes of coordinates.
Its branch is recovered as the divisorial branch of the induced
quadratic extension of function fields. Once the branch is fixed,
factoring it and using the monic normalizations gives only finitely
many parameter tuples (the two $(1,1)$ components may be ordered).
For a fixed K3 surface the pairs of divisor classes are countable,
so its parameters lie in a countable union of algebraic subsets
of dimension at most six, the dimension of the coordinate group.
Indeed for each pair one takes the closure of the locus obtained
by changing coordinates and making the finite choices just described.

By local Torelli, a local marked period fibre consists of
isomorphic surfaces. At a point of maximal rank the local fibre
is smooth by the analytic rank theorem. A ball of dimension
greater than six in it could not be covered by the above closed
subsets, by Baire. Hence the period rank is at least $4$ and $6$
respectively, attaining the dimension $r-2$ of the domain.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{kim9}]
First we supply the hypothesis of Lemma~\ref{trace9} in ranks
six and eight. Work in a small period chart of Lemma~\ref{open9}
with the marking on $P_r$. In rank six choose parameters
algebraically independent over $k$ off all extra rational divisor
hyperplanes. This is possible by submersivity and countability.
Then $T=P_6$. Embed $M_6$ in $U^3\perp\langle-2\rangle$
using a vector of square $-2$ in the third plane. Floccari's
Theorem~5.11 \cite{Flo} gives an algebraic Kuga--Satake
correspondence. Its weight-one tensor can be restricted to
a product of smooth complete-intersection curves in the abelian
factors, injectively on each $H^1$ by weak Lefschetz. In this
description one uses a polarization to turn the dual $H^1$
into $H^1(1)$, as in Section~\ref{secondroute}. This yields
the required nonzero map.

In rank eight carry a source subball of (C) into the period
chart by a rational isometry. Such isometries have dense orbits
on the domain since real isometries are transitive and each
is a finite product of reflections, approximable by reflections
in rational nonisotropic vectors. In the preimage of this image
subball in parameter space choose a point with coordinates
algebraically independent over $k$. By submersivity take a
local holomorphic section through this point. On a smaller ball
the vanishing loci along the section of all nonzero parameter
polynomials over $k$ are proper closed analytic subsets since
none contains that point. Pull them and the rational divisor
hyperplanes back to the source subball, shrinking once more
if necessary. Apply (C) avoiding this countable list.
The resulting section value gives an embedding $K_8\hookrightarrow
\CC$ with $T=P_8$ and a rational period isometry to the source
of the two-curve correspondence. By Witt extension inside the
common rational K3 lattice this isometry extends to the full
second cohomologies. It is Hodge since it carries the period
line to the period line. Buskin~\cite{Bus} realizes it by a
cycle. Composition gives the input to Lemma~\ref{trace9}.

It follows that every complex member of each of these two
families has finite-dimensional motive. Indeed the exterior
power relation restricts to the fibre by refined pullback, and
the invariant summand is Tate. This only uses specialization
of an identity of relative projectors. We do not need to extend
the two curves over the discriminant.

Finally let $i:T_X\hookrightarrow M_r$ be as in the theorem.
A rational orthogonal transformation carries the image of its
period into the open chart of Lemma~\ref{open9}. Replace $i$
by this composite and let $Y$ be a member with that period.
The subspace $i(T_X)$ in $P_r(Y)$ contains $H^{2,0}(Y)$ and
its rational orthogonal complement in $H^2(Y)$ is of type
$(1,1)$, hence algebraic by the divisor theorem. Conversely
$i(T_X)$ has no nonzero rational class of type $(1,1)$,
since $T_X$ has none. Therefore $i(T_X)=T_Y$ even on jump loci.
Witt extension gives a rational Hodge isometry of the entire
$H^2$ as above. At this stage one needs the stronger theorem
of D.~Huybrechts, \emph{Motives of isogenous K3 surfaces},
\href{https://doi.org/10.4171/CMH/465}{Comment. Math. Helv.
94 (2019)}, which gives an isomorphism of the rational
\emph{Chow motives}. A mere algebraic realization of the
isometry would leave a possible homologically trivial
complement. Thus $h(X)$ is finite-dimensional.

For the geometric generic fibre of \eqref{grid} choose an
embedding of its field in $\CC$. Proposition~\ref{quadratic}
puts its complex surface in the rank-eight case. In particular
the eighth exterior projector of its negative part vanishes
by Kimura nilpotence, since its realization vanishes. This
equality descends to the algebraic closure of the function
field. Indeed a rational equivalence over the larger field
spreads over a nonempty smooth open of a finite type model over
the smaller algebraically closed field, where specialization
at a closed point gives the equivalence on the constant variety.
The positive summand is Tate. Apply Corollary~\ref{iffKim8}
using the generic volume furnished by Theorem~\ref{weakinput}
and the descent of Theorem~\ref{boundtest}. This proves the
relative claim, with its orientation character retained.
\end{proof}

\paragraph{What uses the specialization of the factors?}
The preceding finiteness proof does not use
Theorem~\ref{directseven} or Corollary~\ref{innerQH}.
There is also a direct check for $h_7$. Choose a complex
embedding of $K_7$ and order the four roots over $\CC$.
The construction before the trace in Section~\ref{secondroute}
gives $F$ on $M'\supset P_7$ at this very point. It is
nonzero on $P_7$ since every nonisotropic vector gives an
invertible operator. Restrict to curves as above and apply
Lemma~\ref{trace9} directly to $r=7$. This uses the same (C)
but avoids the isogeny transfer of finite-dimensionality in
the last paragraph. In particular the ordered generic square
was never assumed to satisfy Lemma~\ref{square9}.

\subsection{From the specialized tensor to a Chow retraction}

\begin{corollary}\label{abeltype9}
In both cases of Theorem~\ref{kim9} the Chow motive of $X$ is
of abelian type. For $M_8$ the following proof uses the specialization argument
in Section~\ref{secondroute} with (C). For an alternative using
only (C) and a semistable model see Theorem~\ref{onepoint9}. This case includes all
complex projective K3 surfaces of Picard number at least $17$.
\end{corollary}
\begin{proof}
For $M_6$ use the algebraic Kuga--Satake correspondence as
above, since the required embedding still exists for $T_X$.
For $M_8$ use the specialized tensor prior to the choice of $a$
in Theorem~\ref{directseven}, with the rank-eight choice of
$L_0$ in Corollary~\ref{innerQH} when needed. In either case
there is an algebraic map
\[
 G:T_X\longrightarrow H^1(C_1)\otimes H^1(C_2)
\]
injective in cohomology. For the second case the ratios
\eqref{ratio8} give nonvanishing on any nonisotropic rational
vector of $T_X$, then simplicity gives injectivity.

Here are two points concerning this use of the specialized tensor.
Parallel transport on the selected stratum need not preserve
the Hodge filtration. It preserves $F$ and the two polarizations
as tensors. A loop at the puncture, conjugated by a path to
the seed, fixes $M'$ pointwise and hence centralizes the ratios
there. Only at the seed do we infer preservation of a positive
Hodge metric. This bounds the integral monodromy after conjugation
and proves finiteness before any extension across the puncture.
Without full support one could adjoin an unused degenerating
elliptic factor with infinite unipotent monodromy. Also, no
inverse $F(y)^{-1}$ for a general rational $y$ has been interpreted
as a cycle. In the seven-slot proof $a$ is Hodge after twisting.
In rank eight the contraction $D_0$ is Hodge without choosing
any Hodge vector. The present retraction needs neither inverse.

Let $\pi_T$ be the Chow projector obtained by subtracting from
the diagonal the two point projectors and the divisor projector
formed with the inverse intersection matrix of a basis of
$\operatorname{NS}(X)_\Q$. These summands are orthogonal by
dimension and the intersection formula. Compose $G$ with $\pi_T$
and the curve projectors as in Lemma~\ref{trace9}. The endomorphism
$u={}^tG\circ G$ of $(X,\pi_T)$ is invertible on realization by
positivity of the Hodge metrics. Cayley--Hamilton supplies a
rational polynomial $P$ with $P(u)u$ equal to the identity on
realization. By Theorem~\ref{kim9} we may now use Kimura
nilpotence on $n=\pi_T-P(u)u$. If $n^m=0$, then
\[
 (\pi_T+n+\cdots+n^{m-1})P(u){}^tG
\]
is a left inverse in Chow motives, with the sum understood as
$\sum_{j=0}^{m-1}n^j$. The remaining summands are Tate.

For the last assertion put $s=\dim T_X\le5$. The rational form
$M_8\perp(-T_X)$ has signature $(s,8)$. Split $s$ hyperbolic
planes successively by Meyer's theorem \cite{Cas}. Before the
last split the form is still indefinite of dimension
$10-s\ge5$. The remaining form $N$ is negative definite.
Since $T_X\perp(-T_X)\simeq U^s$, Witt cancellation gives
$M_8\simeq T_X\perp N$ as required.
\end{proof}

\section{Specialization of a Chow retraction through two curves}
\label{semistable9}

One can specialize the retraction obtained by trace in
Lemma~\ref{trace9} even when the two curves acquire nodes.
The essential point is to compute the composite on a regular
total space before taking the special fibre. This also separates
the geometric input to the abelian-type conclusion from the
specialization of spin tensors. We work modulo rational
equivalence with rational coefficients throughout this section.
Section~\ref{prod10} treats arbitrary products and more general
coefficients. We give the two-curve proof first because its
exceptional quadric makes the multiplicity in specialization
particularly transparent.

\begin{theorem}\label{retractspecial9}
Let $\mathcal X\to B$ be a smooth projective family of relative
dimension $d$ over a smooth connected complex variety, and let
$P\in\CH^d(\mathcal X\times_B\mathcal X)$ be a relative projector.
Suppose that over the geometric generic point one has
\[
 P_{\bar\eta}=\sum_j\beta_j\circ\alpha_j,\qquad
 \begin{aligned}
 \alpha_j&\in\CH^{a_j}(X_{\bar\eta}\times Y_j),\\
 \beta_j&\in\CH^{d+2-a_j}(Y_j\times X_{\bar\eta}),
 \end{aligned}
 \qquad Y_j=C_j\times D_j
\]
for finitely many pairs of smooth projective connected curves.
Then at every complex point $b$ there is a factorization of
$P_b$ of the same form, allowing more pairs. The new terms
coming from $Y_j$ have the same two codimensions as the
original term. In particular, in relative dimension two with
all $a_j=2$ the summand $(X_b,P_b)$ is a Chow retract of a
sum of motives of products of two curves, with no Tate twists.
\end{theorem}

\begin{proof}
\textbf{Reduction to a pointed curve.}
All cycles, varieties and rational equivalences defining the
factorization descend to a finite extension of the function
field. After shrinking $B$ they spread to a finite \'etale
cover of a nonempty open $U$, with the curves smooth and
projective there. The equality holds on this cover after
further shrinking, by the direct limit description of Chow
groups. For the analogous spreading over field extensions
see Vial, \href{https://arxiv.org/abs/1112.1080}{\emph{Remarks
on motives of abelian type}}, \S1.1. Here the prescribed
point $b$ may be outside $U$.

If $\dim B>0$, choose an integral curve through $b$ meeting
$U$, for instance by general local hyperplane sections in an
affine neighbourhood. One may take a smooth branch through
$b$ by choosing the tangent line outside the tangent cone of
the excluded proper closed set. Normalize the curve and then
normalize in a field factor of the induced finite cover of
its generic point. Take a point over $b$. Over the good open
the restriction of the Chow identity is legitimate by refined
pullback. Indeed all products used in composition are smooth
over the parameter open, so the base change squares are
Tor-independent, and refined pullback commutes with proper
pushforward and products. The zero-dimensional case already
follows from the hypothesis. Hence we now have a smooth
pointed curve $(T,0)$, a smooth projective family
$\mathcal X_T$, and a factorization over its generic point.
Further finite maps of pointed smooth curves do not change
the fibre $X_0=X_b$.

\paragraph{Regularizing the middle surfaces.}
For the product of semistable curves, compare S.-W.~Zhang,
\emph{Gross--Schoen cycles and dualising sheaves},
\href{https://doi.org/10.1007/s00222-009-0209-3}{Inventiones Mathematicae 179 (2010), \S3.1},
including the multiplicity of the exceptional quadrics.
By semistable reduction for curves, after a common finite
base change we may take regular projective models of the
curves with reduced nodal special fibres. See the
\href{https://stacks.math.columbia.edu/tag/0CDM}{Stacks
Project, \S55.18}. One may work on an open of the normalized
base curve throughout, shrinking around the chosen point.
To spell out two details, a further base change of index $e$
at a node replaces $xy=t$ by $xy=s^e$ up to an \'etale
change of coordinates. Resolving this $A_{e-1}$ singularity
inserts a chain of $e-1$ rational curves with multiplicities
one in the fibre. Indeed blowing up the origin leaves the
chart $XY=s^{e-2}$ with $x=sX,y=sY$, and in the $x$-chart
$s=xS$ and $y/x=x^{e-2}S^e$ give the reduced crossing
$xS=0$ for the base parameter. The $y$-chart is symmetric.
This proves the assertion by induction, with $e=1$ already
regular and $e=2$ giving $XY=1$ on the middle chart.
Consequently the finitely many reductions can be made
simultaneously. A final quadratic base change and resolution
separates the branches of any self-node, so that the
irreducible components are smooth.

Fix one pair. Its fibre product over $T$ is regular except
at simultaneous nodes, where the equations are
\[
              xy=t=uv .
\]
Blow up each such point in this threefold. In the $x$-chart
write $y=xY,\ u=xU,\ v=xV$. The strict transform has
$Y=UV$ and $t=x^2UV$. The other three charts are obtained
by permutation. Thus the new total space $\mathcal Y$ is
smooth over $\CC$ and flat over $T$ (the parameter is a
nonzerodivisor). Its fibre cycle is
\[
               [\mathcal Y_0]=\sum_i m_i[E_i].
\]
Each old product of components has become its blowup at
the finitely many simultaneous nodes lying on it, with
multiplicity one. This follows by restricting the blowup
to the strict transform of the corresponding coordinate
plane. Each new component is the smooth quadric
$xy=uv$ in $\PP^3$, with multiplicity \emph{two}. In
particular all $E_i$ are smooth projective surfaces.
The total fibre is generally nonreduced.

\paragraph{Specialization of a composite.}
Put $W=\mathcal X_T\times_T\mathcal X_T$ and
$Z=\mathcal X_T\times_T\mathcal Y\times_T\mathcal X_T$.
The three varieties obtained by retaining two factors,
as well as $Z$, are smooth over $\CC$. For instance $Z$
is smooth over the regular $\mathcal Y$ by smoothness of
$\mathcal X_T/T$. Take arbitrary closures $A,B'$ of the
two generic cycles for this pair on the first and last
two factors, respectively. Denote the projections by
$\operatorname{pr}_{kl}$ and put
\[
   R=(\operatorname{pr}_{13})_*
      \bigl((\operatorname{pr}_{12}^* A\cdot
             \operatorname{pr}_{23}^* B')\cap[Z]\bigr)
            \in\CH^d(W).
\]
We view cycles on smooth varieties as operational classes.
The two pullbacks are along smooth projections, and the map
to $W$ is proper. Restricting over the generic point gives
the original composite. The difference between $P_T$ and
the sum of these $R$ is supported on special fibres after
shrinking. By localization and deletion of the other points
it is $(i_W)_*\gamma$ for $i_W:W_0\hookrightarrow W$.
Its restriction to $W_0$ is zero since
$i_W^!(i_W)_*\gamma=c_1(N_{W_0/W})\cap\gamma$ and the
normal line is pulled back from the point of the curve.

For the restriction of $R$ itself, use refined Gysin for
$0\hookrightarrow T$ on the Cartesian square of
$\operatorname{pr}_{13}$ and the fibre. It commutes with
proper pushforward. For an operational class $c$ on $Z$,
compatibility with this Gysin map gives
\[
 i_Z^!(c\cap[Z])=c|_{Z_0}\cap[Z_0],\qquad
 [Z_0]=\sum_i m_i[X_0\times E_i\times X_0].
\]
The first equality uses flatness over the curve. The second
is an equality of fundamental cycles, with the indicated
multiplicities since $Z\to\mathcal Y$ is smooth. These are
the bivariant compatibilities of \cite[Chapters 6 and 17]{Ful}.
Take $c=\operatorname{pr}_{12}^*A\cdot
\operatorname{pr}_{23}^*B'$. Commuting the operational action
with the proper inclusions of the components and then
pushing to $W_0$ gives
\[
               i_W^!R=\sum_i m_i\, B'_i\circ A_i ,
 \qquad
 \begin{aligned}
 A_i&=A|_{X_0\times E_i},\\
 B'_i&=B'|_{E_i\times X_0}.
 \end{aligned}
\]
Here restriction means pullback of operational classes
and evaluation on the smooth component. The formula never
multiplies two cycles in the ordinary homological Chow
group of a singular fibre. In particular it introduces
neither a pair of multiplicity factors nor extra products
on double curves.

Finally each blown-up product has motive the original product
plus one Lefschetz summand for each blown-up point. Each
quadric is $\PP^1\times\PP^1$, and a Lefschetz motive itself
is a direct summand of the motive of that surface. The
blowup formula and the point projectors express the identity
of every $E_i$ through such products by correspondences of
codimension two in both directions. Inserting these identities
keeps the desired codimensions. Composing the two sides with
$P_b$ gives the asserted retraction.
\end{proof}

\subsection{A single surface of maximal field of definition}

For a complex projective K3 surface $X$ put
\[
 \nu(X)=\min\bigl\{\operatorname{trdeg}_{\overline\Q}F :
       \overline\Q\subset F\subset\CC,\ 
       X\text{ has a projective model over }F\bigr\}.
\]
One may take $F$ algebraically closed by passing to its
algebraic closure inside $\CC$. This integer concerns a model
of the surface. No claim about algebraic independence of
numerical periods is involved.

\begin{lemma}\label{field9}
Rationally Hodge-isogenous complex projective K3 surfaces
have the same $\nu$.
\end{lemma}
\begin{proof}
Let $Y$ have a model over such an algebraically closed $F$.
Realize the rational Hodge isometry from the second cohomology
of $X$ to that of $Y$ by Buskin's theorem \cite{Bus}.
Spread $X$ and the realizing cycle over a smooth connected
variety of finite type over $F$, keeping $Y$ constant.
After shrinking we have a smooth projective K3 family.
Over $\CC$ its connected parameter variety contains the
complex point recovering the original data. The cycle
induces a map of local systems to the constant $H^2(Y,\Q)$.
It is an isometry everywhere since it is one at that point
and the pairings are flat. It preserves the Hodge filtrations
on every fibre by algebraicity. Thus the marked period is
locally constant, and by local Torelli the family is locally
constant up to isomorphism. Connectedness gives isomorphic
complex fibres. An $F$-rational point of the nonempty open
supplies a model of $X$ over $F$. Reverse the isometry to
obtain equality.
\end{proof}

\begin{theorem}\label{onepoint9}
Let $r=6$ or $8$. Suppose there is \emph{one} complex projective
K3 surface $X_*$ with
\[
 T_{X_*}\simeq M_r\ \text{as rational quadratic spaces},
 \qquad \nu(X_*)\ge r-2,
\]
and an algebraic correspondence inducing a nonzero map from
$T_{X_*}$ to the tensor product of the first cohomologies of
two smooth projective curves. Then for every complex projective
K3 surface $X$ with $T_X\hookrightarrow M_r$ isometrically,
its transcendental Chow motive $(X,\pi_T)$ is a retract of
a finite sum of
$h^1(C)\otimes h^1(D)$ for smooth projective curves.
In particular $h(X)$ is of abelian type and finite-dimensional.
For $r=6$ this hypothesis follows from Floccari \cite{Flo}.
For $r=8$ it follows from (C). No condition on the Hodge
group of the single surface is imposed in the implication.
\end{theorem}

\begin{proof}
\textbf{Accounting for the six coordinate parameters.}
Choose a rational isometry carrying the period of $X_*$
into the open image from Lemma~\ref{open9}, using the
density argument of Theorem~\ref{kim9}. Take a member $Y$
of $A_r$ with this period. Its entire negative part equals
$T_Y$ because $T_{X_*}$ has no nonzero rational class of
type $(1,1)$. By Witt extension the isometry extends to the
full rational second cohomologies. Consequently
$\nu(Y)\ge r-2$ by Lemma~\ref{field9}.

Choose an ordering of the two vertical and the two horizontal
grid values. As a third value in the first ruling use the
first coordinate of an intersection of $h_r=0$ with the
first horizontal grid line. In the other ruling use a point
of intersection with the first vertical grid line. The
no-triple-point condition makes each triple distinct.
By coordinate changes send the two triples to fixed triples
of rational values. The fixed triples can be chosen to stay
in the required chart. Indeed the admissible transformations
form a nonempty open in the product of the two projective
linear groups, and evaluation on the chosen triples identifies
these groups with the open spaces of ordered triples.
Rational triples are Zariski dense there. Normalize the
factors to be monic as before. A constant factor in the
branch equation is absorbed by scaling the square root
over $\CC$.

Let $F_0$ be generated over $\overline\Q$ by the resulting
coefficient tuple. It defines a projective model of $Y$,
so $\operatorname{trdeg} F_0\ge r-2$. Now change coordinates
by a pair of projective linear transformations with six
independent parameters over $F_0$ in rational affine charts.
The resulting normalized tuple is still admissible.
From this tuple one recovers the transformed triples up
to finitely many choices, by factoring the two grid
quadratics and solving the two intersection equations.
Since the starting triples were rational, one thus recovers
the transformations and then the starting coefficients up
to algebraic extension. The transcendence degree of the new
tuple is therefore at least $(r-2)+6=r+4=\dim A_r$.
It is a generic tuple. In particular $\nu(X_*)=r-2$,
and there is an embedding $K_r\hookrightarrow\CC$ realizing
$Y$ without any additional analytic avoidance.

\paragraph{The retraction at all fibres.}
Transport the given correspondence to this member by
Buskin's theorem. The trace argument of Lemma~\ref{trace9}
now gives a Chow retraction for the negative projector
over the geometric generic point, already before its
nilpotence argument. After extending the constant field
to $\CC$, this retraction persists at the geometric generic
point of the complex parameter space by scalar extension.
Theorem~\ref{retractspecial9} gives a retraction through
products of curves at \emph{every} complex member of $A_r$.
The invariant summand is Tate and occurs in sums of motives
of $\PP^1\times\PP^1$. Finally for a given $T_X\hookrightarrow
M_r$ choose a member with $T_Y$ Hodge-isometric to $T_X$
as in Theorem~\ref{kim9}. The Chow isomorphism of Huybrechts
used there transfers the retraction of the full motive.
This step needs no assertion that the isomorphism preserves
a chosen Chow projector.

\paragraph{Removing the point and top projectors.}
Compress the resulting identity for $h(X)$ by $\pi_T$ on
both sides. Write $A:X\dashrightarrow C\times D$ and
$B':C\times D\dashrightarrow X$ for a pair of correspondences
of codimension two. For a point $o\in C$ the projector
$[o\times C]\otimes\Delta_D$ factors through evaluation
at $o$ followed by pullback from $D$. The composite of
$B'$ with that pullback is the divisor
$(\operatorname{pr}_{D X})_*B'$ on $D\times X$.
Every such divisor is a sum of pullbacks from the factors
since $\operatorname{Pic}^0(X)=0$. Its composite with $\pi_T$
on the target is zero, since $\pi_T$ kills both the
fundamental class and all divisors of $X$. Transposing and
using $ {}^t\pi_T=\pi_T$ eliminates the projector
$[C\times o]\otimes\Delta_D$ on the source side. Interchange
$C$ and $D$ to eliminate their counterparts. Equivalently,
after inserting the degree-one projector on $C$, absorb
it in $A$ and repeat the same two arguments for $D$.
Only $h^1(C)\otimes h^1(D)$ remains. The factorization of
$\pi_T$ now proves the asserted retraction in Chow motives.

\paragraph{Verification of the one-surface hypothesis.}
In ranks six and eight the selections in the proof of
Theorem~\ref{kim9} supply a parameter tuple algebraically
independent over $\overline\Q$ with $T=P_r$ and the required
nonzero correspondence, using respectively \cite{Flo} and
(C). To see that its surface has $\nu\ge r-2$, take any
algebraically closed field of definition $F$. The two ruling
classes descend to $F$. Indeed the Picard scheme of a K3
surface in characteristic zero is locally of finite type
and discrete since $H^1(\mathcal O)=0$, and $F$ is algebraically
closed. The complete pencils of Lemma~\ref{open9} can therefore
be given bases over $F$. Their divisorial branch is defined
over $F$. Recovering the original coefficients only requires
two changes of projective coordinates and finitely many
factor choices. This bounds their transcendence degree
by $\operatorname{trdeg}F+6$. Independence forces the
claimed lower bound.
\end{proof}

The decrease in the required input concerns the quantifiers.
One correspondence at a surface of maximal field of definition
suffices. A single special period without the field condition
would not give a generic tuple by this argument. In rank eight
we still use the construction leading to (C) to provide the
surface. The proof of Theorem~\ref{onepoint9} uses neither the
continuation of the spin operators nor good reduction of the
abelian varieties in Section~\ref{secondroute}.

\begin{corollary}\label{onepointcriterion9}
In rank eight the existence hypothesis of
Theorem~\ref{onepoint9} is equivalent to (C).
\end{corollary}
\begin{proof}
It remains to recover (C) from the one-surface hypothesis.
In an open period ball of Lemma~\ref{open9}, discard the
rational divisor hyperplanes and the proper loci where a
nonscalar rational endomorphism preserves the period line.
As in Theorem~\ref{Cproof}, the remaining members have
$T=P_8$ and full special orthogonal Hodge group. Any prescribed
countable list of proper closed analytic loci in a subball
can be discarded at the same time by Baire. Choose one
remaining member. The first map of the Chow retraction
of Theorem~\ref{onepoint9} is injective on realization.
Some component is therefore a nonzero rational algebraic
map to a tensor product of two curve cohomologies, as required.
This converse uses only the implication in
Theorem~\ref{onepoint9}, before the verification of its
hypothesis.
\end{proof}

\paragraph{Short check on the quantifiers.}
For just the converse one may stop before taking the trace.
Once one has the algebraically independent tuple and the
compressed map $G$ in the proof of Theorem~\ref{onepoint9},
spread both curves, points and cycles over a smooth integral
parameter space over $\overline\Q$ dominating the unordered
base. Shrink to keep the families smooth and projective.
The degree of the intersection of the diagonal with $ {}^tG G$
stays positive after base change to $\CC$ by connectedness
and compatibility of intersection numbers with restriction to
fibres. The image contains a nonempty Zariski open by
constructibility. Take a period ball at a submersive point
in that open and apply the same countable avoidance argument.
This proves (C) from the one-surface hypothesis without the
semistable calculation. That calculation gives the stronger
retraction at every fibre.

\subsection{Rank six with two hyperbolic planes}\label{quat9}

The three squares in Theorem~\ref{floccari} test whether a
rank-six subspace of the grid contains two hyperbolic planes.
We now start with a space already containing those planes and
ask whether it lies in the rank-eight source for the Chow result.
These are different embedding questions.

For $a,b\in\Q_{>0}$ set
\[
 V(a,b)=U^2\perp\langle-a,-b\rangle,\qquad
 ab=n c^2,\qquad c\in\Q_{>0},
\]
where $n$ is a positive squarefree integer. In rank six this
$n$ is determined by the determinant square class of $V(a,b)$.
We use the rational isometry $M_8\simeq U^2\perp\langle-1\rangle^4$.

\begin{proposition}\label{quat9test}
There is a rational isometric embedding $V(a,b)\hookrightarrow M_8$
if and only if $n\not\equiv7\pmod8$. In that case the embedding
can be constructed from a four-square representation of $a$ and
a three-square representation of $ab$, both over $\Q$.
\end{proposition}
\begin{proof}
If an embedding exists, its image is nondegenerate. Adjoin its
orthogonal complement to $V(a,b)$ and cancel $U^2$ from the
resulting isometry by Witt cancellation \cite{Cas}. Reversing signs,
we must embed $\langle a,b\rangle$ into four positive unit squares.
Conversely such a binary embedding extends by the identity on $U^2$.

Identify the four squares with the norm $N$ of the rational
Hamilton quaternions $\Q+\Q i+\Q j+\Q k$, where
$i^2=j^2=-1$ and $ij=-ji=k$. Conjugation changes the signs of
the last three coordinates, so
\[
 N(x)=\bar x x,\qquad
 (x,y)=\operatorname{Re}(\bar x y),\qquad
 N(xy)=\bar y(\bar x x)y=N(x)N(y).
\]
If $x,y$ are orthogonal with norms $a,b$, then $\bar x y$ has
zero real part and norm $ab$. Thus $ab$ is a sum of three rational
squares. Conversely choose $u$ of norm $a$ and a pure quaternion $v$
of norm $ab$. The vectors
\[
 x=u,\qquad y=uv/a
\]
have norms $a$ and $a(ab)/a^2=b$, and $\bar x y=v$ gives the
orthogonality. Lagrange's four-square theorem \cite{HW} supplies
$u$ for every positive rational $a=A/B$ by representing $AB$
and dividing all four coordinates by $B$.
Dividing $v$ by $c$ reduces its existence to the three-square
question for $n$. The theorem of Legendre and the denominator
argument in the proof of Theorem~\ref{floccari} give exactly
the stated congruence.
\end{proof}

\paragraph{A complementary criterion of Floccari and Fu.}
In \href{https://arxiv.org/html/2607.07528v2}{S.~Floccari and
L.~Fu, \emph{The hyper-Kummer construction}, arXiv:2607.07528v2},
Theorem~M and Corollary~9.8 apply to a projective K3 surface $X$
with an isometric embedding of rational quadratic spaces
$T_X\hookrightarrow V(1,d)$ for a positive integer
$d\equiv3\bmod4$. They place $h(X)$ in the thick tensor
subcategory of rational Chow motives generated by the motive of
an abelian fourfold of Weil type with discriminant one.
Their Corollary~9.8 requires only a rational embedding, even
though the preceding geometric criterion for a super-Kummer
surface uses a primitive integral embedding. We use their
rational conclusion directly.

\begin{corollary}\label{quat9chow}
Let $X$ be a complex projective K3 surface with
$T_X\hookrightarrow V(a,b)$ isometrically over $\Q$.
Its rational Chow motive is of abelian type in either of
the following cases.
\begin{enumerate}
\item $n\not\equiv7\pmod8$, using Corollary~\ref{abeltype9}
and its geometric input \textup{(C)}.
\item $n\equiv3\pmod4$ and $a$ is a norm from
$\Q(\sqrt{-n})^\times$, using Floccari and Fu independently of
\textup{(C)}.
\end{enumerate}
Consequently the conclusion holds for $T_X\hookrightarrow V(1,b)$
for every positive rational $b$, with the first route available
outside the residue $7\bmod8$.
\end{corollary}
\begin{proof}
The first case follows by composition with
Proposition~\ref{quat9test}. For the second, the identity
$b/a=n(c/a)^2$ gives
\[
 \langle a,b\rangle\simeq a\langle1,n\rangle .
\]
The latter form is $a$ times the norm form of $\Q(\sqrt{-n})$.
Multiplication by an element of norm $a$ identifies it with
$\langle1,n\rangle$. Thus $V(a,b)\simeq V(1,n)$ and
Floccari and Fu apply with $d=n$. When $a=1$ the norm condition
holds automatically, and $n\equiv7\pmod8$ implies
$n\equiv3\pmod4$.
\end{proof}

\paragraph{What the two tests decide.}
For the full rank-six space, the second condition is also
necessary to identify $V(a,b)$ with some $V(1,d)$ in
Floccari and Fu's criterion. Indeed $d$ has square class $n$,
so $d=nq^2$ with $q$ an integer by squarefreeness of $n$.
Since $d$ is odd, $n\equiv d\pmod4$. Cancelling the hyperbolic
planes shows that $a$ is represented by $\langle1,n\rangle$.
For example $V(3,21)$ has $n=7$ and misses both tests.
The form $x^2+7y^2$ cannot represent $3$ over $\Q$. After
clearing denominators, a primitive solution of
$X^2+7Y^2=3Z^2$ would give $3\mid X,Y$ by reduction modulo
three and then $3\mid Z$. This example concerns the scope of
the two embeddings. It gives no obstruction to an abelian
Chow motive. A proper subspace can also pass a test which
the whole space fails.

\paragraph{Heisenberg quartics and priority.}
Every smooth Heisenberg-invariant quartic in the family of
Floccari and Fu, \S8.1, has rational Chow motive of abelian
type by the first route. In fact their equation~(8.2) gives
the very general transcendental lattice
\[
 U(2)^2\perp\langle-4,-8\rangle ,
\]
rationally $V(1,2)$ by rescaling one basis vector in each
plane and dividing each negative generator by two. In a
small marked ball about any smooth member choose a very
general point avoiding the vanishing loci of all rational
period pairings which do not vanish identically. These are
countably many proper analytic subsets. Every rational divisor
class there remains of type $(1,1)$ throughout the ball,
by the choice of the point, hence remains algebraic by the
divisor theorem. Taking orthogonal complements embeds the
transcendental space of the given member into $V(1,2)$, so
the argument includes all Picard jumps.

This answers the question in Floccari and Fu, Remark~9.9,
within the scope of the geometric inputs above.
The same conclusion was already asserted in
\href{https://arxiv.org/abs/2611.27800v1}{S.~Gu,
arXiv:2611.27800v1}, Theorem~1.1, with isogeny transfer in
Corollary~1.2. The author withdrew the preprint in v2.
In particular the use of finite-cover trace after a square
calculation has a precedent in Gu's Lemma~4.1 and \S5.
For a double-cubic family compare also Proposition~8.1,
Corollary~8.2 and Remark~8.3 there. Our argument uses the
projected generic square of a different family and the
positive trace of a single nonzero map. It uses no result of
the withdrawn manuscript.

\section{Specialization through arbitrary products of curves}
\label{prod10}

We give an extension of Theorem~\ref{retractspecial9} that
does not involve a K3 hypothesis. The number of middle factors
in each term and the two correspondence codimensions can be
preserved. For a guide to the argument, Theorem~\ref{products10} works
over an algebraically closed ground field. Theorem~\ref{mixed10}
gives a second proof over a trait with rational coefficients.
Theorem~\ref{integral10} and Theorem~\ref{fixedthm10} give the
integral argument. The former adapts the model to the cycles,
the latter removes that dependence for the sum of composites.
Corollary~\ref{prelogproduct10} retains the product on the
special union and Proposition~\ref{lengthbound10} bounds the
number of rational summands for a retraction.
The new middle curves come from the components
of semistable reductions and copies of $\PP^1$. The proof
works for an arbitrary correspondence between two families.
Projectors enter only in the applications.

\subsection{The specialization statement}
We call the spectrum of a discrete valuation ring a
trait. Its generic and special points are denoted by
$\eta$ and $s$ when no confusion with the base of a
family arises. A geometric point means a point valued in
an algebraically closed field. A horizontal closure is the
scheme-theoretic closure of an integral generic support,
extended additively to cycles. A vertical cycle is supported
on the special fibre. Throughout this section Chow groups
are modulo rational
equivalence. In the equicharacteristic cycle statements coefficients may be
integral, or extended to a fixed commutative ring by tensor
product. In the statements about abelian type and
finite-dimensionality coefficients are rational. A curve is
smooth, projective and geometrically connected unless a
degeneration is explicitly indicated. A product of zero curves
means a point. A correspondence of codimension $a$ from $X$
to $Y$ means a class in $\CH^a(X\times Y)$. For a second
correspondence of codimension $b$ from $Y$ to $Z$ their
composite is the intersection on $X\times Y\times Z$ followed
by projection to $X\times Z$. Its codimension is
$a+b-\dim Y$. We use subscripts on $\CH$ for dimension and
superscripts for codimension.

\begin{theorem}\label{products10}
Let $B$ be a smooth integral variety over an algebraically
closed field $k$, and let $\mathcal X,\mathcal Z$ be smooth
projective families over $B$ of pure relative dimensions $d,e$.
Take a class
$P\in\CH^c(\mathcal X\times_B\mathcal Z)$.
Suppose that over a geometric generic point $\bar\eta$ one has
\[
 \begin{split}
 P_{\bar\eta}&=\sum_{j=1}^N \beta_j\circ\alpha_j,
       \qquad Y_j=\prod_{i=1}^{n_j} C_{ji},\\
 \alpha_j&\in\CH^{a_j}(X_{\bar\eta}\times Y_j),\qquad
 \beta_j\in\CH^{c+n_j-a_j}(Y_j\times Z_{\bar\eta}).
 \end{split}
\]
At every geometric point $b$ of $B$ there is a factorization
of $P_b$ in which each original term can be replaced by a
finite sum of terms with the \emph{same} $n_j,a_j,c+n_j-a_j$.
The genus of the curve in position $i$ of each new term
is at most $g(C_{ji})$. In particular no good reduction
of the individual middle curves is required.
\end{theorem}

Here $P_b$ is restriction on the smooth total spaces, or
restriction after extension to the algebraically closed
field of the point. The theorem gives a decomposition of
the sum. Individual generic summands need not be defined
over $B$ and need not have canonical specializations there.
The proof uses equicharacteristic families. Theorem~\ref{mixed10}
will treat a trait in mixed characteristic separately.

\paragraph{Precedents.}
The resolution of products is classical. The construction
for two factors and its iteration for arbitrarily many
already appear in B.~H.~Gross and C.~Schoen,
\href{https://doi.org/10.5802/aif.1469}{\emph{The modified
diagonal cycle on the triple product of a pointed curve}},
Ann. Inst. Fourier \textbf{45} (1995), Proposition~6.3
and Corollary~6.10.
For the strictly semistable self-product construction see
T.~Saito, \emph{Weight spectral sequences and independence
of $\ell$}, J. Inst. Math. Jussieu \textbf{2} (2003),
Lemma~1.9, and T.~Yoshida,
\href{https://arxiv.org/abs/1109.2208}{\emph{On the action
of algebraic correspondences on weight spectral sequences}},
Proposition~3.1. Compare especially J.~Kolb,
\href{https://arxiv.org/abs/1404.1623}{\emph{A simplicial
calculus for local intersection numbers at nonarchimedian
places on products of semi-stable curves}}, Algorithm~3.2
and Theorem~3.3. We spell out the local construction because
we need to control the Chow motive of \emph{each} component
with a prescribed number of curve factors, including when
the original curves are different. The ordered blowups
and the subdivision of a product of simplices are not
claimed as new.

\subsection{Products of strictly semistable models}
Let $T$ be a smooth pointed curve with point $0$ and local
parameter $t$. A strictly semistable model here is flat
and projective over a neighbourhood of $0$, smooth away
from $0$, with smooth total space over $k$ and reduced
special fibre a simple normal crossings divisor. Locally at
a point on exactly $r$ components its equation is
$t=x_1\cdots x_r$, with $x_i$ local equations of the
components forming part of a regular parameter system.
A unit can be incorporated in one of these equations.
The \emph{open stratum} for a set of components means the
intersection of those components with every other component
removed. We separate its connected components when necessary.
The number of components through a point is its depth.

\begin{lemma}\label{stair10}
For two such models $\mathcal A,\mathcal B$, order the
components of each special fibre. Blow up the reduced strict
transforms of the products of one component from each side
in lexicographic order. The resulting model of
$\mathcal A\times_T\mathcal B$ is strictly semistable. Its
special components correspond to the original pairs.
Over a product of open strata of depths $r,s$, the open
strata of the new model are indexed by paths from $(1,1)$
to $(r,s)$ with successive increments
\[
              (1,0),\quad (0,1),\quad (1,1).
\]
Rows and columns here are the incident components in their
induced orders. A path with $h$ vertices gives a stratum
of depth $h$ which is a fibre product over the base
stratum of $r+s-1-h$ line bundles with their zero sections
removed. In particular the torus factors are split, though
the bundles may be nontrivial.
\end{lemma}
\begin{proof}
We first describe the charts and then identify their
intersections over each fixed stratum.

\paragraph{Blowup charts.}
In coordinates, with smooth parameters suppressed, the
equations are
\[
        x_1\cdots x_r=y_1\cdots y_s=t.
\]
Calculations in this model suffice by \'etale localization.
When either list has length one we eliminate that coordinate
and every centre is Cartier. Otherwise the first local blowup
is in $(x_1,y_1)$. The chart $x_1=y_1 z$ has
\[
       z x_2\cdots x_r=y_2\cdots y_s,\qquad
       t=y_1 z x_2\cdots x_r.
\]
Cancellation is valid in the blowup chart. The displayed
binomial generates a prime ideal since it is primitive and
linear in $z$ over the other polynomial variables, with
coprime coefficients. The quotient injects into its
localization at $y_1$. This is precisely the subring obtained
by adjoining $x_1/y_1$. The same calculation holds after
flat \'etale pullback.

The old pair $(1,1)$ now has component $y_1=0$. The other
pairs in column one have empty strict transform in this
chart, since $y_1=0$ forces $x_1=0$. The pairs $(1,j)$
for $j>1$ have ideals $(z,y_j)$, and the pairs $(i,j)$
for $i,j>1$ have ideals $(x_i,y_j)$, as is seen by closing
from $y_1\ne0$. Thus an ordered product problem with one
column removed remains, with an extra smooth coordinate
$y_1$ multiplying the base parameter. In the chart
$y_1=x_1 z'$ the first row is removed instead. In both
cases the induced order on the remaining pairs is
lexicographic. Subsequent local centres are independent
of the coordinate just separated.

\paragraph{The resolved coordinates.}
By induction a full chart is indexed by a path $L$ taking
only the first two kinds of step, with $r+s-1$ vertices.
There is one coordinate $u_{ij}$ for every $(i,j)\in L$.
The structural maps are
\begin{equation}\label{path10}
  x_i=\prod_{j:(i,j)\in L}u_{ij},\qquad
  y_j=\prod_{i:(i,j)\in L}u_{ij},\qquad
  t=\prod_{(i,j)\in L}u_{ij}.
\end{equation}
Indeed in the first chart above $u_{11}=y_1$ and the
remaining product in row one is $z$. The reverse chart
starts with $u_{11}=x_1$. Each chart is smooth, and the
coordinate $t$ is a nonzerodivisor with every factor
occurring once. This proves flatness and the normal
crossings assertion locally. The hyperplane $u_{ij}=0$
maps dominantly to the product of components indexed by
$(i,j)$. To see the generic identification, take all other
coordinates nonzero. In the bipartite graph having the row
and column indices as vertices and the elements of $L$ as
edges, each step adds one vertex and one edge. Thus it is
a tree. Removing the edge $(i,j)$ gives two trees rooted
at row $i$ and column $j$. The nonzero coordinates are
recovered in each by solving the product relations at the
leaves and deleting those leaves until only the root
remains. Hence there is no extra component over a deeper
stratum. The labels are global, so no local branches of
one component are identified with each other. The finite
sequence of blowups is projective and preserves the
generic fibre.

\paragraph{The fibres over a stratum.}
On the designated base stratum all $x_i,y_j$ above vanish.
The zero coordinates in a chart must therefore form a
subset $K\subseteq L$ meeting every row and every column.
Such a subset starts at $(1,1)$, ends at $(r,s)$ and takes
exactly the three allowed types of steps. Every path of
these types is obtained by refining its diagonal steps.
There are $h=|K|$ zeros and $r+s-1-h$ nonzero parameters.

We check that distinct refinements give the same open
stratum. Interchange the order of the two moves resolving
a diagonal step from $(i,j)$ to $(i+1,j+1)$. Write
$w=u_{i,j+1}\ne0$ for the intervening coordinate. In the
other chart the corresponding three coordinates are
\[
       w u_{ij},\qquad w^{-1},\qquad w u_{i+1,j+1}
\]
at $(i,j),(i+1,j),(i+1,j+1)$ respectively. This preserves
\eqref{path10} and gives the gluing map. Indeed the formulas
are inverse regular maps on the indicated principal opens,
and their maps to the separated blowup agree there because
they agree over the dense locus $t\ne0$. The changes for
the different diagonal steps generate all refinements.
Thus we can use a fixed refinement to parametrize the
entire stratum with those labels.

Finally the $x_i,y_j$ can be chosen Zariski locally as
equations of the globally labelled Cartier divisors on
the two smooth models. On an overlap they change by
units with equal products. In the tree of a fixed refinement
the equations \eqref{path10} on the dense torus express
every $u_{ij}$ as a Laurent monomial in the $x_i,y_j$ by
the same leaf elimination. Consequently their changes
are multiplication by Laurent monomials in the units,
defined also along the special fibre. These identities
extend from the dense torus. On the chosen stratum the
multipliers are pulled back from the product of the old
strata. This proves the line bundle description and also
explains why no permutation of torus coordinates is involved.
\end{proof}

\begin{corollary}\label{strata10}
For a product of $n$ strictly semistable curve models there
is a projective strictly semistable modification such that
each special component $E$ has a finite filtration by
closed subsets with successive pieces of the following
form. Start with an open subset of
$F=\prod_{i\in I} F_i$, where $I\subseteq\{1,\ldots,n\}$
and $F_i$ is a component of the $i$-th special curve.
Make $q$ successive projections in reverse, each adjoining
the complement of the zero section of a line bundle.
The resulting piece has dimension $|I|+q\le n$.
\end{corollary}
\begin{proof}
A single special curve has its punctured components and
its nodes. Apply Lemma~\ref{stair10} successively, giving
the intermediate components an arbitrary total order.
Over an old open stratum and a punctured curve component
the new base acquires that punctured factor. Over a node
it acquires a point. The path calculation then appends
the indicated line bundle complements. Products with the
new base factor preserve all earlier bundle descriptions
by pullback. At each stage connected components can be
treated separately since the fibres of the projections
are connected. The open strata on $E$ form a filtration by
taking first the largest depths, since the locus of depth
at least $h$ is closed. At fixed depth the different
label sets are relatively open and closed. This permits
adding the pieces one at a time.
\end{proof}

\paragraph{Counting the pieces.}
Let the $i$-th special curve have $v_i$ components and
$e_i$ nodes. Let $N_{j,h}$ count the open strata of depth
$h$ on the whole modified special fibre of the first $j$
curves, using the construction in that order. Terms with
invalid indices are zero. We obtain
\[
 \begin{aligned}
 N_{1,1}&=v_1,\quad N_{1,2}=e_1,\\
 N_{j+1,h}
   &=(v_{j+1}+(h-1)e_{j+1})N_{j,h}
                     +(h-1)e_{j+1}N_{j,h-1}.
 \end{aligned}
\]
Indeed over an old stratum of depth $r$ and a node there
are $r$ ways to insert one horizontal step, giving depth
$r+1$, and $r-1$ ways to use a diagonal step, giving depth
$r$. Over a punctured component the depth is unchanged.
For three curves each with two components and a single node,
the successive rows are $(2,1)$, $(4,5,2)$ and $(8,19,18,6)$.
Each stratum of depth $h$ belongs to exactly $h$ components.
The next argument will give at most $\sum_h hN_{n,h}$
terms for a single product, hence at most $124$ in this
example. This bound concerns the chosen models. It is not
a uniform bound independent of their reductions.

For clarity the counts have a symmetric closed form. Write
$\Delta f(x)=f(x+1)-f(x)$ and
$F_j(x)=\prod_{i=1}^j(v_i+e_i x)$. Then
\[
 N_{j,h}=(\Delta^{h-1} F_j)(0)
 =\sum_{i=0}^{h-1}(-1)^{h-1-i}
                \binom{h-1}{i} F_j(i).
\]
Indeed write $F_j$ in the basis $\binom{x}{k}$ of
polynomials of degree at most $j$, $0\le k\le j$. The
coefficient is $\Delta^kF_j(0)$ by Pascal's formula. Since
$x\binom{x}{k}=k\binom{x}{k}+(k+1)\binom{x}{k+1}$,
multiplication by $v_{j+1}+e_{j+1}x$ gives precisely the
displayed recurrence. Thus this count does not depend on
the order of the curve factors, although the ordered
modifications involve choices.

\subsection{A diagonal from the filtration}
A stratification of a smooth projective variety gives
relations in a Grothendieck group. For a retraction we
need a stronger conclusion, namely an identity of actual
correspondences modulo rational equivalence.

\begin{lemma}\label{diagonal10}
Let $E$ be smooth projective of dimension $n$, with a
filtration
$\varnothing=E_{-1}\subset E_0\subset\cdots\subset E_M=E$
by closed subsets. Suppose each $U_i=E_i\setminus E_{i-1}$
is obtained from an open subset $V_i$ of a smooth projective
$F_i$ of dimension $f_i$ by $q_i$ successive line bundle
complements as in Corollary~\ref{strata10}. The diagonal
$\Delta_E$ is a sum, with at most one term for each $U_i$,
of composites through
\[
                 F_i\times(\PP^1)^{n-f_i}
\]
of codimension $n$ in each direction.
\end{lemma}
\begin{proof}
Work by descending induction, beginning with
$\Delta_E\in\CH_n(E\times E_M)$. At stage $i$ let
$\gamma\in\CH_n(E\times E_i)$ be the remainder. Temporarily
write $q=q_i$, $f=f_i$, $F=F_i$, $V=V_i$, $U=U_i$, and
$\rho:U\to V$ for the projection. There is a surjection
\[
 \CH_{n-q}(E\times F)\longrightarrow
 \CH_{n-q}(E\times V)\longrightarrow \CH_n(E\times U).
\]
The first arrow is localization. For each line bundle
the flat pullback to the total space is an isomorphism
by homotopy invariance, and restriction off the zero
section is surjective by localization. This proves the
assertion for the second arrow. Choose $W$ on $E\times F$
mapping to $\gamma|_{E\times U}$. Its codimension is $f+q$.

Let $R_i$ be the closure in $F\times E_i$ of the transposed
graph of $\rho$ viewed as a map to $F$. On $E\times F\times E_i$
form the class
\[
 \gamma_i=(\operatorname{pr}_{13})_*
 \left(\operatorname{pr}_{12}^*W\ \cap\ [E\times R_i]\right)
       \in\CH_n(E\times E_i).
\]
Here $W$ denotes an operational Chow class on the smooth
$E\times F$, so this expression is defined even if $E_i$
is singular. The dimension is $n+f+q-(f+q)=n$.
Over $U$ the graph identifies the operation with flat
pullback along $1_E\times\rho$. Therefore $\gamma-\gamma_i$
is pushed forward from $E\times E_{i-1}$ by localization.
This is the required induction step. After pushforward to
$E\times E$ the term is a composite through $F$, of
codimensions $f+q$ and $n-q$. This follows by compatibility
of operational classes with proper inclusions.

To equalize the dimensions, append $n-f$ projective lines.
On the first correspondence use the point class on $n-f-q$
of the new factors and the fundamental class on the other
$q$. On the second correspondence reverse the choices.
The new codimensions are
\[
             (f+q)+(n-f-q)=n,\qquad (n-q)+q=n.
\]
Each added factor integrates to one, so the composite
is unchanged. This proves the identity for the diagonal.
\end{proof}

In the curve case the added projective lines can occupy
precisely the missing positions $i\notin I$. This keeps the
ordering of the initial factors. The lemma gives a
retraction and does not require that the pieces split
as an orthogonal direct sum.

\subsection{Specialization of a correspondence}
\begin{proof}[Proof of Theorem~\ref{products10}]
We reduce to a curve, resolve the middle products and
compute the special fibre of the composite.

\paragraph{The trait.}
Extend the ground field to the algebraically closed residue
field of the designated geometric point if necessary. The
base stays integral and the geometric generic identity
persists by extension of scalars using compatible embeddings
of the function fields. We may thus work at a rational
closed point $b$. All the generic data, including the
finitely many rational equivalences, descend to a finite
extension of $k(B)$ by the direct limit description of
Chow groups. Normalize a nonempty affine open of $B$ in
that extension. This gives a finite surjection, and over a
smaller open $U$ the normalization is smooth over $k$
since $k$ is perfect. The curves and the identity spread
out over this normalization after shrinking again.
Indeed the defining equations and cycles extend by finite
presentation and closures, smoothness can be imposed by
openness and properness, and the equality spreads by the
same direct limit. Remove downstairs the images of the
discarded closed subsets. In positive characteristic the
finite map need not be \'etale. We will never divide by
its degree.

If $\dim B=0$ the assertion is immediate. Otherwise take
an integral curve in $B$ through $b$ meeting $U$, using
local hyperplane sections with tangent direction outside
the tangent cone of the complement if $b\notin U$.
Normalize the curve, then normalize it in a field factor
of the reduced generic pullback of the finite cover.
Choose a point over $b$. This gives a smooth pointed
curve $(T,0)$ whose generic point maps to the good
parameter space. The Chow equality pulls back on a
nonempty open by refined pullback. Indeed the source and
target parameter spaces there are smooth and the families
used in the compositions are smooth over the parameter
space, so the relevant squares are Tor-independent.
Proper pushforward and products commute with this pullback.
We may make further finite extensions of the pointed curve
without changing either prescribed outer fibre.

\paragraph{The middle models.}
Use semistable reduction for each of the finitely many
curves, successively, over the discrete valuation ring
of $T$ at $0$. See
\href{https://stacks.math.columbia.edu/tag/0CDM}{Stacks
Project, Theorem 55.18.1}. As in the proof of
Theorem~\ref{retractspecial9}, the node after ramification
of index $l$ has equation $xy=s^l$ up to a unit, with $s$
a parameter on the new base. The successive point blowups
described there give a regular model with reduced crossing
fibres in any characteristic. A final ramification of index
two and this same resolution separate the branches of each
self-node. Purely inseparable base change is allowed here.
All models spread over an open of the normalized curve
containing the chosen point by finite presentation.
Apply Corollary~\ref{strata10} to every product. For $n_j=0$
use $T$ itself as the middle model.

Each component curve in position $i$ has genus at most
the original genus. In fact for a connected reduced nodal
special curve with smooth components $D_\mu$ and dual
graph $\Gamma$, normalization and the exact sequence
identifying the two values at each node give
\[
   g(C_{ji})=\sum_\mu g(D_\mu)+\dim H^1(\Gamma,\Q).
\]
Here the genus on the left is the arithmetic genus of the
special curve by flatness. Connectedness follows from
Stein factorization over the normal base and geometric
connectedness of the generic curve.

\paragraph{The fibre calculation.}
For one term suppress $j$ and write $n=n_j$, $a=a_j$,
$\mathcal Y$ for the resulting model of the middle product,
and $\mathcal X_T,\mathcal Z_T$ for the outer families.
Choose cycle closures $A,B'$ of $\alpha_j,\beta_j$ on
the respective pair products. On
\[
 \mathcal D=\mathcal X_T\times_T\mathcal Y\times_T\mathcal Z_T,
 \qquad \mathcal W=\mathcal X_T\times_T\mathcal Z_T
\]
use the projections to form
\[
 R_j=(\operatorname{pr}_{13})_*
 \big((\operatorname{pr}_{12}^*A\cdot\operatorname{pr}_{23}^*B')
            \cap[\mathcal D]\big)\in\CH^c(\mathcal W).
\]
All these total spaces are smooth over $k$, since the
products involving $\mathcal Y$ are smooth over its smooth
total space. The projection to $\mathcal W$ is proper of
relative dimension $n$, and $a+(c+n-a)-n=c$. The difference
$P_T-\sum_jR_j$ vanishes generically. After shrinking about
$0$ it is pushed forward from the special fibre by
localization. Refined restriction kills it by self-intersection
since the normal line is trivial on the fibre.

For each $\mathcal Y$ write its special components as $E$.
Refined Gysin for $0\hookrightarrow T$ commutes with
proper pushforward and operational classes
\cite[Chapters 6 and 17]{Ful}. As $\mathcal D$ is flat and
the middle fibre is reduced, its fibre cycle is precisely
$\sum_E[X_0\times E\times Z_0]$. Thus
\[
          (R_j)_0=\sum_E B'_E\circ A_E,
\]
where restrictions are operational pullbacks to the smooth
products $X_0\times E$ and $E\times Z_0$. This time the
multiplicities are all one. For two nodal factors our model
blows up a component, whereas Theorem~\ref{retractspecial9}
blows up the singular point. The latter operation explains
the multiplicity-two quadric in that proof.

Finally insert Lemma~\ref{diagonal10} at the middle of
each term. If $\Delta_E=\sum_l V_l\circ U_l$ through products
of $n$ curves with both codimensions $n$, the summands become
\[
              (B'_E\circ V_l)\circ(U_l\circ A_E).
\]
The right and left codimensions are $a$ and $c+n-a$
respectively. The middle curves are the indicated components
and projective lines. The genus bound and the theorem follow.
\end{proof}

\paragraph{A criterion for other middle varieties.}
The same argument applies on the pointed curve if a middle
variety admits, after finite extension, a regular projective
flat model whose special components are smooth and have
the filtrations of Lemma~\ref{diagonal10}. For a component
of multiplicity $m_E$ use the single factor $m_E$ in the
fibre calculation. In particular if the $F_i$ are all of
abelian type then so are these intermediate motives.
More generally, given strictly semistable models for several
factors of a middle product, suppose every connected component of
every closed intersection of special components has a
motive of abelian type. In Lemma~\ref{stair10} the old open
strata are open in those smooth projective intersections.
Iterating the lemma builds each new open stratum as line
bundle complements over an open in a product of these
intersections. Lemma~\ref{diagonal10} therefore still
applies with such products for $F_i$. This formulation
requires the specified models. It does not assert that
their existence follows from a cohomological splitting.

\subsection{Consequences in rational Chow motives}
Use the convention in which a map $h(X)\to h(Y)(u)$ has
codimension $\dim X+u$ on $X\times Y$ and
$\Lef=\mathbf 1(-1)$. A motive of abelian type is a
summand of a finite sum of motives of products of curves
with arbitrary Tate twists, equivalently a member of
the thick rigid tensor subcategory generated by abelian
varieties. See C.~Vial,
\href{https://arxiv.org/abs/1112.1080}{\emph{Remarks on
motives of abelian type}}, introduction and \S1.1. Vial's
field-extension argument concerns a fixed motive. Here
the outer motive can vary with the smooth family and
the middle factors can have bad reduction.

\begin{corollary}\label{abelspecial10}
Let $\mathcal X\to B$ be as in Theorem~\ref{products10}
and let $P$ be a relative Chow projector. If
$(X_{\bar\eta},P_{\bar\eta})$ is of abelian type then so is
$(X_b,P_b)$ at every geometric point. In particular these
specializations are Kimura finite-dimensional. If a generic
retraction uses twists $u_j$ and products of lengths $n_j$,
one can retain the same pairs $(n_j,u_j)$, with repetitions.
\end{corollary}
\begin{proof}
Write the generic identity of the summand as a sum of
composites from and to $h(X_{\bar\eta})$ by including the
projector on both sides. Apply the theorem with
$c=d$, $a_j=d+u_j$. The second codimension is $n_j-u_j$.
Compress the resulting specialized maps by $P_b$ on the
outer sides. Their column and row compose to $P_b^3=P_b$.
This gives the required retraction. Use finite-dimensionality
of curves and stability under direct sum, tensor product,
Tate twist and direct summand \cite{Kim}.
\end{proof}

\paragraph{The weaker hypothesis of finite-dimensionality.}
Finite-dimensionality by itself also specializes in this
situation. To see the distinction, suppose only that over
the geometric generic point the projector splits as
$P=P_++P_-$ with orthogonal idempotents satisfying
\[
       \bigwedge^{a+1}P_+=0,\qquad
       \operatorname{Sym}^{b+1}P_-=0 .
\]
Here the two expressions mean the signed and unsigned
averages of the permutations composed with the indicated
tensor powers of the projector. The letters $a,b$ in this
paragraph denote nonnegative integers. Take the same
pointed curve reduction with this finite list of Chow
equalities and choose closures of $P_+,P_-$. Differences
between the two sides of each equality for these closures
restrict to zero by localization and self-intersection
as above. Since the outer family is smooth, refined
restriction commutes with all permutations, products and
compositions. We obtain the same two bounds on the special
fibre without ever assuming abelian type. This argument
alone does not produce middle curves.

\begin{corollary}\label{countable10}
Fix a set of allowed pairs $(n,u)$ of product length and
twist, with repetitions allowed and no bound on the number
of summands. One can also impose upper bounds on the individual
genera for each allowed term. The geometric locus where
$(X_b,P_b)$ has such a retraction is a countable union of
closed subvarieties of $B$. In particular, over an uncountable
algebraically closed field it suffices to have such a retraction
at very general points to obtain one at every geometric point.
\end{corollary}
\begin{proof}
Choose a countable algebraically closed subfield $k_0$ of
definition of the families, the projector and its defining
equality. This is possible by finite presentation and the
direct limit description of Chow groups. Write $B_0'$ for
the descended base. It has only countably many integral
closed subvarieties $D$, by finite generation of ideals in
affine charts. Retain those for which the geometric generic
fibre has an allowed retraction. Every geometric point over
each such $D$ qualifies. Indeed, even if $D$ is singular,
one may apply the pointed-curve argument of
Theorem~\ref{products10} to the restriction from the smooth
ambient $B_0'$. Spread the identity over a finite cover of
a smooth dense open in $D$. A curve through the designated
point meeting this open exists by successive local hyperplane
sections cutting the dimension of both $D$ and its proper
closed complement, followed by normalization. Pull back the
outer projector from the original smooth base to that curve.
No Chow ring of the singular variety $D$ is needed.

Conversely take a qualifying geometric point and let $D$
be the reduced closure of its image in $B_0'$. It is a point
over an algebraically closed extension of $\overline{k_0(D)}$
after choosing an embedding. An allowed retraction of a
fixed variety over such an extension already exists over
the smaller algebraically closed field. Spread all curves,
maps and the equality over a smooth nonempty open of an
integral finite type model over that smaller field, keeping
the outer variety and projector constant. Specialize at
a rational closed point of this open. The middle curves
stay smooth and projective, so the same genera and twists
work. Hence this $D$ was retained. Taking the base changes
of the retained subvarieties gives exactly the asserted locus.
Finally an irreducible variety over an uncountable algebraically
closed field is not a countable union of proper closed
subvarieties. This proves the very general assertion.
\end{proof}

\paragraph{What happens to pure degree-one factors?}
Over $\CC$ suppose the specialized summand is concentrated
in cohomological degree $w$. Decompose each new curve with
a point into $\mathbf1$, $h^1$ and $\Lef$. From the term
$(n_j,u_j)$ one need only keep pieces with $l$ degree-one
factors and $p$ Lefschetz factors satisfying
\[
       l+p\le n_j,\qquad l+2p=w+2u_j.
\]
Indeed the correspondence to the product raises degree by
$2u_j$. After compression by the outer projector every
discarded composite is zero on realization. If the retained
composite is $R$, then $N=P_b-R$ is numerically trivial
on the finite-dimensional summand, hence $N^v=0$ for some
$v$ by Kimura nilpotence. Multiplying the retained row by
$\sum_{i=0}^{v-1}N^i$, with $N^0=P_b$ on the summand,
restores the identity. For an untwisted degree-$n$ summand
with middle length $n$, the possible replacements have
$l=n-2p$.

One cannot in general insist on retaining only the original
number of $h^1$ factors from the component curves. For example
take the elliptic curve $C$ with affine equation
$y^2=x(x-1)(x-t)$ near $t=0$. The special cubic is rational
with one node. Locally over $\CC$ one can divide $y$ by a
square root of $x-1$ and complete the square in $x-t/2$,
obtaining $uv=t^2$ up to a nonzero constant. Resolving
the node gives the rational normalization and a rational
exceptional curve, so every component is rational. The generic tensor
$h^1(C)\otimes h^1(C)$ contains $\Lef$ via the alternating
pairing and its inverse. Concretely the middle diagonal
$\Delta_C-[o\times C]-[C\times o]$ has self-intersection
$-2$ by the tangent bundle formula and the two fibre classes.
Its transpose scaled by $-1/2$ splits the corresponding
Lefschetz line. This line extends as the constant top
summand of a projective line, whereas every $h^1$ of
the special rational components vanishes. The allowed
Tate terms account for this loss.

\paragraph{Limits and questions.}
The results above concern a Chow identity over a geometric
generic point. A splitting of a variation of Hodge
structures alone supplies no such identity. In particular
these arguments do not supply the initial map in (C).
A different argument is needed if no smooth total
space over a field is available. We give it next.

\subsection{Over a discrete valuation ring, including mixed characteristic}
\label{mixedcase10}
One can retain the precise length and twist bounds over a
trait with rational coefficients. A smooth total space over
a field was used above to form a product of two cycles
\emph{before} specializing. In mixed characteristic we will
instead tensor finite locally free resolutions on regular
schemes. All Chern character and Riemann--Roch calculations
will be on the two smooth fibres, over fields.

\begin{theorem}\label{mixed10}
Let $R$ be a complete discrete valuation ring with fraction
field $K$ and algebraically closed residue field $k$ of any
characteristic. Let $\mathcal X,\mathcal Z$ be smooth projective
over $R$. Suppose a class $P_{\bar K}$ in
$\CH^c(X_{\bar K}\times Z_{\bar K})_{\Q}$ factors as in
Theorem~\ref{products10}. After a finite extension defining
the data, its specialization to $k$ has the asserted
factorization with the same lengths, codimensions and genus
bounds. In particular the reduction of a relative projector
of abelian type on the geometric generic fibre is of abelian
type. The same conclusion holds for geometric fibres of
smooth projective families over a discrete valuation ring
after passage to a complete trait with algebraically closed
residue field.
\end{theorem}

For the geometric assertion one can first enlarge any given
residue field to its algebraic closure without changing the
uniformizer. Adjoin the chosen algebraic elements successively,
lifting a monic irreducible polynomial at each step. The
quotient by a monic lift is finite free over the preceding
ring, is a domain by irreducibility of the reduction, and is
local with maximal ideal generated by the old uniformizer
since its reduction is a field. Thus it is again a discrete
valuation ring. The same holds at a directed union since
every nonzero element is a power of that uniformizer times a
unit. Complete at the end. This argument includes purely
inseparable residue extensions. A strict henselization alone
would in general give only separable closure. Compatible
embeddings of algebraic closures of the fraction fields
transport a geometric generic factorization to this trait.

A finite extension of the complete field may be used
throughout. It causes no change in the special fibre of
the two outer smooth models. For a class already defined
over $R$ the specialization in the statement is simply
its refined fibre restriction. More generally the
specialization of a horizontal integral cycle is the
fundamental cycle of the special fibre of its closure.
The closure is flat over the trait and stays flat after
ramified base change, so this prescription commutes with
further finite extensions, taking generic cycles with their
multiplicities. Equivalently use the usual specialization
homomorphism of \cite[Chapter 20]{Ful}.

\paragraph{Regular product models.}
Use the semistable reduction theorem for the curves over
a common finite extension. Separate self-nodes as in the
proof of Theorem~\ref{products10}. For clarity we verify why
the local product calculation remains valid here. At a
closed point with residue field $k$ and parameter $\pi$
of $R$, the completed local equation of a regular strict
model of depth $r$ is
\[
  R[[x_1,\ldots,x_r,z_1,\ldots,z_h]]/
                      (x_1\cdots x_r-\pi).
\]
Indeed after multiplying one equation by a unit the factors
of $\pi$ are part of a regular parameter system, completed
by the $z_i$. The induced map of complete rings is surjective
by successive approximation in the maximal ideal and the
identity on residue fields. Its source is regular of the
target dimension, hence it is an isomorphism. For a product
use the two equations with the same $\pi$ and independent
lists of variables.

In an intermediate chart there are two disjoint remaining
lists with products $L,M$. Write $W$ for the product of the
coordinates already separated (initially $W=1$). The ring
has equations
\[
                   L-M=0,\qquad \pi-WL=0 .
\]
The binomial quotient over $R$ is a domain, by primitivity
and linearity in a list variable, and its reduction modulo
$\pi$ is a domain by the same argument. The monomial $WL$
has nonzero reduction there. If $\pi f=(\pi-WL)g$ in
the binomial quotient, reduction gives $g=\pi h$ and
cancellation gives $f=(\pi-WL)h$. Thus $\pi$ is regular on
the chart. Each factor of $WL=WM=\pi$ is regular there
as well. Substituting $x_1=y_1z$ and cancelling $y_1$
gives the next chart, with $y_1$ added to $W$.
It injects into its localization at $y_1$ by the argument
just given, so the calculation gives the blowup ring itself.
The other chart interchanges the lists. Setting one remaining
factor from each list equal to zero leaves a polynomial
ring over $k$, so closing from the locus where the separated
coordinate is invertible gives the same pair ideals as
in Lemma~\ref{stair10}. These polynomial chart computations
pull back by flat completion of the initial local ring,
since forming the Rees algebra and taking the closure from a
principal open commute with flat base change.
When one list has length one, eliminate that variable.
The remaining equation is a product of distinct coordinates
equal to $\pi$. At a closed special point its local ring
is regular, by absorbing the unit factors and counting
generators of the maximal ideal. The strata are the same
coordinate strata over $k$ as before. The changes of local
component equations are multiplication by units, so the
stratum bundles and the filtration in
Corollary~\ref{strata10} apply without change. In particular
each model $\mathcal Y$ is regular, projective and flat over
$R$ with reduced strict normal crossings special fibre.

\paragraph{Specializing a leading cycle.}
For a flat projective model $\mathcal V$ write $V_\eta,V_s$
for its generic and special fibres. Let $G_0$ denote the
Grothendieck group of coherent sheaves, using alternating
sums for bounded complexes. We tensor with $\Q$ in the
rest of this argument. The map
\[
 {\rm sp}_G:G_0(V_\eta)\longrightarrow G_0(V_s),\qquad
       \xi\longmapsto [Li_s^*\widetilde\xi]
\]
uses any lift to $G_0(\mathcal V)$ and the derived restriction
for $i_s:V_s\hookrightarrow\mathcal V$. Indeed localization
gives a lift, and the difference of two lifts comes from
$G_0(V_s)$. On a sheaf supported scheme-theoretically on
$V_s$ the two-term resolution by multiplication by $\pi$
gives the same sheaf in degrees $-1,0$, hence zero in
$G_0$. This proves independence.

Suppose the two fibres are smooth and equidimensional of
the same dimension. Write $F^aG_0$ for the subgroup generated
by sheaves supported in codimension at least $a$. On either
fibre we have
\[
 {\rm gr}_F^a G_0 \xrightarrow[\sim]{\ {\rm ch}_a\ }\CH^a_\Q,
       \qquad [\mathcal O_V]\longmapsto [V]
       \quad(\operatorname{codim}V=a).
\]
Here $\mathrm{ch}_i$ is the codimension $i$ component of the Chern
character. Recall the argument. D\'evissage gives generators
by structure sheaves of integral subschemes. Sending cycles
to these sheaves modulo $F^{a+1}$ kills principal divisors
by the divisor exact sequences, passing to normalizations
and pushing forward for a singular support. The leading
term formula for a structure sheaf gives zero below $a$
and its fundamental cycle in degree $a$
\cite[Chapters 15 and 18]{Ful}. Thus the two maps are
inverses. In particular vanishing of $\mathrm{ch}_i$ for
$i<a$ implies membership in $F^a$ by induction on $i$.
For a horizontal closure of a generator, $\pi$ is regular
on its structure sheaf. Restriction is the structure sheaf
of the special fibre, whose components have the expected
dimension by flatness and the dimension formula over a
complete trait. Its leading cycle uses the local lengths.
Consequently $\mathrm{sp}_G$ preserves the filtration and
\[
 {\rm ch}_a({\rm sp}_G\xi)
  ={\rm sp}_{\CH}({\rm ch}_a(\xi)),\qquad \xi\in F^a.
\]
Only smooth varieties over the two fields have been used to
identify graded groups.

\paragraph{Tensoring on a regular model.}
Fix a summand in Theorem~\ref{mixed10} with lengths and
codimensions $n,a,b$ so that $a+b=n+c$. Write
$\mathcal D=\mathcal X\times_R\mathcal Y\times_R\mathcal Z$,
$\mathcal W=\mathcal X\times_R\mathcal Z$ and $p_{ij}$
for the projections from $\mathcal D$ to two of its factors.
Represent $\alpha,\beta$ by cycles over the enlarged $K$
and replace each integral subvariety by the structure sheaf
of its closure with the same rational coefficient. Call the
two resulting classes $A,B'$ on the respective pair products.
These products and $\mathcal D$ are smooth over the regular
scheme $\mathcal Y$, hence regular. All coherent sheaves on
them are perfect, that is, locally represented by bounded
complexes of finite rank vector bundles. Set
\[
  C=Lp_{12}^*A\otimes^{\mathbf L}Lp_{23}^*B',
       \qquad \xi=Rp_{13*}C\in G_0(\mathcal W).
\]
Here derived operations on classes are taken additively.
On the generic fibre Grothendieck--Riemann--Roch for the
projection multiplies the Chern character of $C_\eta$
by the Todd class of the middle tangent bundle and pushes
forward \cite[Chapter 15]{Ful}. Each input character starts
in degree $a$ or $b$ with term $\alpha$ or $\beta$.
The Todd class starts with $1$ and pushforward lowers
codimension by $n$. Hence
\[
    \xi_\eta\in F^c,\qquad
    \mathrm{ch}_c(\xi_\eta)=\beta\circ\alpha.
\]

\paragraph{Why multiple intersections do not contribute.}
Derived restriction of $\xi$ to $s$ equals the pushforward
of the derived restriction of $C$. This is derived base change
in a Tor-independent square. The projection is flat and
proper and the input perfect. Explicitly, over each affine
open of $\mathcal W$ one can use an affine \v Cech cover
of the inverse image and a vector bundle resolution. All
terms are flat over the affine base by flatness of the
projection, so tensoring with its quotient by $\pi$ computes
both complexes. Global resolutions exist here by projectivity
over an affine trait and regularity.

Index the components of $\mathcal Y_s$ by $i$. For a
nonempty index set $I$ let $E_I$ be their intersection.
In $G_0(\mathcal Y_s)$, with closed pushforwards understood,
\[
    [\mathcal O_{\mathcal Y_s}]
        =\sum_{\varnothing\ne I}(-1)^{|I|-1}
                           [\mathcal O_{E_I}].
\]
Indeed, add one component at a time using the exact sequence
for a union of two closed subschemes. Its intersection with
the previous union has the expected reduced union structure
by the coordinate equations. Pull this formula to
$\mathcal D_s$ by flatness, tensor with the restricted perfect
complex and apply the projection formula. On a nonempty
$E_I$ denote the two derived restrictions by $A_I,B'_I$.
The resulting summand on $\mathcal W_s$ is the convolution
of these two classes over $E_I$ with the indicated sign.

For $I=\{i\}$ each horizontal closure restricts without
higher Tor. Its coordinate ring is a domain and a local
equation of the vertical Cartier component is nonzero there.
Each nonempty intersection has the original codimension
in the component, by the dimension formula. Thus the Chern
characters on the two smooth pair products begin in degrees
at least $a$ and $b$. For larger $I$, restrict first to
any such $i$ and then to $E_I$. Pullback of perfect complexes
between smooth $k$-schemes commutes with the Chern character
in the graded Chow ring. The same lower bounds therefore
hold even for excess intersection. As
$\dim E_I=n-|I|+1$, Riemann--Roch over $k$ puts the first
possible contribution in degree
\[
               a+b-\dim E_I=c+|I|-1.
\]
Only single components survive in degree $c$. Combining
this with leading-cycle specialization gives
\[
 {\rm sp}_{\CH}(\beta\circ\alpha)
     =\sum_i\mathrm{ch}_b(B'_{\{i\}})
                   \circ\mathrm{ch}_a(A_{\{i\}}).
\]
Insert Lemma~\ref{diagonal10} at each $E_i$, just as in
the equicharacteristic proof. Summing over the original
terms proves the assertion. For a relative projector,
restriction preserves its identity by compatibility of
specialization with products on smooth models and proper
pushforward. The summand assertion follows as in
Corollary~\ref{abelspecial10}. \hfill$\square$

\paragraph{Scope and open questions.}
For example a smooth projective K3 model over such a trait
whose generic Chow motive is of abelian type has special
Chow motive of abelian type, hence finite-dimensional
over $k$. This conclusion requires the generic Chow
factorization. It does not establish (C), algebraicity of
a prescribed Hodge tensor, or the Tate conjecture for all
powers in the residue characteristic. For arbitrary correspondences
can one bound the number of terms independently of the model?
For projectors we give a bound below. When can a fixed auxiliary
abelian variety be retained up to isogeny? The leading-cycle argument
is rational. The next three subsections first bound its
possible integral error, then remove it by a geometric argument.
They can be read independently of the cohomological bound
for projectors.

\subsection{Integral bounds on a prescribed middle model}
\label{fixedmodel10}

We give an independent arithmetic check which already
suffices for surface projectors. The stronger identity of
Theorem~\ref{fixedthm10} will remove the factorial restriction
by a different construction.

Keep the original strictly semistable model $\mathcal Y$
of relative dimension $n$ and the actual horizontal
closures. Assume mixed characteristic $(0,p)$ in
Theorem~\ref{mixed10}. For integral horizontal subvarieties
$A\subset\mathcal X\times_R\mathcal Y$ and
$B\subset\mathcal Y\times_R\mathcal Z$ of codimensions
$a,b$, put $c=a+b-n\ge0$. Write $A_i,B_i$ for the
Cartier restrictions as cycles to the pair products with
the special component $E_i$. Define
\[
 \epsilon=\mathrm{sp}_{\CH}([B_\eta]\circ[A_\eta])
                  -\sum_i[B_i]\circ[A_i]
       \quad\text{in }\CH^c(X_s\times Z_s).
\]
Let $M(0)=1$, $M(j)=(j-1)!$ for $j\ge1$.

\begin{proposition}\label{fixedbound10}
On this model $\epsilon$ is killed by a power of $p$
and by each of $M(a),M(b),M(c)$. In particular it is zero
if $\min(a,b,c)\le p$. For a projector on a surface the
conclusion holds in every mixed characteristic, regardless
of the lengths or twists of the middle terms.
\end{proposition}
\begin{proof}
\par\noindent\textbf{An operational calculation.}\enspace
Suppose an integral operational class $T$ of codimension
$a$ on $\mathcal X\times_R\mathcal Y$ takes the fundamental
class to $m[A]$. Its generic restriction acts by $m[A_\eta]$
and its restriction to $X_s\times E_i$ acts by $m[A_i]$.
Indeed evaluate on the fundamental classes by flat
restriction and Cartier Gysin respectively. On smooth
varieties over fields these evaluations determine the
action by the graph description of the intersection product
\cite[Chapter 17]{Ful}.

Pull back $T$ to the triple product, cap with the flat
pullback of $[B]$, and project to the outer pair.
Specialization commutes with this calculation. In detail,
the refined restriction of $[B]$ is the sum of the
pushforwards of $[B_i]$, since the local parameter of the
trait is a product of local component equations and is
nonzero on $B$. The operational action commutes with that
restriction and each closed pushforward. This proves
$m\epsilon=0$. Exchanging the two inputs by transposition
gives the same test for $B$.

Take a projective regular alteration of $A$ of degree
$p^u$, using M.~Temkin, \emph{Tame distillation and
desingularization by $p$-alterations}, Ann. of Math.
\textbf{186} (2017), Theorem~4.3.1(ii), with the prime
set $\{p\}$ over the excellent trait. The trait is
universally resolvable by normalization in dimension one.
The composite $f$ of the alteration with the inclusion
of $A$ is a projective local complete intersection morphism.
Indeed embed its regular source in a projective space
over the regular target. The immersion is regular since
both schemes are regular. The operation $f_*f^!$, using
flat pullback to the projective space followed by the
refined Gysin of that immersion and proper pushforward
after any base change, is operational by the commutation
formulas \cite[Chapters 6, 17 and 20]{Ful}. Its value
on the fundamental class is $p^u[A]$.

Next take $T=c_a(\mathcal O_A)$ from a finite vector
bundle resolution for $a>0$. We use only the fibre
values of this operation in the calculation above.
All single-component restrictions are Tor-independent
for the sheaf, since the Cartier equation is a
nonzerodivisor on $A$. The leading Chern class on each
smooth fibre product therefore gives the corresponding
cycle times $(-1)^{a-1}M(a)$ by Riemann--Roch without
denominators \cite[Example 15.3.6]{Ful}. For $a=0$ use
the locally constant rank of $\mathcal O_A$ on the regular
pair product. This gives $M(a)\epsilon=0$, and transposition
gives $M(b)\epsilon=0$.

\par\noindent\textbf{The output codimension.}\enspace
For a smooth projective variety over either field use the
integral surjection
\[
 \phi_j:\CH^j\longrightarrow \mathrm{gr}_F^j G_0,\qquad
          [V]\longmapsto [\mathcal O_V]\bmod F^{j+1}.
\]
It respects products and its kernel is killed by $M(j)$,
by SGA~6, Expos\'e XIV, \S4.1--4.2 and
\cite[Example 15.3.6]{Ful}. In degree zero use ranks.
Both fields are perfect and infinite here. We recall
the compatibility checks needed for the support filtration.
\begin{enumerate}
\item Proper pushforward respects the dimension filtration
and on graded generators gives the generic degree when
dimensions agree and zero when the image has smaller
dimension. Indeed higher direct images vanish at the
generic point of a generically finite image, and the
rank of the direct image there is that degree.
Flat projections act by ordinary pullback on graded cycles.
\item Derived restriction from a pair product over $E_i$
to one over a smooth intersection $E_I$ preserves the
codimension filtration. Move the leading cycle to meet the
smooth subvariety properly by the Chow moving lemma over
the field. Its structure sheaf then restricts to a complex
supported in the required codimension. The difference from
the original class belongs to the next step by the
definition of $\phi_j$. Repeat on that difference, ending
beyond the dimension. No moving lemma on the trait is needed.
\item The map $\mathrm{sp}_G$ on the outer pair preserves
the filtration integrally and
$\mathrm{gr}(\mathrm{sp}_G)\phi=\phi\,\mathrm{sp}_{\CH}$.
The horizontal closure calculation in
\S\ref{mixedcase10} proves this on generators, including
the special lengths.
\end{enumerate}
Repeat the derived tensor and projection of
\S\ref{mixedcase10} before tensoring with $\mathbb Q$.
The generic output belongs to $F^c$ by multiplicativity
and projection and has graded image
$\phi_c([B_\eta]\circ[A_\eta])$. Derived base change and
the alternating formula for the reduced special union
are integral identities. The term for $I$ belongs to
$F^{a+b-\dim E_I}=F^{c+|I|-1}$ by the restriction check.
Only singletons remain in degree $c$, where the graded
image is $\sum_i\phi_c([B_i]\circ[A_i])$. Thus
$\phi_c(\epsilon)=0$ and $M(c)\epsilon=0$.
If some index is at most $p$ its factorial bound is
prime to $p$, so B\'ezout gives zero. In particular
$c=2$ gives $M(2)=1$ directly.
\end{proof}

\subsection{Integral specialization after adapting the middle model}
\label{integralcase10}

We now allow a further ramification and a subdivision of the
middle model, chosen \emph{after} choosing cycle representatives.
This distinction matters. In the chart $xy=\pi$, the
horizontal subscheme $x=y$ has zero-dimensional generic
fibre and meets the depth-two stratum. The expected bound
there would be $-1$. Thus a dimension estimate sufficient for
an integral proof may fail on a prescribed model.

\begin{theorem}\label{integral10}
In Theorem~\ref{mixed10} the assertion on existence of
a factorization holds with integral coefficients, in every
residue characteristic. More generally it holds with coefficients
in any fixed commutative ring, by extending the cycle operations
by linearity. The middle lengths, both correspondence
codimensions and the individual genus bounds are preserved.
\end{theorem}

Here is the argument. We make the two horizontal closures
meet all open strata in the expected dimension or less.
On an ordered resolution of the self-product the diagonal
then computes exactly the convolution on matching components.
Alterations will be used only to bound dimensions of images.
We never divide a cycle by an alteration degree.

\par\noindent\textbf{Two inputs.}\enspace
We use the following forms of the alteration and subdivision
theorems.
\begin{enumerate}
\item An integral projective flat scheme over a complete
discrete valuation ring has a projective surjection from a
regular integral scheme, generically finite, with the support
of the special fibre a strict normal crossings divisor.
Multiplicities are allowed. Apply M.~Temkin,
\href{https://doi.org/10.4007/annals.2017.186.1.3}{\emph{Tame
distillation and desingularization by $p$-alterations}},
Ann. of Math. \textbf{186} (2017), Theorem~4.3.1(ii),
with the closed fibre as boundary. The trait is excellent
and universally resolvable in the sense of \S4.1.4,
since normalizing a one-dimensional alteration gives a
regular curve with reduced boundary a union of points.
Take the component dominating the given scheme.
The reduced inverse image of the closed fibre is a union
of components of the resulting normal crossings divisor.
One could also use the semistable alteration over a finite
extension in A.~J.~de Jong, \emph{Smoothness, semi-stability
and alterations}, Publ. Math. IHES \textbf{83} (1996),
Theorem~6.5.
\item A finite rational polyhedral subdivision of a standard
simplex defined by a rational hyperplane arrangement has,
after integral dilation, a coherent refinement into unimodular
simplices in the lattice of the dilated affine span. This
is the polyhedral subdivision theorem of G.~Kempf,
F.~Knudsen, D.~Mumford and B.~Saint-Donat,
\href{https://doi.org/10.1007/BFb0070318}{\emph{Toroidal
Embeddings I}}, LNM 339 (1973), Chapter III, \S4,
Theorem~4.1. Clear denominators of the vertices first.
The arrangement itself is coherent, using the negative sum
of absolute values of the defining affine forms. To make
a relatively coherent refinement coherent on the whole
simplex add a sufficiently large multiple of that first
concave function to the refining function. This works by
checking the finitely many bends at walls.
\end{enumerate}

\begin{lemma}\label{adapt10}
Let $\mathcal Y/R$ be a projective strictly semistable
model, with the local equations used in
\S\ref{mixedcase10}. For finitely many integral horizontal
closed subschemes $A\subset\mathcal U\times_R\mathcal Y$
with $\mathcal U/R$ smooth projective, possibly different
for different $A$, write $d_A=\dim A_\eta$. There is a
finite ramification and a projective strictly semistable
modification $\mathcal Y'$ of the base change, identical
on the generic fibre, with the following properties.
\begin{enumerate}
\item The closure $A'$ of the base-changed generic support
meets the inverse image of every open stratum of depth $r$
in dimension at most $d_A+1-r$.
\item Each new open stratum is a split torus bundle over
an old open stratum, with changes of coordinates given by
multiplication by units on the base. If the old strata
are already towers of the form in Corollary~\ref{strata10},
the new components therefore have filtrations of that form.
\end{enumerate}
\end{lemma}
\begin{proof}
\par\noindent\textbf{The finite list of polytopes.}\enspace
Index all the special components of $\mathcal Y$ by
$1,\ldots,m$. Use the simplex
$\Delta=\{v\in\mathbb R_{\ge0}^m:\sum v_i=1\}$.
A stratum has its coordinate face, with zero entries
for components absent there. Repeated faces from disconnected
intersections can use the same subdivision.

For each $A$ choose the regular alteration $V\to A$
above. At an open stratum of $V$ on $l$ components use
local equations $z_j$ of those components. Write $x_i$
for local equations of the components of $\mathcal Y$,
setting absent equations equal to one and arranging
$\prod_i x_i=\pi$. Under the composite map $V\to\mathcal Y$
we have
\[
   x_i=\epsilon_i\prod_{j=1}^{l}z_j^{m_{ij}},\qquad
   \pi=\epsilon\prod_{j=1}^l z_j^{e_j},\qquad
   \sum_i m_{ij}=e_j>0 .
\]
Indeed each $x_i$ divides $\pi$ and the local rings are
factorial. The $\epsilon_i,\epsilon$ are units. Exponents
are orders along the labelled divisors and are locally
constant on the stratum. Record the convex hull of the
columns $(m_{ij}/e_j)_i$. There are finitely many such
polytopes. Choose a rational hyperplane arrangement cutting
out all of them as unions of cells, including equations of
their affine spans. Apply the subdivision theorem to get
a coherent unimodular triangulation of $D\Delta$ refining
all the dilated polytopes. Use the extension $\pi=t^D$
of discrete valuation rings, with $t$ a uniformizer.
The Eisenstein extension is allowed also in positive
characteristic.

\par\noindent\textbf{Realizing the subdivision.}\enspace
We give details over the trait to avoid any assumption of
a coefficient field. Choose a concave function defining the
triangulation. After multiplication by an integer and
addition of one common affine function its affine pieces
are $\langle b,v\rangle$ with $b\in\mathbb Z_{\ge0}^m$.
Indeed a constant on $D\Delta$ is a multiple of
$\sum v_i$, and a common large multiple clears negative
entries. The function is the minimum of these forms.
Blow up the ideal generated locally by the monomials $x^b$
for the pieces, and normalize. This is a global ideal since
each equation changes by a unit. Normalization is finite
by excellence. The construction is projective and trivial
over the generic point.

Here is the chart verification. Near a stratum incident
to $s$ old components restrict to their coordinate face,
retaining those $s$ indices. The local model, suppressing
smooth parameters, is
\[
        x_1\cdots x_s=t^D .
\]
Over the old trait the chosen local equations and
complementary parameters give an \'etale map to the
standard model near any closed special point, by the
isomorphism on complete local rings proved above.
Blowup and normalization commute with this \'etale
localization. The restricted lower envelope induces
the face triangulation. Any redundant monomial attaining
the minimum only on smaller faces needs no extra chart
after normalization. Indeed its exponent belongs to
the convex hull of the active exponents plus the positive
orthant, by separation against nonnegative linear forms.
Some power therefore lies in the corresponding power
of the ideal of active generators. The charts for the
active generators cover the blowup.

For a maximal simplex of this face with vertices
$v_1,\ldots,v_s$, choose an exponent $b$ minimal on it.
In the lattice
\[
 N=\{(v,k)\in\mathbb Z^s\times\mathbb Z:\ \sum v_i=Dk\}
\]
the vectors $(v_j,1)$ are a basis, since the differences
form a basis of the height-zero lattice. Denote the dual
Laurent monomials in $x_i,t$ by $u_j$. The normalized
chart is
\[
        \prod_{j=1}^s u_j=t,\qquad
        x_i=\prod_{j=1}^s u_j^{(v_j)_i}.
\]
To check this, the chart before normalization is generated
by $x_i,t$ and the ratios $x^{b'-b}$ inside the generic
torus. Nonnegativity of their pairings cuts out precisely
the cone on this simplex. Its dual cone is generated by
the exponents of the displayed generators of the original
chart, by polyhedral duality. Thus all those generators
are monomials in the $u_j$ with nonnegative powers, and
a positive power of each $u_j$ is in the original chart
by clearing denominators in the dual cone. The new chart
is integral over the old one, has the same generic torus
and is normal since $\prod u_j=t$ is regular. This proves
the description. The charts glue on their common faces by
inverting the coordinates outside the faces, as follows
also by inverting the ratios of the minimizing monomials.
A component is labelled locally by its vertex. These
labels agree on overlaps, so there are no self-crossings.

For a face with $r$ vertices meeting the relative interior
of the old face, the corresponding stratum has $r$ zero
coordinates and $s-r$ invertible parameters over that
old stratum. A change of the $x_i$ by units multiplies
each $u_j$ by a Laurent monomial in those units. On the
stratum these units come from the old stratum. Use one
fixed containing simplex for each face to read the
coordinates. This proves the bundle assertion. Filtering
by depth and separating the strata at each depth gives
the claimed filtration by the same argument as in
Corollary~\ref{strata10}.

\par\noindent\textbf{The dimension bound.}\enspace
Take the closure of the generic graph of the map from
$V$ after base change to $\mathcal U\times\mathcal Y'$,
over the extended trait. Its projection onto $A'$ is
surjective by properness, since it covers the generic
support. Use the graph with reduced structure, keeping
all horizontal components. Fix an old target stratum of
depth $s$, a new face of depth $r$ over it and a source
stratum of depth $l$. Let $M=(m_{ij})$ on the $s$
incident rows and put $h=\operatorname{rank} M$.

At any closed graph point on these strata, take a discrete
valuation centered there and generic on a horizontal
component. Such a valuation is obtained from a prime
divisor over the closed point on the normalized blowup
of its maximal ideal, or from normalization in dimension
one. Then
\[
 \left(\frac{\operatorname{ord}x_i}{\operatorname{ord}t}\right)_i
 =\sum_{j:\,u_j=0}
      \frac{\operatorname{ord}u_j}{\operatorname{ord}t}\,v_j
 =D\sum_{j=1}^l
      \frac{e_j\operatorname{ord}z_j}{\operatorname{ord}\pi}
                 \left(\frac{m_{ij}}{e_j}\right)_i .
\]
Zero coordinates here mean those vanishing at the centre.
The first expression as a convex combination lies in the
relative interior of the new face. The last lies in the
recorded dilated polytope. By compatibility of the
triangulation the entire new face lies in that polytope.
Consequently its $r$ vertices lie in the column span of $M$.

Fix now the point of the source stratum. On the target
torus of dimension $s-r$, each vector
$b\in\mathbb Z^s$ with $b^tM=0$ gives the equation
\[
                   x^b=\prod_i\epsilon_i^{b_i}.
\]
The left side is an invertible monomial in the nonzero
$u_j$, since its exponents vanish on all $r$ face vertices.
The right side is fixed at the source point. Equality
holds on the graph by extension from its generic locus.
These characters have rank $s-h$, since the $s$ vertices
of the containing maximal simplex are linearly independent
in $\mathbb Q^s$. Thus the fibre has dimension at most
$(s-r)-(s-h)=h-r$. This uses only the rank of characters,
also for a nonreduced kernel in positive characteristic.
The source stratum has dimension $d_A+1-l$, and $h\le l$.
The total dimension is at most $d_A+1-r$. The finitely
many stratum pairs cover the graph over the designated
new stratum, proving the required bound on its image.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{integral10}]
Work termwise, applying Lemma~\ref{adapt10} to the supports
on both sides together. Denote the adapted middle model
again by $\mathcal Y$, of relative dimension $n$, and
its components by $E_i$. Keep generic multiplicities
under base extension. It suffices by bilinearity to treat
horizontal integral closures $A$ in $\mathcal X\times_R
\mathcal Y$ and $B$ in $\mathcal Y\times_R\mathcal Z$
of codimensions $a,b$, with generic dimensions $d_A,d_B$.
Write $A_i,B_i$ for the cycles cut out by the respective
vertical Cartier components. Their classes are the refined
restrictions since the equations are nonzero on the
horizontal supports. Their top components meet the open
part of $E_i$ by the dimension bound at depth two.

\par\noindent\textbf{A regular lifted diagonal.}\enspace
Let $\mathcal H$ be the ordered resolution of
$\mathcal Y\times_R\mathcal Y$ in Lemma~\ref{stair10},
using the same order on both sides. Denote its components
by $H_{ij}$. The diagonal lifts to a closed immersion
$\delta:\mathcal Y\to\mathcal H$. In the coordinates
\eqref{path10} at depth $s$, take the path through
$(j,j)$ and $(j,j+1)$ for the eligible indices. Put
$u_{jj}=x_j$ and $u_{j,j+1}=1$, using the same equations
on the two copies. These formulas satisfy the two
projection identities. They give a lift locally by the
chart description, including in \'etale coordinates by
pulling the chart back to the actual pair of points.
The lifts agree on overlaps by separatedness and density
of the generic fibre. The lift is a section of the first
projection and is closed. It is a regular immersion of
codimension $n$ since source and target are regular.

It misses $H_{ij}$ for $i\ne j$ and pulls $H_{ii}$ back
scheme-theoretically to $E_i$. The square for $H_{ii}$
is Tor-independent since its Cartier equation restricts to
a nonzerodivisor. Thus the refined Gysin operation there
is that for the regular immersion
$\delta_i:E_i\to H_{ii}$. Under the natural map
$g_i:H_{ii}\to E_i\times E_i$ we have
$g_i\delta_i=\Delta_{E_i}$.

\par\noindent\textbf{Specializing the exterior product.}\enspace
Include the two outer factors in all maps, with identities
on them. Let $Q$ be the cycle closure on
$\mathcal X\times_R\mathcal H\times_R\mathcal Z$
of $[A_\eta]\times[B_\eta]$. We claim that on each
matched component the part of the special cycle is exactly
\[
               (1\times g_i\times1)^*([A_i]\times[B_i]).
\]
Here the brackets on cycles indicate their Chow classes.
We verify this with supports. Above a pair of old strata
of depths $r,s$, on a path stratum of depth $h$, the
inverse image of the two supports has dimension at most
\[
 (d_A+1-r)+(d_B+1-s)+(r+s-1-h)=d_A+d_B+1-h.
\]
This uses the torus rank in Lemma~\ref{stair10}. When
$h\ge2$ this is strictly below $d_A+d_B$. When $h=1$
both $r$ and $s$ are one. The resolution is an isomorphism
there and the special cycle is the exterior product of
the two Cartier restrictions, including multiplicities.
Indeed the product over the trait of the two flat closures
is flat, and on this open set its special fibre is the
product of the two special fibres over $k$. Thus no top
component is supported over a deeper stratum.

For the equality in Chow, pull back the exterior product
by the graph of $1\times g_i\times1$ using refined Gysin
between smooth varieties over $k$. This gives a class
on the inverse image of its support. It agrees there with
the cycle just computed on the depth-one open. The
complement in this support has dimension less than
$d_A+d_B$, so localization in that dimension makes the
agreement global. This proves the claim, including any
possible excess along the boundary.

\par\noindent\textbf{The convolution.}\enspace
Apply the refined Gysin of the lifted diagonal to $Q$
before specializing. On the generic fibre it computes the
intersection defining the composite before projection.
It commutes with refined restriction to the special fibre
by functoriality of refined Gysin operations
\cite[Chapters 6 and 20]{Ful}. Write $i_{\mathcal Y}$ and
$i_{\mathcal H}$ for the special fibre inclusions and
$\delta_s$ for the induced lift on these fibres. The square
is Tor-independent by flatness over the trait. Thus
$\delta_s$ is regular, and
\[
 i_{\mathcal Y}^!\delta^!
   =(\delta i_{\mathcal Y})^!
   =(i_{\mathcal H}\delta_s)^!
   =\delta_s^! i_{\mathcal H}^!.
\]
The same regular sequence restricts to the one for
$\delta_i$ on each matched component by the Cartier check
above. Apply compatibility with closed pushforward from
the components.
All unmatched components give zero. On the matched ones
the previous claim and functoriality of pullback on smooth
$k$-varieties give
\[
 \begin{aligned}
 (1\times\delta_i\times1)^*
 (1\times g_i\times1)^*([A_i]\times[B_i])
   &=(1\times\Delta_{E_i}\times1)^*([A_i]\times[B_i]).
 \end{aligned}
\]
Pushing to the outer pair, which commutes with refined
restriction, yields the integral identity
\[
       {\rm sp}_{\CH}([B_\eta]\circ[A_\eta])
                 =\sum_i[B_i]\circ[A_i].
\]
Indeed any extension of the generic composite computes
its specialization, since two extensions differ by a
vertical pushforward killed by self-intersection for the
principal fibre. Finally insert the integral diagonal of
Lemma~\ref{diagonal10} for each $E_i$. The added projective
lines fill precisely the missing curve positions as before.
This proves the theorem.
\end{proof}

The subdivision depends on the chosen supports. In particular
the count for the original staircase construction need not
bound this integral decomposition. No resolution of arbitrary
mixed-characteristic singularities by birational morphisms
is required.

The use of a refined model leaves a comparison to make with
the original components. We give it next.

\subsection{Removing the model dependence integrally}
\label{fixedexact10}
We can return to the original model. For the compatibility
of restrictions and the action of compatible tuples, compare
the prelog construction of B\"ohning, Graf von Bothmer and
van Garrel, discussed in \S\ref{prelog10}. Two facts are needed.
The refined restrictions of a total class agree on the
double intersections. A vertical change of a lift then has
zero total pairing with every second lift. We spell out the
argument because a componentwise product without this
compatibility would have no such invariance.

\begin{theorem}\label{fixedthm10}
Let $R$ be as in Theorem~\ref{mixed10}, and let
$\mathcal Y/R$ be \emph{any} projective strictly semistable
model of relative dimension $n$, with components $E_i$.
Let $\mathcal X,\mathcal Z$ be smooth projective over $R$.
For integral Chow correspondences $\alpha,\beta$ over the
fraction field through $Y_\eta$ of codimensions $a,b$,
choose arbitrary Chow lifts $A,B$ on the two relative pair
products. Write $A_i,B_i$ for their refined restrictions to
the pair products with $E_i$. Then
\[
       {\rm sp}_{\CH}(\beta\circ\alpha)=
                          \sum_i B_i\circ A_i.
\]
In particular if $\mathcal Y$ is the original ordered
resolution for a product of curves, the integral length
and genus assertions already hold with its original
components, without adapting the model to the supports.
\end{theorem}

\paragraph{Conventions for Gysin maps.}
We use the dimension grading relative to the trait, or
equivalently codimension on our regular equidimensional
models. All pullbacks on a vertical component are ordinary
Chow pullbacks between smooth varieties over the residue
field. On the total schemes we need no intersection product
of arbitrary classes. We use refined pullback for regular
immersions, flat pullback, and their composition for a
projective local complete intersection morphism
\cite[Chapter 6, \S20.1, pp.~394--395, and \S20.3]{Ful}. In particular a projective
map between the regular total models here is such a morphism.
Embed the source into a projective space over the target.
The ambient space and the source are regular, so the
immersion is regular. Pull back first by the smooth
projection, then by the regular immersion. Independence
of factorization and composition follow from the usual
Gysin functoriality. To compare two embeddings use their
product, projecting to either factor. The graph into the
extra smooth factor is a section of the corresponding
smooth projection, whose Gysin after flat pullback is the
identity. To compose two factorizations pull a regular
immersion across the smooth projection by flat base change,
then compose the regular immersions. These arguments work
also for a composite from a special component to a total
model. We call the map on the source Chow group obtained
this way the Gysin pullback of the given total class.

\begin{proof}
\emph{Step 1. Independence of both lifts.}
For $i\ne j$ let $E_{ij}=E_i\cap E_j$, allowing empty
intersection. Write $r_{ij}:E_{ij}\hookrightarrow E_i$,
$s_i:E_i\hookrightarrow\mathcal Y$. In formulas with these
maps keep the outer factors by taking the corresponding
identity products. Composition of regular immersions gives
\[
 r_{ij}^* B_i=r_{ji}^* B_j,\qquad
 r_{ij}^* A_i=r_{ji}^* A_j ,
\]
since the two composites from the double intersection
are the very same regular immersion. This remains true
for classes supported on a component.

By localization the difference of two lifts of $\alpha$
is a sum of terms $s_{h*}L$ for classes $L$ on
$X_s\times E_h$. Indeed the cycles on the special union
are sums of cycles on its components. For $i\ne h$,
the change of $A_i$ is
$r_{ih*}r_{hi}^*L$ by transverse intersection of the two
Cartier divisors. For $i=h$, self-intersection gives
\[
 c_1(\mathcal O(E_h)|_{E_h})\cap L
        =-\sum_{i\ne h} r_{hi*}r_{hi}^* L,
\]
because $\sum_i E_i$ is the principal divisor of the
uniformizer. For each $i\ne h$, after pulling to the
triple products and applying the projection formula, the
two changes in the sum of composites give the pushforward
from $X_s\times E_{ih}\times Z_s$ of
\[
  {\rm pr}_{12}^*(r_{hi}^* L)\cdot
  {\rm pr}_{23}^*(r_{ih}^*B_i-r_{hi}^*B_h)=0.
\]
Here both occurrences of the double intersection refer
to the same scheme. This proves independence in the
first variable. Transposition proves it in the second,
so both lifts can be changed successively.

\emph{Step 2. Comparison with a refined model.}
Let $f:\mathcal Y'\to\mathcal Y$ be the composite of
the modification of Lemma~\ref{adapt10} with the map from
the ramified base change. It is projective. Both total
spaces are regular, although the intermediate base change
need not be regular. Take Gysin pullbacks along the maps
of the \emph{outer pair products}, using the composite
to the original product over $R$. These total spaces
are likewise regular, being smooth over the corresponding
middle models. Denote the two lifts so obtained by
$A',B'$. On the generic fibre the maps reduce to flat
field extension, so these lift precisely the base-changed
inputs, including any inseparable multiplicities.

For a component $E'_j$ choose $i$ with image in $E_i$.
Its map $g:E'_j\to E_i$ is well-defined since $E'_j$ is
reduced and integral. The two factorizations of the
composite from this component to the original total model
give by Gysin functoriality
\[
 A'_j=(1\times g)^* A_i,\qquad B'_j=(g\times1)^*B_i .
\]
In particular these formulas have no factor from the
ramification index. They restrict to one reduced component
of the new model, rather than pulling back the old special
divisor. On the smooth special triple products use the
projection formula for $1\times g\times1$ to get
\[
 B'_j\circ A'_j=
 \begin{cases}
  0,&\dim g(E'_j)<n,\\
  \deg(g)\, B_i\circ A_i,&g\ \text{dominant}.
 \end{cases}
\]
Indeed the projection of the fundamental cycle of $E'_j$
is zero or $\deg(g)[E_i]$ in dimension $n$. Over the
depth-one open of each $E_i$ the subdivision makes no
change, by its monomial chart with one coordinate, and
the residue field is unchanged. Consequently there is
exactly one dominant component over $E_i$, of degree one.
Summing gives
\[
                    \sum_j B'_j\circ A'_j=\sum_i B_i\circ A_i.
\]

\emph{Step 3. Evaluate on adapted supports.}
Choose horizontal representatives of the original generic
inputs when making the subdivision. Step 1 on the new
model allows us to replace both Gysin lifts of Step 2 by
the actual closures of those base-changed cycles.
The lifted-diagonal calculation in the proof of
Theorem~\ref{integral10}, up to and including its convolution
formula, applies to any strictly semistable middle model.
Only the final replacement of a diagonal by products of
curves uses the special form of the strata. Thus the
left hand side just obtained is the specialization of
the composite over the enlarged field. This is the same
specialization as over the original field by flat base
change of horizontal closures. Step 2 now gives the
assertion. For a product of curves apply
Lemma~\ref{diagonal10} on the original model.
\end{proof}

This result concerns the sum of the composites. Different
lifts can still give different lists of restricted cycles.
The proof gives no preferred system of individual special
correspondences independent of the choices.

\subsection{The product before projection}
\label{prelog10}
The underlying statement can be made on the special union
itself. We use the prelog Chow construction of
C.~B\"ohning, H.-C.~Graf von Bothmer and M.~van Garrel,
\href{https://doi.org/10.1007/s12215-022-00750-x}{\emph{Prelog
Chow rings and degenerations}}, in particular Proposition~2.3,
Definition~2.4 and Theorem~3.2. Their compatibility and
specialization arguments over the complex numbers are direct
precedents for Step~1 above. We explain the product
comparison over a trait, including mixed characteristic.

Write $Y_s=\bigcup E_i$ with $s_i:E_i\to Y_s$ in this
subsection. Put
\[
 \begin{split}
 R_{\rm comp}&=\{(x_i)\in\bigoplus_i\CH^*(E_i):
     r_{ij}^*x_i=r_{ji}^*x_j \ \text{for all }i\ne j\},\\
 \nu(x)&=\sum_i s_{i*}x_i,\qquad
 \CH^*_{\rm prelog}(Y_s)=R_{\rm comp}/\ker(\nu|_{R_{\rm comp}}).
 \end{split}
\]
The product on tuples is componentwise. The target of
$\nu$ is the ordinary Chow group of the union graded
by codimension in its pure dimension. There is no product
assumed on that whole group. To check the quotient is a ring,
the kernel of the sum of the pushforwards on arbitrary tuples
is generated additively by differences of pushforwards from
double intersections. Indeed every integral support on the
union lies on a component. Each generating rational equivalence
is the divisor of a function on such a support and lifts to
a component. After subtracting these lifted equivalences a
kernel relation is a relation of cycles, generated by moving
a common support between its possible components. Multiplying
any such difference by a compatible tuple gives another such
difference by the projection formula. This proves the ideal
property and identifies the quotient additively with its
image in $\CH_*(Y_s)$.

\begin{corollary}\label{prelogproduct10}
For the prescribed strictly semistable model in
Theorem~\ref{fixedthm10}, specialization on integral Chow groups
of the generic fibre factors as a unital ring map into
$\CH^*_{\rm prelog}(Y_s)$ followed by its additive inclusion
in $\CH_*(Y_s)$. In particular for arbitrary lifts $A,B$
of classes $\alpha,\beta$ on $Y_\eta$ one has
\[
             {\rm sp}_{\CH}(\alpha\beta)
                 =\sum_i s_{i*}(A_i B_i)
                           \qquad\text{in }\CH_*(Y_s).
\]
\end{corollary}
\begin{proof}
Restrictions of a total lift are compatible by the double
restriction calculation. Their sum on the union gives the
usual specialization. For a horizontal closure this is the
divisor of the uniformizer, the sum of the component
divisors with their intersection multiplicities. A change
of lift gives zero by Step~1 with the constant tuple of
units, performing the two cancelling pushforwards to the
union. The unit is represented by the tuple of fundamental
classes.

For products take both outer families equal to the trait.
On the adapted model keep the calculation of the lifted
diagonal before the last proper pushforward to a point.
It gives the indicated equality on the adapted union itself.
Vertical changes cancel there as well, since the two maps
from a double intersection into the union are identical.
To compare models, first make the extension of traits alone.
A horizontal closure remains flat and its fibre cycle over
the unchanged residue field is the old one. Thus the
specialization of the base-changed generic product on this
possibly singular intermediate model is the original
specialization. Next push the adapted equality down by the
modification over the extended trait. Its generic map is
an isomorphism. Specialization commutes with this proper
pushforward, and the component products push down by the
degree computation in Step~2. Separating these two operations
is essential, since pushing along the finite extension of
generic fields would have introduced its degree.
The resulting formula proves multiplicativity on the
quotient. \end{proof}

Conversely, apply the product formula on
$\mathcal X\times_R\mathcal Y\times_R\mathcal Z$ to the
two flat pullbacks from the pair products. Restricting to
its components commutes with the smooth projections, and
pushing to the outer pair recovers Theorem~\ref{fixedthm10}.
Thus the integral identity used for products of curves
is an instance of a statement about any strictly semistable
middle space as in that theorem.

\subsection{A uniform bound for the number of summands of a retraction}
\label{compress10}
A semistable model may have long chains of rational components.
The bound by strata above then depends on the model. For
projectors with rational coefficients the number of terms
can instead be bounded by the outer cohomology, uniformly in
the reduction. We give the linear algebra explicitly.

\begin{proposition}\label{lengthbound10}
Work over an algebraically closed field with rational Chow
motives. Let $M=(X,P)$ be a summand of a smooth projective
variety with identity $P$, and write
\[
                     P=\sum_{i=1}^N v_i u_i,
           \qquad M\xrightarrow{u_i} M_i\xrightarrow{v_i} M ,
\]
where each $M_i$ is a twist of the motive of a product of
curves. Take a prime $\ell$ invertible in the field and
write $b=\dim_{\Q_\ell} H_\ell(M)$ for the total dimension
of the image of $P$ in geometric \'etale cohomology over
all degrees. Some sublist of at most $b$ of these very
same middle motives suffices for a retraction, with the
same twists. All maps $u_i$ retained may be left unchanged.
\end{proposition}
\begin{proof}
First $M$ is finite-dimensional in the sense of Kimura by
the original retraction. If $b=0$, the identity is
homologically trivial, hence numerically trivial, and thus
nilpotent by \cite{Kim}. This means $M=0$. Suppose $b>0$.
Put $A_i=H_\ell(v_i u_i)$ and consider the homogeneous
polynomial
\[
                  f(x)=\det\left(\sum_i x_i A_i\right).
\]
It is nonzero since $f(1,\ldots,1)=1$. Choose a monomial
of nonzero coefficient. The set $I$ of indices occurring
in it has at most $b$ elements by homogeneity. Setting
$x_j=0$ outside $I$ leaves a nonzero polynomial because
that monomial survives. Since $\Q$ is infinite, there are
$r_i\in\Q$ on $I$ at which its value is nonzero. This
follows by induction on the number of variables using the
root bound for a univariate polynomial over $\Q_\ell$.

Set $A=\sum_{i\in I}r_i v_i u_i$. Its realization is
invertible. Its characteristic polynomial has coefficients
a priori in $\Q_\ell$, so an inverse obtained in the
realization alone need not visibly be a Chow correspondence.
We use the numerical trace pairing to descend invertibility.

Take the image of the rational endomorphism algebra of $M$
in the category modulo numerical equivalence. It is a
finite-dimensional $\Q$-algebra. Indeed its trace pairing
$(S,T)\mapsto\mathrm{Tr}(ST)$ is nondegenerate by the
definition of numerical equivalence for correspondences,
also after compression by $P$ since
$\mathrm{Tr}(PTPS)=\mathrm{Tr}(TPSP)$.
Any independent list of $h$ elements modulo this pairing
has $h$ dual tests with nonsingular rational trace matrix.
Factoring this matrix through $\End_{\Q_\ell}(H_\ell(M))$
gives $h\le b^2$.

If $AB$ is numerically zero, then
$\mathrm{Tr}(A^jBT)=0$ for every $j\ge1$ and every $T$,
by the two-sided ideal property. Cayley--Hamilton on
$H_\ell(M)$ expresses the identity as a $\Q_\ell$-linear
combination of positive powers of the realization of $A$,
because its determinant is nonzero. Multiply that equality
by the realization of $BT$ and take the alternating trace.
We get $\mathrm{Tr}(BT)=0$ for every $T$, hence $B$ is
numerically zero. Thus multiplication by $A$ on the finite
rational algebra is injective and therefore bijective. In
particular it has an inverse there. Lift the inverse to an
endomorphism $D$ of $M$. Then $N=P-DA$ is numerically
trivial and $N^s=0$ for some $s$ by \cite{Kim}. Consequently
\[
             P=\sum_{i\in I}
              \left(r_i\sum_{j=0}^{s-1}N^j D v_i\right)u_i ,
                 \qquad N^0=P .
\]
This identity is in rational Chow motives, as required.
\end{proof}

\begin{corollary}\label{uniformlength10}
For a relative projector as in Corollary~\ref{abelspecial10}
or Theorem~\ref{mixed10}, at most $b$ products suffice at
each geometric specialization. The bound is independent
of the extension degree and of the number of components
introduced in any of the middle models.
\end{corollary}
\begin{proof}
Choose $\ell$ invertible on the base. Smooth proper base
change makes the total realization locally constant, with
the relative idempotent acting as a projector of locally
constant rank. On the connected base this rank is the same
$b$ on the geometric generic fibre and on the fibre in
question. Apply Proposition~\ref{lengthbound10} to the
specialized retraction, first composing on both sides by
the outer projector. Every selected product keeps its
length, twist and individual genus bounds.
\end{proof}

For the entire motive of a K3 surface the bound is $24$
from the Betti numbers $1,0,22,0,1$. For a relative
projector of realization rank seven the bound is seven.
A rank-one idempotent, if supplied with such a retraction,
needs only one middle product. The argument uses rational
coefficients and the outer identity. A correspondence that
is homologically zero need not vanish in the Chow group,
so this compression does not bound the length of an
arbitrary factorization.

\section{Good reductions and limits of the assertion}
Work at a finite place of a number field where the elliptic curve
and the target are smooth proper and the correspondences
specialize. Since the Chow identities are a finite list of rational
equivalences they hold after spreading over a nonempty open.
Let the residue characteristic be $p_0$. For $\ell\nmid Np_0$
the same splitting acts integrally in \'etale cohomology.

\begin{corollary}
On the projected powers at such a reduction, every rational
potential Tate class is algebraic. In the ordinary case the
integral assertion for potential classes holds at the indicated
primes after also excluding the discriminant of the geometric
endomorphism order of the reduced elliptic curve. In the
supersingular case no additional exclusion is required for
potential classes.
\end{corollary}
\begin{proof}
Use the integral Tate homomorphism theorem over finite fields
\cite{Tate} and the endomorphism classification \cite{Sil}.
Pass to a finite extension where all geometric endomorphisms
are defined. For ordinary reduction the ratio of the Frobenius
eigenvalues has infinite order, since their valuations at a
place over $p_0$ differ. The two lines then give exactly the
balanced words, and the decorated-pair argument applies to the
reduced order. For supersingular reduction Frobenius is scalar
after a further extension. Indeed its action commutes with the
full endomorphism algebra, which is a quaternion algebra split
at $\ell$. By the integral homomorphism theorem the geometric
endomorphisms span the full matrix ring over $\zz_\ell$ in this
case. Their actions on one endpoint of a unimodular determinant
tensor span the full tensor square. Pairing positions consecutively
therefore generates the full even power, all of which becomes
Tate after the degree twist. The splitting transports the
generators to the target. Descent of rational classes over the
initial residue field again follows by trace.
\end{proof}

These conclusions are localized at the integer of the actual
correspondence, which can change under rescaling. No optimal
denominator in Chow is asserted. In particular neither a
numerical period identity nor an isomorphism of local systems
alone suffices in place of the ruled correspondence.
Whether the remaining rank-ten character has analogous cycle
generators is a separate question.

\section{Mixed products and the orientation obstruction}\label{legacy}
A finite test for a connected group can succeed even when a cycle is missing. Indeed $\mathrm O_7$ and $\mathrm{SO}_7$ have the same invariant tensors in degrees at most six. We describe what is missing in each mixed tensor block. This uses the finite-test viewpoint of \cite{FiniteTests,Lists} and the one-surface criterion of \cite[Corollary 7.4]{Real}. The argument is independent of (QH).

Take rank-seven fibres as in the multiple-fibre argument of Theorem~\ref{conditional}. Choose one representative per Hodge-isomorphism class of transcendental structures, indexed by $1,\ldots,t$. Write $T_i$ for the representative and $\epsilon_i$ for a nonzero rational tensor on $\bigwedge^7 T_i$. For $I\subseteq\{1,\ldots,t\}$ define $\epsilon_I=\bigotimes_{i\in I}\epsilon_i$ with seven slots per indicated class. Define
\[
 \mathcal A=\{\mathbf1_I\in\mathbb F_2^t:
       \epsilon_I\text{ is represented by a rational cycle}\}.
\]
Changing bases rescales a generator by a nonzero rational number. The isometries realized by Buskin in the multiple-fibre argument identify all choices of representatives.

\begin{theorem}\label{parityclasses}
The set $\mathcal A$ is a linear subspace. Let $c_i\ge0$ be the number of transcendental slots of class $i$ in a fixed tensor block. If any $c_i$ is odd and less than seven, the block has no Hodge classes after any Tate twist. Otherwise all its rational Hodge classes are algebraic, with the degree twist understood, if and only if $(c_i\bmod2)_i\in\mathcal A$. The same assertion holds for potential Tate classes over number fields with rational $\ell$-adic coefficients.
\end{theorem}
\begin{proof}
The pairing on the determinant is nonzero. Given algebraic representatives for $\epsilon_I,\epsilon_J$, contract the two volumes of each repeated label by the cup pairing, using the projected diagonal and pushforward. This produces a nonzero rational multiple of $\epsilon_{I\triangle J}$. The empty product is the unit.

The joint connected Hodge group on the representatives is the product of the special orthogonal groups by the simple-factor argument above, which did not use algebraicity of a volume. Orthogonal invariant theory generates special orthogonal tensors by pairings and volumes. Two volume tensors can be replaced by a signed sum of products of pairings, up to a nonzero rational scalar. Indeed the product evaluated on two lists of seven vectors is proportional to the determinant of their matrix of cross pairings. At most one volume per factor is needed. An odd length below seven contributes no invariant. At other lengths a spanning list is obtained by taking $\epsilon_I$ for the odd labels, inserting pairings and permuting slots. This proves sufficiency. For necessity choose one tensor in this list and contract exactly its inserted pairs. Each contraction contributes the trace of the identity on $T_i$, namely seven. Thus a nonzero multiple of $\epsilon_I$ is algebraic if the block is.

Over a number field the product Mumford--Tate comparison above identifies the potential invariant spaces. An $\ell$-adic combination of algebraic classes spanning a rational line after projection gives a nonzero rational projected class by Betti comparison. Conversely cycles representing Betti classes may be specialized to a finite extension preserving the classes. Normalized trace handles descent of rational invariant classes.
\end{proof}

\begin{corollary}\label{fulltest}
In a full product let $n_i$ count all K3 positions of class $i$, including positions on which one may later take the unit. The ordinary rational Hodge assertion is equivalent to algebraicity of the individual $\epsilon_i$ for which $n_i\ge7$. The same equivalence holds for rational potential Tate classes. One may freely adjoin powers of an abelian variety whose geometric simple factors $A$ have dimension at least two and totally real $\operatorname{End}^0(A)$ of degree $\dim A$.
\end{corollary}
\begin{proof}
In every unused position take the unit. For $n_i\ge7$ this isolates the seven-position test by restriction at points in the other factors. Conversely split the K3 cohomologies by algebraic projectors and apply Theorem~\ref{parityclasses}. The other summands are algebraic Tate factors. The last assertion follows from \cite[Theorem A]{Real} applied to this fixed product.
\end{proof}

\paragraph{Why short tests do not settle this question.}
In degree two the stabilizer of the projected diagonal on $T$ is the orthogonal group. In every length below seven the special orthogonal invariants are already orthogonal invariants. Thus these tests recover the correct identity component but leave its second component intact. This is the self-dual case of the distinction made in \cite[Theorem 6.2 and Corollary 6.3]{Lists}. Adding a cycle for $\epsilon_I$ forces the product of the determinant signs over $I$ to be one. The residual sign choices are exactly $\mathcal A^\perp$ after all available volume products are imposed. Identifying the connected group cannot supply a missing sign relation.

\paragraph{A separate application to supports.}
Under \cite[Corollaries 9.7 and 9.9]{Lists}, for a fixed product of complex K3 surfaces the rational generalized Hodge assertion is unchanged by deleting factors of transcendental rank five and rank-six factors with rational endomorphisms and Witt index two. By the calculation of Theorem~\ref{floccari} the latter condition on the form is precisely $d\not\equiv7\bmod8$ on the Picard-sixteen stratum. Thus one may adjoin arbitrary powers of these two kinds of fibres to one arbitrary projective K3 surface in that support theorem. The residual single surface satisfies the assertion by the divisor theorem and elementary cohomology of a K3. This application uses the cited support result, with its endomorphism condition in rank six. It leaves the seventh power of a rank-seven fibre untouched. The ordinary Hodge result of Theorem~\ref{floccari} has a different scope.

\paragraph{Further questions.}
For the rank-seven family, determine a concrete generic
cycle and its minimum degree in the fixed embedding. Can
the two volume arguments be separated at the level of
their common source (C)? For the specialization results
one may ask for descent to the original residue field,
for sharp bounds on the number of summands with integral
coefficients, and for a model-independent choice of
individual component classes. Theorem~\ref{fixedthm10}
controls their composite sum. It does not supply such choices.

\section{Code and reproducibility}
The complete R10 archive, including the manuscript sources, code, input data and reference outputs, is deposited at \href{https://doi.org/10.5281/zenodo.25706167}{DOI 10.5281/zenodo.25706167}. The material for this study is in \path{Code/XV/}. The principal entry points are \path{Code/XV/stair10.py}, \path{Code/XV/minimum9.py}, \path{Code/XV/degree8.py}, \path{Code/XV/check.py}. The archive README and \path{Code/check_R10.sh} describe the cross-paper checks. Finite computational checks do not by themselves prove the geometric or motivic assertions.

The script \texttt{XV/stair10.py} checks the open faces of
the ordered charts with both depths at most six. It compares
the stratum counts for 3279 tuples of models with the
finite-difference formula and tests the independent-character
calculation on 144 small faces. These are checks on the
combinatorics only.

The script \texttt{check.py} tests triangularity of the integral
matching minor by literal expansion for up to eight pairs.
It enumerates rank-two embeddings into a standard unimodular
alternating lattice and compares the computed projection denominator
with Lemma~\ref{denom}. These tests concern the combinatorics
and lattice calculation. They give no value of $N$ on an actual
fibre. The independent C++17 program \texttt{orientation.cpp}
certifies the six sets of finite sums for Theorem~\ref{orientation}
and Corollary~\ref{unordered} by literal enumeration. It does
not check (QH). The script \texttt{jumps.py} checks the row
identities, simultaneous splitting example, three-square test
in a finite range and a model lattice index, as well as the spin traces in dimensions
seven and eight. These calculations do not construct the
geometric correspondence in (C). The scripts
\texttt{degree8.py} and \texttt{spin8.py} test the new
lattice and Clifford calculations. In particular every pair of
equal-length increasing words in dimensions seven and eight is
tested. These checks do not substitute for geometric descent
or for the comparison over the two open surfaces.

\section*{Preparation}
This research manuscript and its checks were prepared with OpenAI
assistance for independent author review.

\end{document}